\documentclass[11pt,a4paper,reqno]{amsart}
\usepackage[margin=28mm,top=27mm,bottom=26mm,headheight=14pt,headsep=12pt]{geometry}
\usepackage{amsmath,amssymb,mathtools,newtxtext,newtxmath,microtype,booktabs}
\usepackage{xcolor}
\definecolor{link}{HTML}{124E6B}
\usepackage[colorlinks=true,linkcolor=link,citecolor=link,urlcolor=link,bookmarksdepth=3,
  pdfauthor={Chung Pang Mok and Satyabrat Sahoo},
  pdftitle={The Fermat Equation over Cyclotomic Fields of Composite Conductor}]{hyperref}
\usepackage{fancyhdr}
\newtheorem{main}{Theorem}[section]
\newtheorem{lemma}[main]{Lemma}
\newtheorem{proposition}[main]{Proposition}
\newtheorem{corollary}[main]{Corollary}
\theoremstyle{remark}
\newtheorem{remark}[main]{Remark}
\theoremstyle{definition}
\newtheorem{example}[main]{Example}
\newtheorem{openquestion}[main]{Open Question}
\newcommand{\Q}{\mathbb Q}
\newcommand{\Z}{\mathbb Z}
\newcommand{\F}{\mathbb F}
\newcommand{\PP}{\mathbb P}
\newcommand{\A}{\mathcal A}
\newcommand{\p}{\mathfrak p}
\newcommand{\OO}{\mathcal O}
\newcommand{\N}{\mathrm N}
\newcommand{\ord}{\operatorname{ord}}
\newcommand{\Gal}{\operatorname{Gal}}
\newcommand{\Cl}{\operatorname{Cl}}
\newcommand{\av}{\operatorname{av}}
\newcommand{\Frob}{\operatorname{Frob}}
\newcommand{\ind}{\mathbf{1}}
\newcommand{\norm}[1]{\lVert#1\rVert}
\newcommand{\UU}{\mathcal U}
\newcommand{\SSS}{\mathcal S}
\newcommand{\Fbar}{\overline{\F}_q}
\newcommand{\MM}{\mathcal M}
\begin{document}
\title{\large The Fermat Equation over Cyclotomic Fields\\
of Composite Conductor}
\author{Chung Pang Mok}
\address[Chung Pang Mok]{Shanghai Institute for Mathematics and Interdisciplinary Sciences (SIMIS), Shanghai, China}
\email{cpmok@simis.cn}
\author{Satyabrat Sahoo}
\address[Satyabrat Sahoo]{Shanghai Institute for Mathematics and Interdisciplinary Sciences (SIMIS), Shanghai 200433, China}
\email{sahoos@simis.cn}
\thanks{Satyabrat Sahoo is the corresponding author.}
\dedicatory{\upshape December 29, 2026}
\begin{abstract}
Let \(m\) be a positive integer and put \(K_m=\mathbb{Q}(\zeta_m)\).
For \(1\le m\le31\) with \(3\nmid m\), we prove that the Fermat
equation \(x^n+y^n=z^n\) has no nontrivial solutions over \(K_m\)
for all integers \(n\ge5\). For each \(1\le m\le31\), we also
determine whether nontrivial solutions exist for \(n=3\) and \(n=4\).
For arbitrary \(m\) with \(3\nmid m\), we prove the same nonexistence
result for all integers \(n\ge160+63\log m\). When \(3\mid m\), we
determine the exact number of nontrivial solutions with \(z=1\) in
this range. For prime power conductors \(m=p^r\), we establish
nonexistence for all integers \(n\ge5\) in explicit ranges of \(r\),
including \(r\le3559\) for \(p=5\), \(r\le3\) for \(p=7\), and
\(r\le2\) for primes \(11\le p\le31\). For each fixed prime \(p\ge5\)
and all sufficiently large \(m=p^r\), we prove nonexistence for
every integer \(n\ge28\sqrt{\log m}\). We also obtain results
for certain families of mixed conductors. Finally, if \(K_m\) has
class number one and \(3\nmid m\), we prove nonexistence
for every positive integer exponent having a prime divisor at
least \(29\). Our proofs combine spectral height estimates, Kummer
theory, descent on Jacobians and explicit computations.
\end{abstract}

\vspace*{-10pt}
\maketitle
\thispagestyle{plain}
\vspace{-16pt}

\section{Introduction}\label{sec:intro}
Let \(m\) be a positive integer, let \(\zeta_m\) be a primitive
\(m\)-th root of unity and put \(K_m=\Q(\zeta_m)\). We consider the
Fermat equation
\[
                         x^n+y^n=z^n
\]
over \(K_m\), where \(n\ge3\) is an integer.
We say that a solution \((x,y,z)\in K_m^3\) is \emph{trivial}
if \(xyz=0\) and \emph{nontrivial} if \(xyz\ne0\).

In \cite[Theorem~1.1]{MS}, we proved that for every prime \(5\le p\le31\),
the equation has no nontrivial solutions over \(K_p\) for any integer
\(n\ge5\). We also determined the primes in this range for which a
nontrivial solution exists for \(n=3\) or \(4\)~\cite[Proposition~3.6]{MS}.
What happens if we allow \(m\) to be composite?

Consider the exponent four. Since \(K_7\subset K_{28}\), Aigner's identity~\cite[p.~228]{Aig4}
\[
 \left(\frac{1+\sqrt{-7}}2\right)^4+
 \left(\frac{1-\sqrt{-7}}2\right)^4=1
\]
gives a nontrivial solution over \(K_{28}\). A compositum can also
admit a nontrivial solution when neither factor does. Indeed,
\(x^4+y^4=z^4\) has no nontrivial solutions over \(K_3\) or \(K_8\)
by Section~\ref{sec:exceptions}, whereas over \(K_{24}=K_3K_8\)
we have \(\zeta_{24}^4+\zeta_{24}^{-4}=1\).

\subsection{Main results}
Since \(K_{2d}=K_d\) for odd \(d\), different indices can give
the same field. By the conductor of \(K_m\) we mean the least
positive integer \(d\) such that \(K_d=K_m\).

\begin{main}\label{all}
Let \(1\le m\le31\) with \(3\nmid m\).
For every integer \(n\ge5\), the Fermat equation
\[
                         x^n+y^n=z^n
\]
has no nontrivial solutions over \(K_m\).
The same conclusion holds for every integer \(n\ge3\) if and only
if \(m\in\{1,2,4,13,26\}\).
\end{main}

Since \(K_1=K_2=\Q\) and \(K_{26}=K_{13}\), the three distinct
fields in the second assertion are \(\Q\), \(\Q(i)\) and
\(\Q(\zeta_{13})\). The example over \(K_{28}\) shows that the
bound \(n\ge5\) is sharp. For the two smaller exponents we can
also treat the indices divisible by three.

\newpage
\begin{main}\label{thm:low}
Let \(m\) be an integer with \(1\le m\le31\).
\begin{enumerate}
\item[\textup{(i)}] The equation \(x^3+y^3=z^3\) has no nontrivial
solutions over \(K_m\) if and only if \(m\) is divisible by none of the
integers 
$                    5,8,9,11,17,19,23,29,31.$
\item[\textup{(ii)}] The equation \(x^4+y^4=z^4\) has no nontrivial
solutions over \(K_m\) if and only if \(7\nmid m\), \(15\nmid m\)
and \(24\nmid m\).
\end{enumerate}
\end{main}

Since \(K_d\subseteq K_m\) whenever \(d\mid m\), each divisor
listed in Theorem~\ref{thm:low} gives nontrivial solutions for the
corresponding exponent at all multiples of that divisor.

\begin{remark}\label{rem:three}
If \(3\mid m\), take \(\omega=\zeta_3\in K_m\). For every prime
\(q\ge5\), raising to the \(q\)-th power permutes the two primitive
cube roots of unity. Thus
$
 (-\omega)^q+(-\omega^2)^q=-(\omega+\omega^2)=1.
$
In particular, the condition \(3\nmid m\) in Theorem~\ref{all}
is necessary. For larger \(m\) this condition need not suffice.
Proposition~\ref{prop:general-quintic} gives a nontrivial solution of
\(x^5+y^5=z^5\) over \(K_{80}\). This example concerns a composite
conductor and leaves \cite[Conjecture~1.7]{MS} for prime conductors open.
\end{remark}

We next extend \cite[Theorem~1.4]{MS} to arbitrary indices.
All logarithms are natural.

\begin{main}\label{thm:general}
Let \(m\) be a positive integer with \(3\nmid m\).
For every integer \(n\) satisfying
\[
                        n\ge160+63\log m,
\]
the Fermat equation \(x^n+y^n=z^n\) has no nontrivial solutions
over \(K_m\).

More generally, for any integers \(m\ge1\) and \(n\ge160+63\log m\),
put \(w_m=\operatorname{lcm}(2,m)\) and \(g_{m,n}=\gcd(w_m,n)\).
The equation has no nontrivial solutions over \(K_m\) if and only
if \(6\nmid w_m/g_{m,n}\). If \(6\mid w_m/g_{m,n}\), there are
exactly \(2g_{m,n}^2\) nontrivial solutions with \(z=1\).
In each of these solutions \(x\) and \(y\) are roots of unity.
\end{main}

We now fix a prime power conductor and allow the exponent to vary
independently of the conductor prime.

\begin{main}\label{thm:general-powers}
Let \(p\ge5\) be prime, let \(r\ge1\) be an integer and put \(m=p^r\).
For every integer \(n\ge5\), the Fermat equation
\[
                        x^n+y^n=z^n
\]
has no nontrivial solutions over \(K_m\) in the following ranges.
\[
\begin{array}{@{}lc@{}}
\toprule
 p & r\\
\midrule
 5 & 1\le r\le3559\\
 7 & 1\le r\le3\\
 11,13,17,19,23,29,31 & 1\le r\le2\\
 59,107,179,263,359 & r=1\\
\bottomrule
\end{array}
\]
\end{main}

These ranges are sufficient. We make no claim of maximality.
For any fixed \(r\ge1\), a result for every prime \(p\ge5\)
would imply \cite[Conjecture~1.7]{MS}, since \(K_p\subseteq K_{p^r}\).
For exponents divisible by \(p\), Proposition~\ref{prop:diagonal}
gives further ranges, including all levels for \(p=5\).

Fix a finite set \(S\) of primes and integers \(k\ge0\) and \(B_0\ge2\).
Let \(\mathcal F(S,k,B_0)\) denote the set of positive integers
$
                   m=aP_1\cdots P_j,\  0\le j\le k,$
where every prime divisor of \(a\) belongs to \(S\) and
\(P_1,\ldots,P_j\) are distinct primes outside \(S\) satisfying
$
                     P_i-1=b_i r_i,\  1\le b_i\le B_0
                     \ (1\le i\le j),$
for some integers \(b_i\) and pairwise distinct primes \(r_i\).
When \(j=0\), we take \(m=a\).

\newpage
\begin{main}\label{thm:towers}
Let \(m\in\mathcal F(S,k,B_0)\) be sufficiently large.
If \(m\) is a prime power and \(3\nmid m\), the Fermat equation
\[
                         x^n+y^n=z^n
\]
has no nontrivial solutions over \(K_m\) for every integer
\(n\ge28\sqrt{\log m}\).
\end{main}

\begin{remark}\label{rem:towers}
More generally, let \(m\in\mathcal F(S,k,B_0)\) be sufficiently large.
As in Theorem~\ref{thm:towers}, let \(n\) be any integer satisfying
\(n\ge28\sqrt{\log m}\).
Suppose that \(m\) is a prime power or that some prime divisor
of \(n\) does not divide \(m\). Put \(w_m=\operatorname{lcm}(2,m)\)
and \(g=\gcd(n,w_m)\). There are no nontrivial solutions over
\(K_m\) if \(6\nmid w_m/g\). If \(6\mid w_m/g\), there are
exactly \(2g^2\) nontrivial solutions with \(z=1\), and in each
one \(x,y\) are roots of unity.

The lower bound on \(m\) depends only on \(S,k,B_0\).
\end{remark}

In particular, take \(S=\{p\}\), \(k=0\) for a fixed prime \(p\ge5\).
For all sufficiently large \(r\), the equation has no nontrivial
solutions over \(\Q(\zeta_{p^r})\) for \emph{every} integer
\[
                       n\ge28\sqrt{r\log p}.
\]
For general \(m\) in the family, Remark~\ref{rem:towers} covers all
\(n\) coprime to \(m\) in the stated range. When \(m\) has several
prime factors and every prime divisor of \(n\) divides \(m\),
our argument still forces two equal coordinate moduli for any
solution of positive height if \(n\ge44\log m/\log\log m\).
Theorem~\ref{thm:general}
excludes such solutions for \(n\ge160+63\log m\).

The character tests in Section~\ref{sec:criteria} also yield a
bound independent of \(m\) for the four remaining cyclotomic
fields of class number one unramified at three and of conductor
greater than \(31\).

\begin{main}\label{thm:extra}
Let \(m\in\{32,35,40,44\}\). For every prime \(q\ge29\),
the Fermat equation
\[
                        x^q+y^q=z^q
\]
has no nontrivial solutions over \(K_m\).
The same conclusion holds for every integer exponent divisible
by a prime \(q\ge29\).
\end{main}

Combining Theorems~\ref{all} and~\ref{thm:extra} with the classification
of Masley and Montgomery~\cite{MM}, we obtain the following consequence.

\begin{corollary}\label{cor:classone}
Suppose that \(K_m\) has class number one and \(3\nmid m\).
For every positive integer \(n\) having a prime divisor at least
\(29\), the Fermat equation \(x^n+y^n=z^n\) has no nontrivial
solutions over \(K_m\).
\end{corollary}

Theorem~\ref{thm:towers} gives a bound at each sufficiently high
level of the tower \(K_{2^a}\), but this bound grows with \(a\).
In view of \cite[Open Question~1.6]{MS}, it is natural to ask
whether the exclusion holds at every level.

\begin{openquestion}\label{que:two}
Is it true that \(x^q+y^q=z^q\) has no nontrivial solutions over
\(\bigcup_{a\ge2}\Q(\zeta_{2^a})\) for every prime \(q\ge5\)?
\end{openquestion}

An affirmative answer would give infinitely many distinct fields
of composite conductor with this property. A single counterexample
would persist at all higher levels.

\subsection{Proof strategy}\label{sec:strategy}
We first reduce the proof of Theorem~\ref{all} to four fields.
For \(3\nmid m\) and \(m\le31\) we may replace \(m\) by \(m/2\)
if \(m\) is twice an odd integer. The prime conductors at least
five are covered by \cite[Theorem~1.1]{MS}, which also settles
the rational case by inclusion. The remaining indices are
\(4,8,16,20,25,28\). Since \(K_4\subset K_8\subset K_{16}\),
it suffices to treat the fields \(K_m\) with
\[
                         m\in\MM=\{16,20,25,28\}.
\]
If \(d\ge3\) divides \(n\) and \((x,y,z)\) is a nontrivial solution
of \(x^n+y^n=z^n\), then \((x^{n/d},y^{n/d},z^{n/d})\) is a
nontrivial solution of the Fermat equation of exponent \(d\).
Every \(n\ge5\) has
a prime divisor at least five or is divisible by one of \(6,8,9\).
Indeed, if \(n=2^a3^b\) is divisible by neither \(8\) nor \(9\),
then \(a\le2\) and \(b\le1\), leaving \(6\) and \(12\) in this range.
For \(6,8,9\) we use maps to elliptic curves. The same curves
enter the proof of Theorem~\ref{thm:low}.

For a nontrivial solution \((x,y,z)\) of \(x^n+y^n=z^n\), put
\(P=(x:y:z)\). Its logarithmic height is zero precisely when
\(x/z\) and \(y/z\) are roots of unity, by Kronecker's theorem.
Suppose \(h(P)>0\). The height of \((x^n:y^n:z^n)\) is \(nh(P)\).
Applying the spectral inequality of OpenAI~\cite{Lean} in the
form of Mok and Zheng~\cite[Theorem~5]{MZ}, we obtain an upper
bound for \(h(P)\) which decreases with \(n\). The primes dividing
\(m\) contribute to this bound through their ramification indices.
Complex conjugation gives a lower bound independent of \(m\).
Comparing the two bounds proves Theorem~\ref{thm:general}.

For Theorem~\ref{thm:general-powers} we separate the exponent
\(p\) from the other prime exponents \(q\). For \(p=5\), two
descent functions on \(Y^2=1-4X^5\) give a rank bound and descent
to \(K_{25}\). For larger \(p\) we use Kolyvagin's criterion
\cite{Kol2}. We also use \cite{PrimeNote,PS,Tower}, further character calculations
and descent from \(K_{343}\) to \(K_{49}\). Elliptic curves
handle the exponents \(6,8,9\).

For Theorem~\ref{thm:towers} and Remark~\ref{rem:towers}, we extend
the sixth-root argument of \cite[proof of Theorem~1.5]{MS} to
integer exponents and arbitrary conductors. This gives \(h(P)<n/53\)
for \(n\ge28\sqrt{\log m}\) and \(m\) sufficiently large.
If some prime divisor of \(n\) does not divide \(m\), a determinant
bounds the number of Frobenius conjugates. We then descend to a
smaller conductor and apply the height estimate again. When \(m\)
and \(n\) are powers of the same fixed prime, we write the equation
as \(u^n+v^n=1\) and take quotients of the factors of \(u^n-1\)
to cancel their common poles. We use the
action of the last Galois subgroup on ideal classes and a rational
function identity to descend in the cyclotomic tower.

For \(m\in\MM\) the height estimate leaves prime exponents \(q<400\).
If \(q\mid m\) we use ramification. The case \(m=20\), \(q=5\)
requires a comparison of the expansions at both places above five.
If \(q\nmid m\), we study Kummer classes in \(K_{mq}\).
The group \((\Z/m\Z)^\times\) need not be cyclic, so we work
separately on the two eigenspaces of complex conjugation.
Stickelberger's theorem restricts the possible characters.
As in \cite[Proposition~4.2]{MS}, we obtain two possibilities for the
reduction of \(P\) above \(q\). The height estimate excludes
both when \(q\ge29\). For the smaller primes, we use descent and
reduction at auxiliary split primes. The proof of
Theorem~\ref{thm:extra} uses the same two possibilities, with a
character calculation that does not require a generator modulo sign.

\subsection*{Structure of the article}
In Section~\ref{sec:prelim} we recall the height notation and the
character calculations. Section~\ref{sec:support} establishes the
height estimates, treats exponents \(6,8,9\) and proves
Theorem~\ref{thm:low}. We prove Theorem~\ref{all} in
Section~\ref{sec:proofs}. In Section~\ref{sec:further} we prove
Theorems~\ref{thm:general}, \ref{thm:general-powers}, \ref{thm:towers}
and~\ref{thm:extra}, the extension in Remark~\ref{rem:towers} and
Corollary~\ref{cor:classone}.
We also give the example at
conductor \(80\) and describe the finite calculations.

\section{Preliminaries}\label{sec:prelim}

\subsection{Heights and local weights}\label{sec:weights}
Let \(F\) be a number field of degree \(d\). For a place \(v\)
of \(F\), let \(v_0\) denote its restriction to \(\Q\). Normalize
the absolute values by restriction to \(\Q\), using the ordinary
complex modulus at infinity, and put
\[
 n_v=\frac{[F_v:\Q_{v_0}]}d,\qquad
 \nu_v=-\log|\cdot|_v,\qquad
 \|W\|_v=\max_i |W_i|_v.
\]
For a projective point \([W]\) we use the absolute logarithmic height
\[
                       h([W])=\sum_v n_v\log\|W\|_v.
\]
In particular, \(h(t)=h(1:t)\) for an algebraic number \(t\).
The local weights above any place add under finite extension.
Write \(\av_\infty\) for the average over the archimedean embeddings.

\subsection{Kummer classes and characters}\label{sec:red}
For the character calculations in Section~\ref{sec:proofs}, take
\(m\in\MM\), \(K=K_m\) and let \(5\le q<400\) be a prime with
\(q\nmid m\). Each of the four fields \(K\) has class number one
by \cite{MM}. Put
\[
 \begin{gathered}
 L=K(\zeta_q)=\Q(\eta),\quad \eta=\zeta_{mq},\quad
 \zeta=\eta^m,\quad \zeta_m=\eta^q,\\
 \Delta=\Gal(L/\Q)=G_m\times G_q,\quad G_a=(\Z/a\Z)^\times .
 \end{gathered}
\]
Write \(\tau_h\) for the automorphism with exponent \(h\) on
\(\zeta_m\) fixing \(\zeta\), and \(\sigma_b\) for the one with
exponent \(b\) on \(\zeta\) fixing \(K\). Set \(s=\sigma_{-1}\),
\(c_m=\tau_{-1}\), and \(c=c_m s\). Only the full complex conjugation
\(c\) is used to define even and odd characters. Put \(d=\varphi(m)/2\).
For \(m=16,20,25,28\) respectively choose \(g=3,13,2,5\) and set
\(\tau=\tau_g\). Directly \(G_m=\{\pm g^j:0\le j<d\}\).
We have \(g^d=1\) except for \(m=25\), when \(g^d=-1\).

Let \(\SSS\subset L^\times/L^{\times q}\) consist of classes having
all finite valuations divisible by \(q\). Let \(\UU\subset\SSS\)
consist of those whose \(q\)-th roots give unramified extensions
of \(L\). Write the groups additively. We have
\begin{equation}\label{eq:kummer}
 0\longrightarrow \OO_L^\times/(\OO_L^\times)^q
 \longrightarrow \SSS\longrightarrow \Cl(L)[q]\longrightarrow0 .
\end{equation}
The last map takes the ideal \(q\)-th root of a principal ideal.
The odd part of the unit term is generated by \(\zeta\), since
\(u/c(u)\) is a root of unity for every unit \(u\) and \(2\) is
invertible modulo \(q\).

The characters over \(\Fbar\) have index \(i\bmod(q-1)\) when
\(\sigma_b\) acts by \(b^i\). The action is semisimple because
\(q\nmid\varphi(m)(q-1)\) for these pairs. The unramified class field
and Kummer theory give the perfect equivariant pairing
\[
                 \Cl(L)/q\Cl(L)\ \times\ \UU\longrightarrow\mu_q .
\]
Thus a class group character of index \(i\) with \(\tau\)-eigenvalue
\(\beta\) corresponds to index \(1-i\) and eigenvalue \(\beta^{-1}\)
on \(\UU\), with reversed parity. The character supports of
\(\Cl(L)[q]\) and \(\Cl(L)/q\Cl(L)\) coincide. Indeed lift the
character idempotents over an unramified extension of \(\Z_q\)
containing the roots of unity of order \(\#\Delta\), then take the
\(q\)-torsion or quotient by \(q\) on each finite summand.
Index zero on the class group is absent by taking the norm to \(K\)
and extending back, since \(\#\Cl(K)=1\) and \(q\nmid [L:K]\).
In particular index one is absent from \(\UU\).

\subsection{Stickelberger's theorem and the character tests}\label{sec:stick}
In an odd component of index \(i\), the sign at \(c_m\) is
\(\epsilon_i=(-1)^{i+1}\). For each \(e\mid m\) put \(f=eq\).
For \(b\in\{2,3,5,7,11,13\}\) prime to \(f\), use the integral
Stickelberger annihilator at \(f\) \cite[Ch.~6]{Washington}
\[
 \sum_{1\le a<f,\ (a,f)=1}\left\lfloor\frac{ba}{f}\right\rfloor
                 [a]^{-1},
\]
where \([a]\) acts by the exponent \(a\). Compose with norm from
\(L\) to \(K_f\) and extension back. This replaces each inverse
automorphism by the sum over its lifts, since extension of the norm
is the product over the relative group. On index \(i\) the result is
\(\sum_{h\in G_m}W(h)\tau_h^{-1}\) with
\[
 W(h)=\sum_{\substack{1\le a<eq,\ q\nmid a\\a\equiv h\bmod e}}
         \left\lfloor\frac{ba}{eq}\right\rfloor a^{-i}\in\F_q .
\]
Replace \(\tau_h^{-1}\) by \(X^j\) for \(h=g^{-j}\) and by
\(\epsilon_iX^j\) for \(h=-g^{-j}\), \(0\le j<d\).
Let \(H_i\) be the monic gcd of these polynomials over all \(e,b\)
with \(X^d-1\), using \(X^d+1\) instead if \(m=25\) and \(i\) is even.
Thus \(H_i\) annihilates the possible odd class group part of index
\(i\) when evaluated at \(\tau\).

\begin{lemma}\label{lem:table}
The complete lists of primes for which \(H_1\) or \(H_2\) has
positive degree in the indicated range are
\[
\begin{array}{c|l|l}
 m&H_1&H_2\\ \hline
 16&13,29,31,37&17,29,31,149,241\\
 20&\text{none}&109,149,241\\
 25&11,61&\text{none}\\
 28&61,139&149,199,211,241
\end{array}
\]
In every case \(H_3(1)\ne0\). When \(H_1\ne1\), we have \(H_3=1\)
except at \((16,37),(25,61)\), where \(H_7=H_9=1\).
When \(H_2\ne1\), we have \(H_4=H_6=H_8=1\) except at \((16,31)\),
where \(H_4=H_6=H_{10}=1\).
\end{lemma}
\begin{proof}
Use the finite gcd procedure just given. For \(H_3(1)\) it suffices
to take \(e=1\), where the character is trivial on \(G_m\) and
\(\varphi(m)\) is invertible. The script \texttt{check\_HD.py},
functions \texttt{test} and \texttt{reduction}, implements the
sums and polynomial Euclidean algorithm. It also checks
\(H_1=(X-3)(X-4)\) for \((25,11)\).
\end{proof}

\section{Height estimates and small exponents}\label{sec:support}
We first obtain height estimates valid for arbitrary \(m\ge3\).
We then use elliptic curves to treat the exponents \(3,4,6,8,9\)
in the fields occurring in Theorems~\ref{all} and~\ref{thm:low}.

\subsection{The spectral inequality}\label{sec:spectral}
We use the number field formulation of the spectral inequality of
OpenAI~\cite{Lean} given in \cite[Theorem~5]{MZ}. We give the deduction
needed here, keeping the contribution of the common divisor of the
two integral coordinates. This permits us to choose their archimedean
sizes by lattice approximation.

Let \(F\) be totally imaginary of degree \(d\) and
let \(Q=[W_1:W_2]\) with \(W_1W_2(W_1+W_2)\ne0\). In the
definition of \(h\) in Section~\ref{sec:weights}, replace the norm
at each archimedean place by the norm below to obtain \(h_*\).
\[
 \|W\|_*^2=W G^{-1}W^*
       =\frac{|W_1|^2+|W_2|^2+|W_1+W_2|^2}{3},
 \qquad G=\begin{pmatrix}2&-1\\-1&2\end{pmatrix}.
\]
Here \(W\) is a row and the star on a vector denotes conjugate transpose.
At each finite place choose an integral basis \(\alpha_v,\beta_v\)
with \((\alpha_v,\beta_v)\in\mathrm{SL}_2(\Z)\) as rows and \(\alpha_v\) among
\((1,0),(0,1),(1,-1)\). Put
\(s_v=\det(\alpha_v,W)/\det(W,\beta_v)\).
Choose \(c_v,\epsilon_v\ge0\) with finite support such that
\[
 \nu_v(s_v)\ge c_v,\quad
 \nu_v(Ds_v)\ge c_v-\epsilon_v,\quad
 |\det(W,\beta_v)|_v=\|W\|_v
\]
for every jet \(D\) in the sense of Mok and Zheng~\cite[\S3.1, (4)]{MZ}.
Explicitly, for every embedding inducing the place above \(\ell\), such a map
\(D:\overline{\Q}_\ell\to\mathbb C_\ell\) satisfies
\begin{equation}\label{eq:jets-law}
\begin{aligned}
 |D(a+b)-D(a)-D(b)|_\ell &\le\max(|a|_\ell,|b|_\ell),\\
 |D(ab)-aD(b)-bD(a)|_\ell &\le |ab|_\ell .
\end{aligned}
\end{equation}
Whenever a numerator
has absolute value strictly below \(\|W\|_v\), any complementary basis row giving determinant one
has the required maximal denominator. For \(c_v=0\) one may use a ratio
of the two coordinates with maximal denominator.
Set
\[
 S=\tfrac14\log(4/3),\quad B=2^{-1/2}e^{-S/2},
 \quad g=2B-1,\quad \mathcal C=\sum_{v\nmid\infty}n_v c_v .
\]
\begin{lemma}\label{lem:balanced}
With these conventions, if \(\mathcal C>2h(Q)+2\log2+3/2\), then
\begin{equation}\label{balanced}
 g\mathcal C\le h_*(Q)+\tfrac12\log d-0.0609+
             \sum_{v\nmid\infty} n_v L_v,\qquad
 L_v=\int_1^2(\epsilon_v-|1-Bu|c_v)_+\frac{du}{u^2}.
\end{equation}
In particular \(g>0.36426\), \(B>0.682\),
\(L_v\le\epsilon_v/2\), and for positive \(c_v\)
we also have \(L_v\le\epsilon_v^2/(Bc_v)\) by integration of the full
triangle.
\end{lemma}

\begin{proof}
Pull the choices up to the Galois closure, checking the
jet condition for each inducing embedding. Use spectral weights \(B c_v\)
and jet parameters \(c_v-\epsilon_v\). The mass on any one direction
is at most \(h(Q)+\log2\), by the product formula on its determinant.
Thus the stability expression is at least
\(B(\mathcal C-2h(Q)-2\log2)/2>1/2\).

For clarity, for integral coordinates \(X\) and a matrix \(L\) as in
\cite[Theorem~5]{MZ}, write \(\delta_v=-\log\|X\|_v\) at finite places and
\(\Xi_\sigma=I+\sigma(L)^*\sigma(L)\). Put
\[
 J=\tfrac12\av_\sigma\log\det\Xi_\sigma,\qquad
 S_v=\av_\sigma\left(\tfrac14\log\det\Xi_\sigma+
 \tfrac12\log(\alpha_v\Xi_\sigma^{-1}\alpha_v^{\mathsf t})\right).
\]
With the choices just made, the cited theorem gives
\[
 \begin{gathered}
 \sum_{v\nmid\infty}n_v(\psi_v+\delta_v-Bc_v S_v)
  \le\tfrac12 J+3\log2-\gamma_{\rm Euler}-\log(2\pi),\\
 \psi_v=\int_1^2\min\{Buc_v,(2-Bu)c_v,c_v-\epsilon_v\}\frac{du}{u^2}.
 \end{gathered}
\]
Here the averages run over the embeddings of the Galois closure.
The local slopes do not change under a scalar multiple of \(W\).

Let \(R\to\infty\), and choose \(X_R=\lambda_R W\) integral over \(F\)
such that for each complex embedding \(\tau\),
\[
       R^{-1}\tau(X_R)\longrightarrow
                     \tau(W)/\|\tau(W)\|_* .
\]
Indeed the fractional ideal of possible \(\lambda_R\) is a full lattice
in the product of one complex copy for each conjugate pair. Approximate
the target coordinates \(R/\|\tau(W)\|_*\) to bounded additive error.
Take all \(d\) conjugate rows of \(X_R\). Their Hermitian Gram matrix
divided by \(R^2\) has a limit \(A\) independent of the embedding of the
Galois closure, since the rows permute. It is real symmetric by pairing
conjugate rows, and \(A\le dG\), since any row \(V\) of star norm one
satisfies \(V^*V\le G\). Append two integer rows obtained by rounding
\(R U\) entrywise, where \(U\) is real with \(U^{\mathsf t}U=dG-A\),
and then the two required zero rows. The matrices \(\Xi\) in the
spectral theorem now satisfy \(\Xi/R^2\to dG\). Thus the row cost tends to
\(S\) for each principal direction, and
\[
 \begin{aligned}
 \tfrac12 J&=\log R+\tfrac12\log d+\tfrac14\log3+o(1),\\
 \sum_{v\nmid\infty}n_v\delta_v
    &=\operatorname{avg}_{\tau}\log\|\tau(X_R)\|_*-h_*(Q)
    =\log R-h_*(Q)+o(1).
 \end{aligned}
\]
The constant remaining on the right is
\(\tfrac14\log3+3\log2-\gamma_{\rm Euler}-\log(2\pi)<-0.0609\).
Finally
\(\int_1^2\min(Bu,2-Bu)\,du/u^2=2B-1+B\log(1/(2B^2))=g+BS\).
Consequently \(\psi_v=(g+BS)c_v-L_v\). Passing to the limit proves
\eqref{balanced}. The last estimates follow by integrating the
constant \(\epsilon_v\), or the whole triangle of base
\(2\epsilon_v/(Bc_v)\) and height \(\epsilon_v\) with \(1/u^2\le1\)
on the interval.
\end{proof}

\subsubsection{Bounds for the jets}
For \(v\mid\ell\) put
\(l_v=\log\ell\). If \(b_v,e_v\) are the absolute different exponent
and ramification index of the completion of a number field containing a nonzero algebraic number \(s\), then
\begin{equation}\label{jets}
 \nu_v(Ds)\ge-b_v l_v/e_v\quad(s\text{ integral}),\qquad
 \nu_v(Ds/s)\ge-(b_v+1)l_v/e_v .
\end{equation}
These are the jet estimates of \cite[Lemma~6]{MZ}. The field in \eqref{jets}
may be smaller than the field of the projective point. For nonintegral
\(s\), apply the second bound to \(1/s\) and use the jet product law.
The jet product law gives logarithmic differentiation modulo the valuation
ring. On integral elements addition and multiplication give ordinary
differentiation modulo that ring. In particular the derivative of a rational
unit is integral. For a tame field \((b_v+1)/e_v=1\).
In general \((b_v+1)/e_v\le1+\operatorname{ord}_\ell(e_v)\)
by the different bound from the derivative of an Eisenstein polynomial
over the maximal unramified subfield~\cite[Ch.~III]{Serre}.
Indeed the leading term of the derivative has normalized valuation
\(\ord_\ell(e_v)+1-1/e_v\), and the nonzero terms have distinct
valuations modulo \(\Z\). In particular, at an unramified place an
integral slope with \(c_v=0\) costs nothing. At any place with
positive \(c_v\) we may take \(\epsilon_v=(b_v+1)l_v/e_v\).

\subsection{Local contributions and lower bounds for the height}\label{sec:general-prelim}
For the height estimates fix \(m\ge3\), and put
\[
 L=\Q(\zeta_m),\qquad d=[L:\Q]=\varphi(m),\qquad
 \Delta_m=\tfrac12\log(md)\le \log m .
\]
The field \(L\) is totally imaginary. Let \(p\ge29\) be an integer, possibly composite.
Assume that \(x,y,z\in L^\times\) satisfy
\(x^p+y^p=z^p\). Put \(X=x^p\), \(Y=y^p\), \(Z=z^p\) and write
\[
 0<h=h(x:y:z),\qquad H=h(X:Y:Z)=ph .
\]
The restriction to positive height removes precisely the solutions
whose two affine coordinates are roots of unity (Kronecker's theorem).
We treat those solutions separately in Lemma~\ref{lem:zero}.
For each place \(v\) and each \(T\in\{X,Y,Z\}\), put
\[
 M_v=\max(|X|_v,|Y|_v,|Z|_v),\qquad
 \lambda_T(v)=\log\frac{M_v}{|T|_v}.
\]
By the product formula, \(\sum_v n_v\lambda_T(v)=H\) for each \(T\).
At a finite place at most one of the three quantities is positive,
since \(X+Y=Z\). We call the corresponding term small at \(v\).

For \(v\mid\ell\) with \(\ell\nmid m\), the field \(L\) is unramified
at \(v\). As all three terms are signed \(p\)-th powers, a positive
\(\lambda_T(v)\) is at least \(p\log\ell\). It follows that
\begin{equation}\label{eq:general-support}
 \sum_{\ell\nmid m}\ \sum_{\substack{v\mid\ell\\\lambda_T(v)>0}}
       n_v\log\ell\le h \qquad (T=X,Y,Z),
\end{equation}
where the outer sum runs over rational primes. This estimate and
the lower bound on positive \(\lambda_T(v)\) remain valid after any
finite extension of \(L\). Indeed the absolute values restrict to the
original ones and the local weights above a given place sum to its weight.

\begin{lemma}\label{lem:general-moduli}
Equality of the moduli of two coordinates at one complex embedding
implies equality at all embeddings. The three moduli cannot all be
equal. Furthermore,
\[
 h\ge \frac{\log 4}{6} .
\]
If two moduli are equal, then \(h\ge(\log 2)/2\).
\end{lemma}

\begin{proof}
Let \(r\) be a ratio of two coordinates and put \(u=r\bar r\).
Complex conjugation commutes with every embedding of \(L\), so
\(\sigma(u)=|\sigma(r)|^2\) for every \(\sigma\). If one of these
values is \(1\), then \(u=1\). If all three moduli were equal, we
would have \(|X/Y|=|1+X/Y|=1\) at infinity. Thus \(X/Y\) would be
a primitive cube root of unity. Then both \(X/Z\) and \(Y/Z\)
would be roots of unity, and so would \(x/z,y/z\), contrary to \(h>0\).

Choose a ratio for which \(u\ne1\). At each infinite place, writing
\(s=|u|_v>0\) and \(t=\min(s,1/s)\), we have
\[
 \frac{|u(1-u)|_v}{\max(1,|u|_v)^3}=t(1-t)\le\tfrac14 .
\]
At each finite place the quotient is at most one. Taking weighted
logarithms and using the product formula gives
\(\log 4\le3h(u)\le6h\), since \(h(r)\le h\) and \(h(\bar r)=h(r)\).

If two moduli are equal, reorder the three terms
and choose signs on \(X,Y,Z\) to keep \(X+Y=Z\), with
\(|X|_v=|Y|_v\) at infinity. We allow signed \(p\)-th powers for
this purpose, reordering \(x,y,z\) accordingly. Both heights are unchanged. Set \(b=(z/y)\overline{(z/y)}\).
We have \(b\ne1\), and at every infinite place
\[
 0<|b|_v=|1+X/Y|_v^{2/p}\le 4^{1/p}<6/5 .
\]
On \(0\le s\le1\) we have \(s(1-s)\le1/4\), and on \(1\le s\le6/5\)
we have \(s(s-1)\le6/25\). Thus \(|b(1-b)|_v\le1/4\) at infinity.
At finite places \(|b(1-b)|_v\le\max(1,|b|_v)^2\).
The product formula gives \(\log4\le 2h(b)\le4h\).
\end{proof}

\subsection{The spectral height estimate}\label{sec:general-upper}
We first assume \(H>46\). This holds automatically if \(p\ge400\)
by Lemma~\ref{lem:general-moduli}. We use Lemma~\ref{lem:balanced} over \(L\) or a quadratic extension
of \(L\). For a row \(W=(W_1,W_2)\), the three allowed determinants
are \(W_2,-W_1,W_1+W_2\). Whenever we prescribe \(c_v>0\) at one
of them, we verify that its absolute value is at most
\(e^{-c_v}\|W\|_v\). A unimodular completion then gives a denominator
of absolute value \(\|W\|_v\). For \(c_v=0\) we use a ratio of
coordinates with maximal denominator, with the sign fixed by the
determinant-one condition. In either case the resulting slope \(s_v\)
is integral and \(\nu_v(s_v)\ge c_v\).

If \(e_v\) is the absolute ramification index at \(v\mid\ell\),
then \eqref{jets} and the bound for the different permit
\begin{equation}\label{eq:general-epsilon}
   \epsilon_v=(1+\ord_\ell(e_v))\log\ell .
\end{equation}
Indeed the logarithmic derivative estimate gives
\(\nu_v(Ds_v)\ge\nu_v(s_v)-\epsilon_v\) for every jet.
At an unramified place with \(c_v=0\) the integral estimate in
\eqref{jets} permits \(\epsilon_v=0\).
We use the two bounds
\[
 L_v\le\epsilon_v/2,\qquad
 L_v\le\epsilon_v^2/(Bc_v)\quad(c_v>0)
\]
from Lemma~\ref{lem:balanced}. In \(L\) the ramification index at
\(\ell\mid m\) is \(\varphi(\ell^{a_\ell})\), where
\(a_\ell=\ord_\ell(m)\) \cite[Chapter~2]{Washington}.
Indeed roots of unity of order prime to
\(\ell\) generate an unramified local extension, and
\(\Phi_{\ell^{a_\ell}}(1+T)\) is Eisenstein at \(\ell\).

\subsubsection*{Case 1. The three moduli are pairwise distinct}

Suppose first that the three moduli are pairwise distinct. Take
\(W=(X,Y)\) over \(L\) and \(Q=[X:Y]\). The three determinants
are nonzero. At finite places \(\|W\|_v=M_v\), so we can take
\(c_v=\lambda_X(v)+\lambda_Y(v)+\lambda_Z(v)\), choosing the
determinant of the small term whenever there is one. Also
\[
 h(Q)\le H,\qquad h_*(Q)\le H ,
\]
since at infinity the square of the modified norm is
\((|X|_v^2+|Y|_v^2+|Z|_v^2)/3\).

To estimate the mass \(\mathcal C\), fix a term \(T\) and denote the
other two by \(U,V\). Choose the ratio \(r\) of the original coordinates
with \(r^p=\pm U/V\), and put \(u=r\bar r\ne1\). At an infinite place,
let \(t_v=\min(|u|_v,|u|_v^{-1})\). The reverse triangle inequality gives
\[
 |T|_v\ge\max(|U|_v,|V|_v)(1-t_v^{p/2}),
 \qquad M_v\le2\max(|U|_v,|V|_v).
\]
Since \(0<t_v<1\), this implies
\[
 \lambda_T(v)\le\log2-\log(1-t_v)
  =\log2+\log\frac{\max(1,|u|_v)}{|1-u|_v}.
\]
The last logarithm has weighted sum \(h(u)\) over all places and
is nonnegative at finite places. Its sum at infinity is therefore
at most \(2h\). Applying this to each of the three terms gives
\[
 \mathcal C\ge3H-6h-3\log2 .
\]
In particular,
\(\mathcal C-2h(Q)-2\log2\ge(1-6/p)H-5\log2>3/2\)
since \(H>46\). This verifies stability.

At places over \(\ell\mid m\), formula~\eqref{eq:general-epsilon}
gives \(\epsilon_v=a_\ell\log\ell\), with total loss at most
\(\tfrac12\log m\). At the other finite places take
\(\epsilon_v=0\) if \(c_v=0\) and \(\epsilon_v=\log\ell\) otherwise.
For \(c_v>0\) we then have \(L_v\le\log\ell/(Bp)\).
Summing \eqref{eq:general-support} over the three terms bounds the
loss outside \(m\) by \(3h/(Bp)<4.4h/p\). The choices have finite
support because each of \(X,Y,Z\) is a unit at almost all places.

Substitution in \eqref{balanced} gives
\[
 \big((3g-1)p-6g-4.4/p\big)h
 \le \Delta_m+3g\log2-0.0609 .
\]
In particular,
\begin{equation}\label{eq:general-three}
 (0.09278p-2.18558-4.4/p)h < \Delta_m+0.70 .
\end{equation}

\subsubsection*{Case 2. Two moduli agree}

Arrange \(|X|_v=|Y|_v\) at infinity as in the proof of
Lemma~\ref{lem:general-moduli}. In this case we only need the
finite contributions of \(X\) and \(Y\). To reduce the height of the
point in \eqref{balanced}, take
\[
 R^2=Y/Z,\qquad F=L(R),\qquad
 W=(1-R,2R),\qquad Q=[1-R:2R].
\]
We have \(R\ne0,\pm1\) since \(XYZ\ne0\), so the determinants
\(2R,-(1-R),1+R\) are nonzero. Also \([F:\Q]\le2d\) and
\(2h(R)=h(Y:Z)\le H\). At finite places
\(\|W\|_v\le\max(1,|R|_v)\). At infinity both norms are at most
\(2\max(1,|R|_v)\), as follows for the modified norm from
\(\|W\|_*^2=2/3+2|R|_v^2\). Thus
\[
 h(Q),\ h_*(Q)\le H/2+\log2 .
\]

At a finite place where \(Y\) is small, \(\nu_v(R)=\lambda_Y(v)/2>0\)
and \(\|W\|_v=1\). Take \(c_v=\lambda_Y(v)/2\) at \(2R\).
If \(X\) is small, then \(|R|_v=1\) and
\[
 (1-R)(1+R)=X/Z,\qquad
 \nu_v(1-R)+\nu_v(1+R)=\lambda_X(v).
\]
The smaller of the two valuations is at most \(\nu_v(2)\), since
the two factors sum to \(2\). Also \(\|W\|_v\ge|2|_v\).
Hence we may take
\[
 c_v=\max\{0,\lambda_X(v)-2\nu_v(2)\},
\]
using the factor with larger valuation when \(c_v>0\).
Use \(c_v=0\) at all remaining finite places. At infinity,
\(\lambda_X(v)=\lambda_Y(v)\le\log2\). Since
\(\sum_{v\nmid\infty}n_v\nu_v(2)=\log2\), we obtain
\[
 \mathcal C\ge(H-\log2)+\tfrac12(H-\log2)-2\log2
             =\tfrac32H-\tfrac72\log2 .
\]
This gives
\(\mathcal C-2h(Q)-2\log2\ge H/2-(15/2)\log2>3/2\),
as required for stability.

For \(v\mid\ell\) with \(\ell\mid 2m\), we can use
\[
 \epsilon_v=\big(\ord_\ell(m)+2\mathbf1_{\{\ell=2\}}\big)\log\ell .
\]
Indeed the ramification index over \(L\) divides two. For odd
\(\ell\mid m\) the value of \(\ord_\ell(e_v)\) is unchanged.
For \(\ell=2\) it increases by at most one, starting at zero if
\(m\) is odd. This proves the claim by \eqref{eq:general-epsilon},
with total loss at most \(\tfrac12\log m+\log2\).

At the remaining finite places \(F\) is tamely ramified. When \(c_v>0\),
take \(\epsilon_v=\log\ell\) as in \eqref{eq:general-epsilon}.
Here \(c_v=\lambda_X(v)\) or \(c_v=\lambda_Y(v)/2\), so the two
contributions to \(\sum n_v L_v\) are at most \(h/(Bp)\) and
\(2h/(Bp)\), respectively, by \eqref{eq:general-support}.

We check that \(\epsilon_v=0\) suffices for every other place outside
\(2m\). If no term is small, \(Y/Z\) is a unit, and adjoining its
square root is unramified because \(\ell\ne2\). The integral estimate
in \eqref{jets} applies to the slope. If \(Z\) is small, put \(A=1/R\).
Then \(\nu_v(A)=\lambda_Z(v)/2\ge(p/2)\log\ell\), so \eqref{jets}
gives \(\nu_v(DA)\ge(p/2-1)\log\ell\ge0\). The slope
\[
 \frac{2R}{1-R}=\frac{2}{A-1}
\]
has maximal denominator in the original coordinates since
\(|1-R|_v=|R|_v>1\). In the expression on the right, \(A-1\)
is a unit with integral derivative. The jet laws on integral
elements, applied to \((A-1)(A-1)^{-1}=1\), show that the inverse
also has integral derivative. Thus the slope has integral derivative
for every jet. This exhausts the cases with \(c_v=0\) outside \(2m\).

Using \([F:\Q]\le2d\) in \eqref{balanced} now gives
\[
 \big((\tfrac32g-\tfrac12)p-4.4/p\big)h
 \le\Delta_m+(\tfrac52+\tfrac72g)\log2-0.0609 .
\]
In particular,
\begin{equation}\label{eq:general-two}
 (0.04639p-4.4/p)h<\Delta_m+2.56 .
\end{equation}

\subsubsection{Consequences of the height estimate}
For \(m\ge3\) and real \(t\ge29\), put
\begin{equation}\label{eq:Ubound}
 U(m,t)=\max\left\{\frac{46}{t},
 \frac{\log m+0.70}{0.09278t-2.18558-4.4/t},
 \frac{\log m+2.56}{0.04639t-4.4/t}\right\}.
\end{equation}
The denominators are positive and increasing. By
\eqref{eq:general-three} and \eqref{eq:general-two}, any solution of
\(x^q+y^q=z^q\) over \(K_m\) with \(q\ge29\) and \(h>0\) satisfies
\(h\le U(m,q)\), including the case \(qh\le46\).

\begin{proposition}\label{largeheight}
If \(m\in\MM\) and \((x,y,z)\) is a nontrivial solution of
\(x^p+y^p=z^p\) over \(K_m\) with \(p\ge29\), then
\(h(x:y:z)<12\) and \(p<400\).
\end{proposition}
\begin{proof}
Here a nontrivial solution necessarily has positive height since \(K_m\)
is unramified at three and so contains no primitive cube root of unity.
To check the rounding in \eqref{eq:general-three} and
\eqref{eq:general-two}, use \(B^8=3/64\), so
\(0.68213080<B<0.68213081\). If \(H\le46\), the claims already
follow. Otherwise use \(\Delta_m\le\log28<3.333\). At \(p=29\)
both upper bounds are less than \(12\) and decrease thereafter.
At \(400\) they are respectively less than \(0.12\) and \(0.32\),
contradicting the corresponding lower bounds
\((\log2)/3\) and \((\log2)/2\) of Lemma~\ref{lem:general-moduli}.
\end{proof}

\subsection{The exponents 6, 8 and 9}\label{sec:low}
We now return to the four fields in Section~\ref{sec:strategy}.
Put \(k=\Q(i)\),
\(F_{16}=K_8=k(\sqrt2)\), \(F_{20}=k(\sqrt5)\) and
\(F_{28}=k(\sqrt{-7})\).
We prove the following statement independently of any height bound.
\begin{proposition}\label{prop:low-new}
For \(m\in\{16,20,25,28\}\) and \(n\in\{6,8,9\}\), the equation
\(x^n+y^n=z^n\) has no nontrivial solutions over \(K_m\).
\end{proposition}

\subsubsection{Elliptic curves and characters}
Use the following curves, indexed by their conductors. The first four
are those used in \cite[\S3.5]{MS}. The last is the model of the
cubic \(a^3+b^3=3\), obtained by
\(X=36/(a+b)\), \(Y=108(a-b)/(a+b)\) \cite{ECdata}.
\[
\begin{array}{c|ccccc}
 N&27&32&36&64&243\\ \hline
 Y^2-X^3&-432&4X&1&-4X&-3888
\end{array}
\]
For a primitive Dirichlet character \(\chi\) let \(d\) denote its
conductor. We give a finite nonvanishing certificate below.
An asterisk restricts to characters of order greater than two.
The entry \(8^-\) denotes only the odd primitive character modulo eight.
The integer \(1\) denotes the trivial character.
\begin{equation}\label{eq:tw-low}
\begin{array}{c|l|r|r}
 N & d &\text{count}&\text{lower bound for }|\Re(T\overline A)|\\ \hline
 27&1,4,5^*,7,16,20^*,25,28&36&0.083\\
 32&1,5^*,8,16,25,27&37&0.105\\
 36&1,4,5,8^-,16,20,25&29&0.122\\
 64&1,7^*,9&9&0.106\\
 243&1,4&2&0.359
\end{array}
\end{equation}
Let \(a_j\) be the Fourier coefficients of the normalized newform of
\(E_N\). In each test the form with coefficients \(a_j\chi(j)\) is
new of level \(D=\operatorname{lcm}(N,d^2)\). Indeed, twist one prime
at a time. At every prime \(\ell\mid d\) we have
\(2\ord_\ell d>\ord_\ell N\), and before twisting there the local
nebentypus is unramified. Apply \cite[Theorem~3.1(ii)]{ALtw}
in the form of \cite{LWtw}. Put
\[
 r=\exp(-2\pi/\sqrt D),\qquad
 A=\sum_{j\ge1}a_j\chi(j)r^j,\qquad
 T=\sum_{j\ge1}a_j\chi(j)r^j/j.
\]
For some phase \(w\), the Fricke transformation on the imaginary axis
reads \(f_\chi(i/(Dt))=wDt^2\overline{f_\chi(it)}\) for \(t>0\).
Evaluating at \(t=1/\sqrt D\) and splitting the Mellin integral there gives
\[
 A=w\overline A,\qquad L(E_N,\chi,1)=T+w\overline T,\qquad
 L(E_N,\chi,1)\overline A=2\Re(T\overline A).
\]
Thus each test proves nonvanishing without computing the phase.

The script \texttt{verify\_low.py} reproduces \eqref{eq:tw-low}.
Compute the \(a_j\) as in \cite[\S3.5]{MS} by point counts at good primes,
the prime-power recursion and multiplicativity. For \(E_{243}\) at
two the model \(v^2+v=u^3-61\), obtained from \(X=4u,\ Y=8v+4\),
gives \(a_2=0\). The bad primes are additive. In all cases
\(|a_j|\le j\) by the Hasse bound and the recursion, with
\(a_2=a_3=0\). Enumerate the characters on
\((\Z/d\Z)^\times\) and discard those factoring through any proper
divisor. Since \(D\le23328\), we have \(r<0.96\) and the error
in each sum after \(1500\) terms is at most
\[
 (25\cdot1501+600)(0.96)^{1501}<10^{-20}.
\]
Use intervals rounded outwards to multiples of \(10^{-36}\).
Machin's formula and the alternating arctangent series through
degree \(99\) with the next term bound enclose \(\pi\).
Use integer square roots after scaling for \(\sqrt D\).
For the exponential of a negative argument and for sine and cosine,
the degree \(100\) Taylor error is at most \(7^{101}/101!<10^{-36}\)
on the required range. Enlarge the rectangles for \(A,T\) by the
tail before taking the real product.

\subsubsection{Descent and torsion}
By modularity, \(E_N\) is a quotient of \(J_1(N)\) over \(\Q\).
By \cite[Corollary~14.3(2)]{Kat}, each tested character
is absent from the complexified Mordell--Weil group over a cyclotomic
field in which it occurs as a character of the Galois group.
Equivalently one can apply the result at its primitive conductor,
since the corresponding component is fixed by the kernel of restriction.
If all characters nontrivial on a subgroup are absent, then
\(\sigma P-P\) is torsion for each \(\sigma\) in that subgroup.
For \(E_{32},E_{64}\) one may freely multiply a tested odd-conductor
character by the quadratic character of conductor four. Indeed the
even coefficients vanish, and \(a_\ell=0\) at primes
\(\ell\equiv3\bmod4\) by pairing \(X\) with \(-X\) in the point
count. The recursion shows that the twist has identical coefficients.

The following reduction counts are obtained directly from the displayed models.
Each entry is a pair \((l,\#E_N(\F_l))\).
\[
\begin{array}{c|l}
27 &(5,6),(13,9),(29,30),(37,27),(41,42),(43,36),(101,102),(211,225)\\
32 &(5,8),(13,8),(17,16),(41,32),(97,80),(101,104),(109,104)\\
36 &(17,18),(41,42),(61,48),(97,84),(101,102)\\
64 &(5,4),(13,20),(17,16),(19,20),(29,20)\\
243&(5,6),(13,12)
\end{array}
\]
At a split prime of good reduction, torsion of order prime to the
residue characteristic injects into the reduced group.
At a totally ramified prime of good reduction, a torsion difference
\(\sigma P-P\) for an inertia element has order a power of the
residue characteristic by reduction to the origin.

For \(K_{25}/K_5\) the characters to be tested are exactly those of
conductor \(25\). The extension is totally ramified at \(5\), and
\(101\) splits completely with none of the first three orders there
divisible by \(5\). It follows that
\[
 E_N(K_{25})=E_N(K_5)\qquad(N=27,32,36).
\]
For the mixed conductors the same argument yields
\[
 E_{27}(K_{20})=E_{27}(F_{20}),\quad
 E_{32}(K_{20})=E_{32}(F_{20}),\quad
 E_{27}(K_{28})=E_{27}(k),\quad
 E_{64}(K_{28})=E_{64}(F_{28}).
\]
Indeed the tests for \(20\) use \(5^*,20^*\), and those for \(28\)
use \(7,28\) for \(E_{27}\) and \(7^*,28^*\) for \(E_{64}\).
The extensions over \(k\) are totally ramified above \(5,7\),
respectively. Use \(41,29\) to exclude the relevant torsion.
For \(E_{27}(K_{16})\), the tests at conductor \(16\) give descent
to \(F_{16}\) by total ramification at \(2\). There is no point of
order two since a cube root of \(432\) generates a nonnormal cubic
field and \(K_{16}/\Q\) is abelian.

The table also gives rank zero for \(E_{27},E_{32},E_{243}\)
over \(k\). Reduction at \(5,13\) bounds the torsion orders by
\(3,8,6\), respectively. For \(E_{243}\) the last bound reduces to
one. Indeed a point of order two requires \(X^3=3888\), while a
point of order three requires \(X=0\) or \(X^3=15552\) by the
division polynomial. Neither rational number is a cube in \(k\)
and \(-3888\) is not a square there. Thus over \(k\) the equation
\(a^3+b^3=3\) has no affine point, and the identification with \(E_{27}\)
shows that \(x^3+y^3=z^3\) has only the three trivial solutions
up to common scaling.
For \(E_{64}(k)\) the test at \(1\) and its identical twist at \(4\) give rank zero.
Reduction at \(5,17\) bounds the order by four, accounted for by the points
of order dividing two. Here the count at \(17\) also excludes any
\(5\)-primary torsion.

\subsubsection{The ninth powers}
Normalize \(x^9+y^9=1\), \(xy\ne0\). Then \(P=(x^3:y^3:-1)\)
belongs to the cubic \(U^3+V^3+W^3=0\), with origin \(O=(1:-1:0)\).
On \(U^3+V^3=1\), the isomorphism to \(E_{27}\) is given by
\(X=12/(U+V),\ Y=36(U-V)/(U+V)\).
No field \(K_m\) under consideration contains a nontrivial cube root of
unity, since it is unramified at three. Thus the coordinates \(x,y\)
descend with their cubes. At \(25\) we reduce to \(K_5\) and
\cite[Theorem~1.1]{MS}, while at \(28\) we reduce to \(k\).

For \(m=16,20\) we are left with \(x,y\in F_m\). Let \(\tau\)
generate \(\Gal(F_m/k)\). The trace \(P+\tau P\) is a trivial
\(k\)-point. Each of the three transpositions of the cubic coordinates
acts by \(P\mapsto T-P\) for a different trivial point \(T\).
Indeed a transposition is a nonidentity involution with fixed points,
hence is inversion followed by translation by the image of \(O\).
Thus after permuting the signed coordinates and renormalizing, we
have \(\tau x=y\), \(\tau y=x\). Put \(t=x^3+y^3,\ a=xy\), both in \(k\).
Then
\[
                 t^3-1=3a^3t,\qquad at\ne0.
\]
At each prime away from three the valuation of \(t\) is a multiple
of three by comparing valuations when \(t\) has a zero or pole.
At the unique prime \(3\) of \(k\) the valuation is zero or is
\(2\bmod3\), by the same comparison. Since \(\Z[i]\) is principal
and its units are cubes, \(t=c^3\) or \(9c^3\) with \(c\in k^\times\).
In the former case \(t^3+(-1)^3=3(ac)^3\), and in the latter
\(t^3+(-1)^3=(3ac)^3\). Both are impossible by the conclusions over \(k\).

\subsubsection{The sixth powers}
For \(x^6+y^6=1\), \(xy\ne0\), use the two points
\[
             P=(-x^2,y^3),\qquad Q=(-y^2,x^3)
                         \quad\text{on } E_{36}.
\]
Over \(K_{25}\) both descend to \(K_5\). Dividing cubes by squares
and using \cite[Theorem~1.1]{MS} finishes this case. Over \(K_{28}\)
the result for \(x^3+y^3=z^3\) suffices. Over \(K_{20}\) the \(E_{36}\) tests
at \(1,4,5,20\) give rank zero. Reduction at \(41,61\) bounds the
order by six, accounted for by
\(O,(-1,0),(0,\pm1),(2,\pm3)\). For the proposed pair one would
then have \(-x^2=-y^2=2\), which is impossible.

Over \(K_{16}\) the only possible character contributing to the rank
of \(E_{36}\) is the even primitive character modulo eight, corresponding
to \(\Q(\sqrt2)\). The torsion order divides six by reduction at \(17,97\),
so all torsion is rational. For \(\sigma\in\Gal(K_{16}/\Q(\sqrt2))\),
the torsion difference \(\sigma P-P\) is killed by the order of \(\sigma\)
since it is rational. It therefore equals \(O\) or \((-1,0)\), and
likewise for \(Q\). If either difference is zero, the square of one
coordinate and the cube of the other are fixed. The latter coordinate
is fixed, and the equation for the other elliptic point shows that a
nonzero difference there would preserve its \(X\)-coordinate.
Translation by \((-1,0)\) sends \(X\) to \(-1+3/(X+1)\), which
has no fixed value here since \(\sqrt3\notin K_{16}\).
Thus the differences are either both zero or both nonzero.

Suppose they are both nonzero. Writing \(u=x^2,\ v=y^2\), we get
\[
 u^3+v^3=1,\qquad (1-u)(1-\sigma u)=(1-v)(1-\sigma v)=3.
\]
At any prime over three, a pole of either \(u,v\) forces poles of both,
so both \(\sigma u,\sigma v\) would reduce to \(1\), which is impossible.
Hence \(u,v\) are integral above three. At such a prime with normalized
valuation \(w(3)=1\), we must have \(w(1-u)\le1\).
If \(w(1-u)=1\), then \(w(1-u^3)=2\) by binomial expansion,
contradicting \(1-u^3=v^3\). Thus \(w(1-u)=0\) at all primes
above three. This contradicts \((1-u)(1-\sigma u)=3\).
Both elliptic points therefore descend to \(\Q(\sqrt2)\), and so do
\(x,y\). Aigner's quadratic result~\cite{Aig69}, recalled in \cite[\S5]{JM}, excludes the point.

\subsubsection{The eighth powers}\label{sec:eighth}
For the smooth model of \(v^2=1+\epsilon u^4\), \(\epsilon=\pm1\),
use the isomorphism
\[
 X=2(1+v)/u^2,\qquad Y=2X/u,\qquad
 Y^2=X^3-4\epsilon X,\qquad u=2X/Y,\quad v=Xu^2/2-1.
\]
Write \(H\) for the case \(\epsilon=-1\), with origin \((0,1)\).
The bound for \(E_{32}(k)\) is exhausted by the eight points of
\(H(k)\) with \(u=0\), \(v=0\) or \(u=\infty\), including the two points
at infinity with \(v/u^2=\pm i\). For \(\epsilon=1\) the four
points of \(E_{64}(k)\) likewise preclude a point with both
coordinates finite and nonzero, since its \(Y\)-coordinate would
be nonzero.

Suppose \(x^8+y^8=1,\ xy\ne0\). Then
\((x^2,y^4),(y^2,x^4)\in H(K_m)\). For \(m=25\), the two squares
descend to \(K_5\), where the quartic has no nontrivial solutions by
\cite[\S3.5]{MS}. Over \(K_{16}\) the tests for \(E_{32}\) at
\(1,4,8,16\) give rank zero. Reduction at \(17,97\) bounds the order
by sixteen. The eight additional points have \(u^4=-1,\ v=\pm\sqrt2\).
Consequently \(x^8=y^8=-1\), a contradiction.

At \(m=20\) the two squares lie in \(F_{20}\) by descent on \(E_{32}\).
At \(m=28\) apply the positive-sign model to
\((x^2/y^2,1/y^4)\). Descent on \(E_{64}\) puts these coordinates
in \(F_{28}\). Since \(K_{28}/F_{28}\) has degree three and \(i\in F_{28}\),
a fourth root in \(K_{28}\) of a nonzero element of \(F_{28}\)
already lies in \(F_{28}\). Thus both squares again lie in \(F_m\).

Put \(u=x^2,\ t=y^2\) in \(F=F_m\) and write
\(\tau\) for the nontrivial element of \(\Gal(F/k)\), \(N\) for its norm.
For \(m=28\), \(N(u)\) is a square in \(k\) since \([K_{28}:F]=3\) and \(x^2\in F\) imply \(x\in F\).
For \(m=20\), let \(\sigma\) generate the cyclic group \(\Gal(K_{20}/k)\)
of order four. Since \(\sigma^2 x=\pm x\), the element \(x\sigma x\)
is either fixed or negated by \(\sigma\), hence in \(k\) or in
\(\sqrt5\,k\). Squaring it gives
\(N(u)\in k^{\times2}\cup 5k^{\times2}\). The same holds for \(t\).

The point \(P=(u,v)=(u,t^2)\) on \(H\) satisfies \(\tau P=T-P\)
for some \(T\in H(k)\). The eight maps \(P\mapsto T-P\) are
\[
 \begin{gathered}
 (-u,v),\quad(u,-v),\quad
 (\eta i/u,\eta i v/u^2)\quad(\eta=\pm1),\\
 \left(\frac{e v}{1+e^2u^2},
       \frac{2e^{-1}u}{1+e^2u^2}\right)\qquad(e^4=1).
 \end{gathered}
\]
Indeed each preserves the equation and is an involution acting by
\(-1\) on \(du/v\), as direct substitution shows. Thus each is
inversion followed by translation, and the images of the origin are
distinct. The reciprocal maps give \(N(u)=\pm i\), while the last
four give \(N(t)^2=\pm2N(u)\) by dividing the second coordinate by
the first. Neither is possible in the two indicated square classes
over \(k\), since none of \(\pm i,\pm5i,\pm2,\pm10\) is a square there.
Hence \(\tau u=\pm u\), and likewise \(\tau t=\pm t\).
If either is fixed we get a point on \(H(k)\) with both coordinates
finite and nonzero. If both are negated then
\((u/t,1/t^2)\) is such a point on the positive-sign model over \(k\).
Both alternatives have been excluded. This completes the proof of
Proposition~\ref{prop:low-new}.

\subsection{Proof of Theorem~\ref{thm:low}}\label{sec:exceptions}
We now allow \(3\mid m\), keeping the elliptic curves of
Section~\ref{sec:low} and the notation \(k=\Q(i)\).

\subsubsection{The Fermat cubic}\label{sec:allcubics}
\begin{proof}[Proof of Theorem~\ref{thm:low}\textup{(i)}]
For the primes in the list, use \cite[\S3.5]{MS} and the inclusions
\(K_d\subseteq K_m\) for \(d\mid m\). For \(8\) use
\[
             (2+\sqrt{-2})^3+(2-\sqrt{-2})^3=(-2)^3,
             \qquad \sqrt{-2}=\zeta_8+\zeta_8^3.
\]
For \(9\) put \(\xi=\zeta_9\), \(v=\xi+\xi^{-1}\),
\(u=v-1\), \(d=\xi^5-\xi^{-5}\). Then \(v^3-3v+1=0\), so
\(u^3+3u^2=1\), and \(d^2=u-1\). Consequently
\[
          (1+ud)^3+(1-ud)^3=2+6u^2(u-1)=(2u)^3.
\]
Here \(u\ne0\) is real and \(d\) is purely imaginary.

Among the remaining indices prime to three the fields are contained
in \(K_{28}\) or \(K_{13}\). The preceding descent on \(E_{27}\)
shows that every solution of \(x^3+y^3=z^3\) over \(K_{28}\)
is defined over \(\Q(i)\) up to common scaling and is therefore
trivial. For \(K_{13}\) we apply \cite[Theorem~1.1]{MS}.

The remaining indices divisible by three are \(3,6,12,21\).
It suffices to consider \(K_{12}\) and \(K_{21}\). For \(e=4,7\)
each character of \(K_{3e}\) is a character \(\chi\) of \(K_e\)
or its product with the nontrivial character modulo three.
Taking primitive representatives, the two twists of \(E_{27}\)
have identical Fourier coefficients. Indeed, \(a_3=0\), and
\(a_\ell=0\) for primes \(\ell\equiv2\bmod3\), since cubing
permutes the residue field (at two use the smooth model).
The recursion and multiplicativity imply \(a_j=0\) unless
\(j\equiv1\bmod3\). The tests for \(E_{27}\) at \(1,4,7\) in
\eqref{eq:tw-low} therefore give rank zero over both fields.
The good split reduction counts \((13,9),(37,27)\) for \(K_{12}\)
and \((43,36),(211,225)\) for \(K_{21}\) bound each torsion order
by nine. Each field contains the cube roots of unity, so three choices
of a zero coordinate and three possibilities for the other ratio
already account for nine distinct points. This proves part \textup{(i)}.
\end{proof}

\subsubsection{The Fermat quartic}\label{sec:more-quartic}
We prove part \textup{(ii)} together with a description of all
the points when \(7\mid m\) and \(3\nmid m\).

\begin{proposition}\label{prop:more-quartic}
Let \(1\le m\le31\) with \(7\mid m\) and \(3\nmid m\).
The solutions of \(x^4+y^4=1\) with \(x,y\in K_m^\times\)
are precisely the pairs
\[
 \left(\epsilon\frac{1+\sqrt{-7}}{2},
       \delta\frac{1-\sqrt{-7}}{2}\right),
 \qquad \epsilon,\delta\in\mu_4(K_m),
\]
and their interchanges.
\end{proposition}

\begin{proof}[Proof of Theorem~\ref{thm:low}\textup{(ii)} and Proposition~\ref{prop:more-quartic}]
For \(7\mid m\) take the displayed pair with
\(\epsilon=\delta=1\) using \(\sqrt{-7}\in K_7\). For \(15\mid m\)
take the pair
\[
 \left(\frac{2+\sqrt5+\sqrt{-3}}2,\frac{2+\sqrt5-\sqrt{-3}}2\right).
\]
Its fourth powers sum to
\(((3+2\sqrt5)^2-3(2+\sqrt5)^2)/2=1\).
For \(24\mid m\) use \((\zeta_{24},\zeta_{24}^{-1})\).
These constructions give nontrivial solutions for all the indicated
multiples of \(7\), \(15\) and \(24\).

For the converse and the additional classification, the prime-conductor
cases follow from \cite[\S3.5]{MS}. After the field inclusions of
Section~\ref{sec:strategy} it remains to check \(16,20,25,28\) and the indices
divisible by three that are not already covered by a construction.
The latter are \(3,6,9,12,18,27\), and their fields lie in
\(K_{12}\) or \(K_{27}\).

Write \(u^4+t^4=1\) with \(ut\ne0\). The points
\((u,t^2),(t,u^2)\) on \(H\) descend to \(K_5\) at \(m=25\)
and to \(F_{20}\) at \(m=20\) by the calculations for \(E_{32}\).
The first case is excluded by the quartic result over \(K_5\).
For \(m=16\) the list of sixteen points on \(H\) forces
\(u^4=t^4=-1\), which is impossible.
For \(m=28\), descent on \(E_{64}\) puts
\((u/t,1/t^2)\) in \(F_{28}\). Since \([K_{28}:F_{28}]=3\),
we obtain \(u,t\in F_{28}\).

For \(K_{27}\) we have
\[
 E_{32}(K_{27})=E_{32}(K_9),\qquad
 E_{64}(K_9)=E_{64}(K_3).
\]
In the first equality the characters nontrivial on the relative
group have conductor \(27\), and in the second they have conductor
\(9\). Thus \eqref{eq:tw-low} makes the corresponding differences
torsion. Both extensions are totally ramified over three, where
the curves have good reduction. The split counts \((109,104)\)
and \((19,20)\), respectively, rule out torsion of order three.
The two points on \(H\) therefore give \(u,t\in K_9\). On the
positive-sign model \((u/t,1/t^2)\) then descends to \(K_3\).
Since \([K_9:K_3]=3\), both \(t\) and \(u\) belong to \(K_3\subset K_{12}\).

The remaining fields \(F_{20},F_{28},K_{12}\) are quadratic over
\(k=\Q(i)\). In fact let \(F/k\) be any quadratic extension,
with involution \(\tau\) and norm \(N\), and suppose \(u,t\in F\).
If \(\zeta_8\in F\) then \(F=K_8\subset K_{16}\), already excluded.
Otherwise apply the eight maps of Section~\ref{sec:eighth} to \((u,t^2)\) and \((t,u^2)\).
The map \((u,-t^2)\) would give \(\tau t=\pm it\), impossible
since \(\tau^2=1\). The map \((-u,t^2)\) gives \(\tau t=\pm t\).
If \(t\) is fixed then \((t,u^2)\in H(k)\), while if it is negated
then \((u/t,1/t^2)\) belongs to the positive-sign model over \(k\).
Both contradict the descriptions over \(k\). The reciprocal maps
would give \((u\tau(t)/t)^2=\pm i\), impossible since \(F\) contains no primitive eighth root of unity.

We are left with the last four maps for both orderings. Their
parameters \(e,f\in\mu_4(k)\) satisfy
\[
 N(t)^2=2e^{-2}N(u),\qquad N(u)^2=2f^{-2}N(t).
\]
Thus \(N(u)^3=8e^{-2}\) and \(N(u)=2e^2\), since \(k\) has
no primitive cube root of unity. Put \(X=eu\). Then
\[
 \tau X=2/X,\qquad (\tau X)^2=\frac{t^4}{(1+X^2)^2}
      =\frac{1-X^2}{1+X^2}.
\]
Consequently
\[
 0=X^4+3X^2+4=(X^2-X+2)(X^2+X+2).
\]
The same holds for \(ft\). Thus \(F=k(\sqrt{-7})=F_{28}\), excluding
both \(F_{20}\) and \(K_{12}\). In \(F_{28}\), writing
\(a=(1+\sqrt{-7})/2\), the two coordinates must each be
a fourth root of unity times \(a\) or \(\bar a\).
Since \(a^4+\bar a^4=1\) and \(a^4\ne\bar a^4\), the two
choices must be opposite, and all stated pairs work.
\end{proof}

\begin{corollary}\label{cor:four}
Let \(F\) be a quadratic extension of \(\Q(i)\).
The equation \(x^4+y^4=z^4\) has no nontrivial solutions over \(F\)
unless \(F=\Q(i,\sqrt{-7})\). In this case all nontrivial
solutions, normalized by \(z=1\), are given by the formula in
Proposition~\ref{prop:more-quartic}.
\end{corollary}

\begin{proof}
The last involution argument in the proof of
Proposition~\ref{prop:more-quartic} applies to every quadratic
extension of \(k\) other than \(K_8\). The case \(K_8\) was
excluded separately in the same proof.
\end{proof}

\section{Proof of Theorem~\ref{all}}\label{sec:proofs}
By the reduction in Section~\ref{sec:strategy}, the remaining
assertion is the following.

\begin{main}\label{newfields}
Let \(m\in\{16,20,25,28\}\). For every integer \(n\ge5\),
the Fermat equation \(x^n+y^n=z^n\) has no nontrivial solutions
over \(K_m\).
\end{main}

Proposition~\ref{prop:low-new} settles \(n=6,8,9\). It remains to
treat the prime exponents \(q\ge5\). Throughout this section put
\(K=K_m\), \(m\in\MM\). We use the fact that \(K\) has class number
one~\cite{MM}. For odd \(q\), changing the sign of \(z\) gives
\begin{equation}\label{signed}
                x^q+y^q+z^q=0,\qquad xyz\ne0.
\end{equation}

\subsection{Prime exponents dividing the conductor}\label{sec:ramified}
\begin{proposition}\label{ramified}
If \(q\ge5\) and \(q\mid m\), then \eqref{signed} has no solution in \(K\).
\end{proposition}
\begin{proof}
For \(m=25,\ q=5\), apply Kolyvagin \cite[Theorem~4]{Kol2}
to \(\Q(\zeta_{5^2})\). The prime \(5\) is regular, so that the
parameter \(\varphi_1\) of that theorem is at least one.
In the remaining cases \(K=\Q(i,\zeta)\) with
\(\zeta=\zeta_q\), \(q=5,7\). Set \(\pi=\zeta-1\).
Write \(v\mid q\) for the normalized valuations with \(v(\pi)=1\),
and \(k_v\) for their residue fields. For \(5\) the two places are
interchanged by complex conjugation, both with residue field \(\F_5\).
For \(7\) there is one place with residue field
\(\F_{49}\), on which conjugation acts by Frobenius.

\smallskip\noindent\emph{A coefficient comparison.}
Suppose \(A\in K^\times\) is a unit at all \(v\mid q\), with
\(q\mid w(A)\) at every other finite place. By principalizing ideals,
\(A=UB^q\) with \(U\) a global unit. By Kronecker's theorem,
\(U/\bar U\) is a root of unity. At \(v\) use the truncated expansion
\[
 \OO_{K_v}/q\OO_{K_v}\simeq k_v[T]/(T^{q-1}),\qquad
              \zeta=\exp(T).
\]
This follows from total ramification over the unramified part and
the invertible substitution \(T=\log(1+\pi)\). For a unit take the
logarithm after dividing by its constant coefficient, and denote its
coefficient of \(T^j\) by \(\ell_{v,j}\). A \(q\)-th power reduces to
a constant and a root of unity has logarithm linear in \(T\).
Conjugation takes \(T\) to \(-T\). Hence
\begin{equation}\label{comp}
  \ell_{v,j}(A)=(-1)^j\overline{\ell_{\bar v,j}(A)}
                           \qquad (2\le j\le q-2),
\end{equation}
where the bar on the right is the induced residue field map.

\smallskip\noindent\emph{A zero coordinate at every place over \(q\).}
Scale the triple locally to have minimum valuation zero. At any place,
at most one coordinate can then vanish in the residue field.
Away from \(q\) the factors \(x+\zeta^a y\) are pairwise coprime
after such scaling, and their product is \(-z^q\).
Thus ratios of these factors have valuations divisible by \(q\)
away from \(q\).

Suppose first that all coordinates are units at \(v\mid q\).
Put \(u=y/(x+y)\) and let \(t\) be its reduction. Then \(t\ne0,1\)
and \(-z/(x+y)\equiv1\bmod\pi\). The binomial expansion gives
\(u^q+(1-u)^q\equiv1\bmod\pi^q\), so \(t\) is a zero of
\[
 M_q(X)=\frac{X^q+(1-X)^q-1}{qX(X-1)}\pmod q.
\]
For \(q=5\) this is \(X^2-X+1\), without roots in \(\F_5\).
For \(q=7\) it is \((X+2)^2(X+4)^2\), giving \(t=3,5\).
Here there is only one place over \(7\). Apply \eqref{comp} to
\((x+\zeta^a y)/(x+y)\). The cubic coefficient in
\(\log(1+u(T)(\exp(aT)-1))\) has degree at most three in \(a\),
with leading coefficient \(t(1-t)(1-2t)/6\in\F_7^\times\).
Its trace to \(\F_7\) cannot vanish for all seven values of \(a\),
contrary to \eqref{comp}.

\smallskip\noindent\emph{Depth at a zero coordinate.}
Suppose \(z\) vanishes at \(v\) and put \(t=-x/y\).
All \(v(t-\zeta^j)\ge1\), with at most one greater than one.
If there is such an index \(k\), then
\[
 v(t-\zeta^k)=v(t^q-1)-(q-1)\ge q+1
\]
since \(v(t^q-1)=qv(z/y)\). In particular \(v(z/y)\ge2\).
The index exists for \(5\) since the linear coefficient of \(t\)
belongs to \(\F_5\).

For \(7\), if there is no such index, write
\(t=1+cT+dT^2+eT^3+\cdots\) with \(c\in\F_{49}\setminus\F_7\).
After cancelling \(T\), the quadratic log coefficient of
\((t-\zeta^a)/(t-\zeta^b)\) is \(L(a)-L(b)\), where
\[
 L(X)=\frac{e-X^3/6}{c-X}-\frac{(d-X^2/2)^2}{2(c-X)^2}.
\]
By \eqref{comp}, \(L-L^{(7)}\) is constant on \(\F_7\), where the
superscript acts on coefficients. Clearing denominators gives a
polynomial of degree at most six after subtracting the constant.
It vanishes identically. The possible poles \(c,c^7\) are distinct,
so \(L\) has no pole. The double and simple pole conditions give
\(d=c^2/2,\ e=c^3/6\). But now \(L=(c-X)^2/24\), and
\(L-L^{(7)}\) is nonconstant. This proves existence also for \(7\).

\smallskip\noindent\emph{Compatibility for \(5\).}
If different coordinates vanish, permute them so that \(z\)
vanishes at \(v\) and \(x\) at \(\bar v\). Thus \(\bar v(t)\ge2\).
For \(a,b\ne k\) the ratio \(A=(t-\zeta^a)/(t-\zeta^b)\)
is a unit above \(5\). At \(v\) replace \(t\) by \(\zeta^k\) to obtain
\[
             \ell_{v,2}(A)=\frac{(a-k)^2-(b-k)^2}{24}.
\]
Indeed the error after cancellation has order at least five,
and \(\log((\exp X-1)/X)=X/2+X^2/24+\cdots\).
At \(\bar v\) its quadratic coefficient is zero, since the correction
from \(t\) is the same for \(a,b\) through degree two. Taking
\(a=k+1,\ b=k+2\) contradicts \eqref{comp}. If \(z\) vanishes at
both places with indices \(k,k'\), take distinct \(a,b\) avoiding
both. The same formula gives \(2(a-b)(k-k')=0\), so \(k=k'\).

\smallskip\noindent\emph{Descent.}
After multiplying \(t\) by \(\zeta^{-k}\) we have
\begin{equation}\label{invar}
 t\ne0,\quad t^q\ne1,\qquad
 D_v=v(1-t)\ge q+1\ (v\mid q),\qquad q\mid w(1-t^q)\ (w\nmid q)
\end{equation}
at all finite places. We descend within this set. Put
\[
 \lambda_a=(1-\zeta^a)(1-\zeta^{-a}),\quad
 F_a=(t-\zeta^a)(t-\zeta^{-a})=(1-t)^2+\lambda_a t,\qquad
 R=\frac{\lambda_2 F_1}{\lambda_1 F_2}.
\]
Away from \(q\) the \(\lambda_a\) for \(a=1,2\) and
\(1-\lambda_2/\lambda_1=-(1+\zeta+\zeta^{-1})\) are units.
At any such place where \(t\) is integral, at most one factor
\(t-\zeta^a\) has positive valuation, necessarily divisible by \(q\).
At a pole they all have equal valuation. Thus \(q\mid w(R)\) and,
using
\[
                    1-R=(1-\lambda_2/\lambda_1)(1-t)^2/F_2,
\]
also \(q\mid w(1-R)\) for \(w\nmid q\).
At \(v\mid q\) we have \(v(F_2)=2\) and \(v(1-R)=2D_v-2\ge2q\).
The local logarithm and exponential give a \(q\)-th root there
since division of the logarithm by \(q\) leaves valuation greater
than one. The cyclic extension obtained by adjoining a \(q\)-th
root of \(R\) is everywhere unramified and hence trivial by class
field theory. Write \(R=t_1^q\), with \(t_1\ne0,\ t_1^q\ne1\).

At each \(v\mid q\), all \(q\) factors of \(t_1^q-1\) vanish modulo
\(\pi\) and their depths sum to at least \(2q\). Since distinct roots
are at distance of valuation one, precisely one factor has depth
\(2D_v-q-1\ge q+1\). For \(5\) its index is the same at both places
by the preceding comparison, which uses only these depths and
\(q\mid w(1-t_1^q)\) away from \(q\). Rotating \(t_1\) by a root of
unity therefore restores \eqref{invar}.
For the absolute logarithmic height the homogeneous pair defining
\(R\) has integral coefficients, with sum of absolute values at most
\(16\) in each form at each embedding. Hence
\[
 qh(t_1)\le 2h(t)+4\log 2,\qquad
 h(t)\ge h(1-t)-\log2\ge\frac{q+1}{q-1}\log q-\log2 .
\]
The last estimate uses all places over \(q\) in the height of
\(1/(1-t)\). Iteration forces the upper limit of the heights to be
at most \(4\log2/(q-2)\), strictly below the displayed lower bound
for both primes. This is a contradiction.
\end{proof}

\subsection{Simultaneous reduction at the exponent}\label{sec:patterns}
We may now suppose that \(q\nmid m\). By
Proposition~\ref{largeheight} it suffices to consider \(5\le q<400\).
We resume the notation for \(L=K(\zeta_q)\) and its Galois group
from Section~\ref{sec:red}, and use the character tests of
Section~\ref{sec:stick}.

The sign change in \eqref{signed} preserves height. At each finite place of \(K\),
scale locally so that the minimum coordinate valuation is zero.
At most one coordinate can then have positive valuation. All
statements about vanishing, units and valuations of individual
linear factors use this local convention. The ratios used globally
are independent of these choices. Put \(A=\OO_K/q\OO_K\) and
read the reduction in each factor using its local representative.
It is reduced because \(q\nmid m\). In \(A\) one has \(x+y+z=0\) by
injectivity of Frobenius. Over \(\Fbar\) there are \(\varphi(m)\) components,
permuted regularly by \(G_m\). We pair each component with the one
obtained by \(c_m\), denoting this operation by a bar.

\begin{proposition}\label{prop:patterns}
For \(5\le q<400,\ q\nmid m\), any solution of \eqref{signed}
has one of the following two reductions.
\begin{enumerate}
\item[\textup{(D)}] The same coordinate vanishes in all \(\varphi(m)\) components.
\item[\textup{(E)}] In each component, up to a common scalar, the signed
coordinates are \(1,\rho,\rho^2\) in some order, with \(\rho\) a
primitive cube root. Conjugation \(c_m\) inverts each ratio of
distinct coordinates.
\end{enumerate}
\end{proposition}

\begin{proof}
Choose \(b\) generating \(\F_q^\times\), with \(1<b<q\). Consider
\[
        \alpha=\frac{x+\zeta^b y}{x+\zeta y}.
\]
Away from \(q\), any two factors in
\(\prod_{a=0}^{q-1}(x+\zeta^a y)=-z^q\) are coprime, since differences
of distinct \(q\)-th roots are units there. Each valuation is thus a
multiple of \(q\). Above \(q\), set \(\pi=\zeta-1\) and use
\(v(\pi)=1,\ v(q)=q-1\) in \(L\).
If \(z\) is a unit, then \(x+y\) is a unit. If \(z\) vanishes in the
residue field, \(x,y\) are units and, for the valuation in \(K\)
normalized by \(\ord(q)=1\),
\begin{equation}\label{eq:lte}
           \ord(x+y)=q\ord(z)-1\ge q-1 .
\end{equation}
Indeed, expanding \(x^q+y^q\) around \(x=-y\), the linear term has
strictly smallest valuation. In this case each \(x+\zeta^a y\), \(a\ne0\),
has \(v=1\). Hence \(\alpha\) is a unit above \(q\) and \([\alpha]\in\SSS\).
In the latter case
\[
 \alpha-\frac{\zeta^b-1}{\zeta-1}
   =\frac{(x+y)(\zeta-\zeta^b)}{(x+\zeta y)(\zeta-1)}
   \equiv0\pmod{q\OO_{L,v}},
\]
since the valuation is at least \((q-1)^2-1\ge q-1\).

\smallskip\noindent\emph{Extracting coefficients.}
We have
\[
   \OO_L/q\OO_L=A[T]/(T^{q-1}),\qquad \zeta=\exp T ,
\]
by the cyclotomic polynomial modulo \(q\) and the inverse substitutions
\(T=\log(1+\pi)\), \(\pi=\exp T-1\), truncated in degrees below \(q-1\).
For a class represented by units at all places above \(q\), with reduction
\(f(T)\), take
\[
             D_k(f)=k!\,[T^k]\log(f(T)/f(0)),\qquad 1\le k\le q-2.
\]
These are additive on products and kill \(q\)-th powers, since a
\(q\)-th power of a unit reduces to a constant. They therefore act on
the \(\Delta\)-stable subspace of \(\SSS\) admitting these representatives.
If \(\zeta\mapsto\zeta^a\), the parameter \(T\) goes to \(aT\).
Thus the \(G_q\)-character of the target is \(b'\mapsto (b')^k\), and \(G_m\)
acts on \(A\) in the usual way.

Write \(D_k(\alpha)=(b^k-1)c_k\), where the scalar is nonzero.
Componentwise, if \(z\ne0\) in the residue field, put \(t=y/(x+y)\)
and \(w=t(1-t)\). Then \(c_k\) is the \(k\)-th derivative at zero of
\(\log(1+t(\exp T-1))\). In particular
\[
 c_1=t,\qquad c_2=w,\qquad c_3=w(1-2t).
\]
If \(z=0\) in the residue field, the reduced geometric sum
\((\zeta^b-1)/(\zeta-1)\), divided by \(b\), is \(H(bT)/H(T)\)
with \(H(T)=(\exp T-1)/T\). Hence use instead
\(\log((\exp T-1)/T)\), giving \(c_1=1/2,c_2=1/12,c_3=0\).
Here we cancel the factor \(T\) in the power series before reduction,
so these coefficients only involve factorials through \((k+1)!\).

\smallskip\noindent\emph{Even coefficients.}
Apply Lemma~\ref{lem:table} to each cyclic ordering.
At even \(i\) with \(H_i=1\), the part of \(\SSS\) on which \(G_q\)
acts by \(b'\mapsto (b')^i\) and \(c_m\) acts by \(-1\) is zero by
\eqref{eq:kummer} and the odd unit calculation. Hence \(c_i=\bar c_i\). Ordinarily use \(i=2\).
If \(H_2\ne1\), use the three replacement indices from Lemma~\ref{lem:table}.
When \(z\ne0\) the recurrence
\(c_{k+1}=t(1-t)\,dc_k/dt\), obtained by differentiating the generating
series, gives
\begin{align*}
 c_4&=w-6w^2,\\
 c_6&=w-30w^2+120w^3,\\
 c_8&=w-126w^2+1680w^3-5040w^4,\\
 c_{10}&=w-510w^2+17640w^3-151200w^4+362880w^5 .
\end{align*}
If different \(w,w'\) give equal \(c_4,c_6\), dividing differences by
\(w-w'\) gives \(w+w'=1/6\) and \(ww'=-1/180\).
The divided differences of \(c_8\) and \(c_{10}\) then equal \(10/3\)
and \(-84/5\), respectively, nonzero at the primes in question.
If \(z=0\) in the residue field, the special expansion gives
\(c_2=1/12\ne0\). In the cases where we use the replacement vector,
we have \(q\ge13\) and the same expansion gives \(c_4=-1/120\ne0\).
Thus the test value \(c_2\), or the replacement vector
of the three indicated even coefficients, is zero precisely when \(x\) or \(y\) vanishes.
For the replacement vector use separation
from \(w=0\). Across all three cyclic orderings the zero pattern
therefore identifies the vanishing coordinate, if any. Conjugate
components have the same pattern. In a pair with no vanishing
coordinate, equality of the even tests gives
\[
                         \bar t=t\quad\text{or}\quad \bar t=1-t .
\]

\smallskip\noindent\emph{Odd coefficients.}
Since \(H_3(1)\ne0\), there is no summand of index three and trivial \(G_m\)-character in the odd part of \(\SSS\), so
the sum of \(c_3\) over the components is zero.
Suppose first that \(H_1=1\). The only part of \(c_1+\bar c_1\) left by the odd
tests is the trivial \(G_m\)-character. Thus this sum is constant.
If a coordinate vanishes somewhere, rotate so that it is \(y\).
Then \(c_1+\bar c_1=0\) on that pair, hence everywhere. A pair without
zeros would give \(2t\) or \(1\), both nonzero. A pair where \(x\) or
\(z\) vanishes gives \(2\) or \(1\). This proves (D).

Otherwise all entries are nonzero. If \(c_1+\bar c_1\ne1\) for some
ordering, every pair must have \(\bar t=t\), with the same
\(t\ne1/2\) across all components. The sum of \(c_3\) is then
\(\varphi(m)w(1-2t)\ne0\), a contradiction. Thus \(\bar t=1-t\) in every
ordering.

Suppose \(H_1\ne1\). If a coordinate vanishes somewhere, rotate
it to \(z\). For \(q\ge29\) a single place of degree
\(f=\ord_m(q)\) already gives
\[
 h(x:y:z)+\log2\ \ge\ h(1+x/y)\ \ge\
 \frac{f}{\varphi(m)}(q-1)\log q
\]
by \eqref{eq:lte}. For the pairs
\((16,29),(16,31),(16,37),(25,61),(28,61),(28,139)\) the values
of \(f\) are \(4,2,4,5,6,2\), respectively. The resulting lower
bounds on \(h\) exceed \(25\), contrary to Proposition~\ref{largeheight}.
For \((16,13)\) the subgroup generated by \(13\) and \(-1\) is
\(G_{16}\), so the coincidence of the zero pattern under conjugation
and Frobenius gives (D).

For \((25,11)\), a component without zeros would give a root of
\(M_{11}\) in \(\F_{11^5}\). Indeed lift \(t\) to \(u=y/(x+y)\)
and use \(u^{11}+(1-u)^{11}\equiv1\bmod 11^2\), as in the proof of
Proposition~\ref{ramified}. Modulo \(11\),
\[
 M_{11}(T)=(T^2+T+1)(T^2+8T+3)(T^2-T+1)(T^2-T+4),
\]
a product of irreducible quadratics. Thus all components have a zero.
The values of \(c_1+\bar c_1\) now belong to \(\{0,1,2\}\) and the
sum is fixed by \(\tau_{11}=\tau^{16}\), acting by Frobenius on
\(A\). The only possible nontrivial \(\tau\)-eigenvalues are
\(3,4\) by Lemma~\ref{lem:table}, both of order five. Neither survives
the fixed-space condition, so the sum is constant for each ordering.
This again gives (D).

If \(H_1\ne1\) and there are no zeros, use \(H_3=1\) whenever
available. It implies \(c_3+\bar c_3=0\) pairwise, hence
\(2w(1-t-\bar t)=0\). At \((16,37),(25,61)\) the same
antisymmetry holds for \(c_7,c_9\). If \(\bar t=t\) then both vanish.
Their gcd in \(\F_q[t]\) is proportional to \(t(1-t)(1-2t)\)
at both primes, by the recurrence above and the Euclidean algorithm
(\texttt{cumulant} in \texttt{check\_HD.py}). Thus \(\bar t=1-t\)
also in these cases.

For all cases above where \(\bar t=1-t\) was obtained on each
nonvanishing pair, the argument applies to every cyclic ordering.
In this case a cyclic permutation sends \(t\) to \(1/(1-t)\).
Applying the same relation to this slope gives
\[
                \frac1t+\frac1{1-t}=1,\qquad t^2-t+1=0 .
\]
Since \(t=-y/z\), this proves the cube-root assertion, including the
inversion under conjugation.

\end{proof}

\begin{corollary}\label{noE25}
For \(m=25\), case \textup{(E)} is impossible for \(5\le q\le23\),
\(q\nmid m\).
\end{corollary}
\begin{proof}
For \(q=7,11,13,17,19,23\) the orders of \(q\) modulo \(25\)
are \(4,5,20,20,10,20\), respectively. For \(11\) the residue field
contains no primitive cube root. In the other cases \(q^{f/2}\)
is \(-1\) modulo \(25\) but \(1\) modulo \(3\), where \(f\) is the
order. Thus conjugation would fix the cube roots, a contradiction.
\end{proof}

\subsection{Eliminating prime exponents at least 29}\label{sec:large}
\begin{proposition}\label{allbig}
For \(m\in\MM\), there is no solution of \eqref{signed} at a prime
exponent \(q\ge29\).
\end{proposition}
\begin{proof}
Put \(h=h(x:y:z)\). Proposition~\ref{largeheight} gives \(q<400\)
and \(h<12\). Thus Proposition~\ref{prop:patterns} applies.
For any nonzero \(a\in K\) satisfying \(\ord_v(a)\ge d\ge0\) for all
\(v\mid q\), we have \(h(a)=h(1/a)\ge d\log q\), since these places
have total normalized weight one.

In (D), take \(z\) to vanish above \(q\). The nonzero element \(1+x/y\)
satisfies \eqref{eq:lte} everywhere above \(q\), hence
\[
                 h\ge(q-1)\log q-\log2>12 .
\]

In (E) define \(R=(x+z)/(y+z)\). Both sums are local units above \(q\).
Away from \(q\), the factorization in the proof of Proposition~\ref{prop:patterns} gives
valuations in \(q\Z\) for each sum after local scaling. The scaling
cancels in \(R\). As the ramification indices in \(L/K\) divide
\(q-1\), the valuations of \(R\) in \(K\) are multiples of \(q\).
Since \(\#\Cl(K)=1\), the ideal root is principal and \(R=uB^q\) for
\(u\in E_K=\OO_K^\times\), \(B\in K^\times\).
Now \(u/\bar u\in\mu_{2m}\), and raising to \(q\) permutes this group.
Thus
\[
                  R/\bar R=A_0^q,\qquad A_0\in K^\times .
\]
Modulo every place above \(q\), \(R\) reduces to \(y/x\), a primitive
cube root, and \(\bar R\) to its inverse. Thus \(A_0^q\), hence
\(A_0\) by Frobenius, reduces to a primitive cube root. Since
\(\mu_3\not\subset K\), the element \(A_0^2+A_0+1\) is nonzero. We obtain
\[
  \log q\le h(A_0^2+A_0+1)\le2h(A_0)+\log3,\qquad
  qh(A_0)\le2h(R)\le2h+2\log2 .
\]
The maximum norm of \((x+z,y+z)\) is at most that of \((x,y,z)\)
at finite places and at most twice that norm at infinity. Thus
\(h(R)\le h+\log 2\).
Consequently
\begin{equation}\label{eq:amp}
                     h\ge\frac q4\log(q/3)-\log2 .
\end{equation}
At \(q=29\) the right side exceeds \(15\) and it increases thereafter.
This contradicts \(h<12\).
\end{proof}

\subsection{Descent when one coordinate vanishes}\label{sec:smallD}
Let \(m=16,20,25,28\), let \(5\le q\le23\) be prime with \(q\nmid m\),
and put \(N=mq\), \(F=L^{\langle s\rangle}\) and \(n=(q-1)/2\).
Write \(\UU^+\) and \(\UU^-\) for the two eigenspaces of \(s\).
We reserve the terms even and odd for the action of \(c\).
We first establish the information about unramified radicals
that will also be used in case (E).

\subsubsection{Detection by residues}
For \(d\mid N,\ d\ge3\), let \(I_d\) consist of the integers
\(1\le b\le d/2\) prime to \(d\). Set
\[
 C_d(b)=2-\eta^{bN/d}-\eta^{-bN/d}.
\]
Use as columns the real units \(C_d(b)/C_d(1)\) for \(b\in I_d\setminus\{1\}\)
if \(d\) is a prime power, and \(C_d(b)\) for \(b\in I_d\) otherwise.
These lie in the real circular units by their definition.
At a prime \(\ell\equiv1\bmod N\), take \(r\) of order \(N\) in
\(\F_\ell^\times\). Index the rows by \(a\in I_N\) and reduce the columns
by \(\eta\mapsto r^a\). Replace each residue \(u\) by the label
\(\delta(u)\in\F_q\) determined by
\[
                   u^{(\ell-1)/q}=(r^m)^{\delta(u)} .
\]
More generally, we label a nonzero field element at that prime by
removing its valuation using the uniformizer \(\ell\), then labeling
the resulting residue. This gives a homomorphism on \(L^\times/L^{\times q}\).

The following table gives the pairs \((\ell,r)\) and the rank of
the matrix obtained by stacking the rows at the indicated primes.
For \((16,5)\) the rank in the table is attained at \(241\) alone.
The final column denotes the residue test used below.
\begin{center}
\small
\begin{tabular}{@{}rrlrc@{}}
\toprule
\(m\)&\(q\)&\((\ell,r)\)&rank&test\\
\midrule
16&5&\((241,102),(401,243)\)&15&special\\
16&11&\((353,9),(881,243),(1409,925)\)&39&L\\
16&13&\((1249,243),(1873,1459)\)&47&A\\
16&17&\((1361,243)\)&63&none\\
16&19&\((1217,81),(2129,58)\)&71&Q\\
16&23&\((3313,1768),(4049,3040)\)&87&Q\\
20&13&\((521,9),(1301,32)\)&47&L\\
20&17&\((1021,8),(1361,81)\)&63&L\\
20&19&\((761,36),(1901,32)\)&71&Q\\
25&11&\((3301,3281),(3851,980)\)&99&L\\
25&17&\((2551,64),(5101,4096)\)&159&L\\
25&19&\((1901,16),(2851,64)\)&179&L\\
28&13&\((1093,8),(2549,128)\)&71&A\\
28&19&\((1597,8),(2129,81)\)&107&Q\\
28&23&\((1289,36)\)&131&L\\
\bottomrule
\end{tabular}
\end{center}

Each rank equals \([L^+:\Q]-1\), the dimension of the real unit group
modulo \(q\)-th powers. Thus the columns generate this quotient, and
the labels detect it injectively. In particular the index of the real
circular units is prime to \(q\), so \(q\nmid\#\Cl(L^+)\) by Sinnott's
index formula~\cite[Theorem~4.3.4]{Sh}, whose additional factor is
a power of two. Taking norms to \(L^+\) and extending back now kills
the even class group part at \(q\). By Kummer duality all unramified
radicals are even, and by the ideal sequence they are represented by
real units. Indeed a unit representing an even class can be multiplied
by its conjugate and the resulting class divided by two.
Consequently the indicated collections of labels detect \(\UU\).

\subsubsection{The support calculation}
For the rows of the table a possible \(G_q\)-index \(1-i\)
of \(\UU\) must come from a root of \(H_i\), with \(\tau\)-eigenvalue
the inverse of that root. Index \(i=0\) of the class group is absent by
the norm to \(K\). Thus odd \(i\) govern \(\UU^+\), even \(i\) govern
\(\UU^-\). The following are the precise consequences needed.
\begin{enumerate}
\item In rows L and A, no eigenvalue of \(\tau\) on \(\UU^+\)
is one. In rows L, \(\UU^-=0\). In rows A, \(\tau\) acts on
\(\UU^-\) by \(5\) at \((16,13)\) and \(4\) at \((28,13)\).
\item In rows Q a power \(\tau^j\) acts on \(\UU^+\) by the scalar \(b\),
with \((j,b)=(1,18),(2,22),(1,18),(1,12)\), respectively, in table order.
\item At \((16,17)\), \(\UU^+=0\). At \((16,5)\), \(\UU^-=0\)
and the only possible character on \(\UU^+\) has \(G_5\)-index
\(2\) and \(\tau\)-eigenvalue \(2\).
\end{enumerate}
These checks require only polynomial division. For instance in rows Q
every nonconstant \(H_i\) for odd \(i\) divides \(X^j-b^{-1}\).
At \((16,5)\) the only nonconstant polynomial is \(H_3=X-3\).
For all pairs omitted from the table all \(H_i\) for \(1\le i\le q-2\)
are constant. Then \(\UU=0\) directly, since every odd class group
component is zero, and an odd unramified radical would have to arise
from an odd virtual unit. The only possible such unit character is
cyclotomic, excluded for unramified radicals by the norm to \(K\).
The script \texttt{check\_HD.py} computes the polynomials, the unit
ranks by elimination modulo \(q\), and the residue tests below.

\subsubsection{The descent invariant}
In (D) suppose that \(z\) vanishes everywhere above \(q\), in signed
coordinates. For \(t=-x/y\) we have \(1-t^q=-(z/y)^q\).
We work more generally with \(t\in F\setminus\{0,1\}\) satisfying,
for the integral valuations of \(L\),
\begin{equation}\label{eq:Dinv}
 v(1-t)\ge(q-1)^2\quad(v\mid q),\qquad
 v(1-t^q)\in q\Z\quad(v\nmid q,\ v\text{ finite}).
\end{equation}
The first condition holds initially by the valuation of \(x+y\)
in case (D) and the ramification index \(q-1\) over \(K\).
Only \(1\) among the \(q\)-th roots of unity belongs to \(F\).
For indices \(i\ne0\bmod q\) set
\[
 A_i=\frac{t-\zeta^i}{1-\zeta^i},\qquad
 \lambda_i=2-\zeta^i-\zeta^{-i},\qquad
 B_i=A_iA_{-i}=t+\frac{(1-t)^2}{\lambda_i}.
\]
All ratios \(A_i/A_j\) define classes in \(\UU\). In fact away from
\(q\) the valuations of the factors \(t-\zeta^i\) are equal at poles
of \(t\), and otherwise at most one is positive, necessarily a multiple
of \(q\). Above \(q\) each \(A_i\) is congruent to one at depth
\((q-1)^2-1>q\), hence a local \(q\)-th power by logarithm and
exponential. Thus \([A_i/A_{-i}]\in\UU^-\) and
\([R_{ij}]\in\UU^+\) for \(R_{ij}=B_i/B_j\).
We show that every \(R_{ij}\), \(1\le i<j\le n\), is a global
\(q\)-th power. This is immediate when \(\UU^+=0\).

\subsubsection{Tests at the split primes}
Fix a place above an indicated \(\ell\) and write \(w\) for the image
of \(\zeta\). Use the label \(\delta\) above. Write the reduction of
\(t\) as \((u:v)\in\mathbb P^1(\F_\ell)\), allowing infinity.
For each \(i\ne0\) form the label
\[
                a_i=\delta\big((u-w^i v)/(1-w^i)\big).
\]
There is at most one zero argument. Allow all \(q\) labels in that slot,
which includes the true extended label from a locally normalized lift.
Differences of labels then give the labels of the corresponding ratios.
The tests use \(w=r^m\). Replacing \(w\) by another primitive root
permutes the indices up to sign and changing the base of the label
multiplies all entries by a common nonzero scalar. For differences
\(a_i-a_{-i}\) this gives a signed permutation. For the pair sums
\(a_i+a_{-i}\) modulo constant vectors it gives an invertible permutation
action on that quotient. All these changes commute with scalar multiplication.

If an automorphism fixing \(\zeta\) acts on the relevant classes by a
scalar \(b\), the entire orbit of the vector of their labels under
multiplication by \(b\) must occur among the enumerated vectors.
Indeed all conjugates of \(t\) under this automorphism remain in \(F\)
and satisfy \eqref{eq:Dinv}. We always take their labels at the same
place.

\smallskip\noindent\emph{Rows A and L.}
In rows A take the vectors \((a_i-a_{-i})_{1\le i\le n}\).
The numbers of distinct vectors are \(1393,2017\) at the two primes
for \((16,13)\), and \(1237,2691\) for \((28,13)\).
In each set only zero has its entire orbit under the scalar given
above. In rows L these differences vanish directly since \(\UU^-=0\).
Hence in all of these rows we may require \(a_i=a_{-i}\), filling
a missing entry with its opposite. Enumerating the \(\ell+1\) slopes
leaves precisely \(1,-1\) at every listed prime.

For fixed \(i,j\) the label of \(R_{ij}\) at our place is therefore
zero or its value at \(-1\). The same holds for every \(\tau^a t\).
Put \(h=\varphi(m)/2\). The operator \(\tau^h\) is trivial on
\(\UU^+\), since on this even space conjugation on \(K\) acts trivially.
As one is absent from the possible eigenvalues, the sum
\(1+\tau+\cdots+\tau^{h-1}\) kills \([R_{ij}]\). Its \(h\) labels
thus sum to zero. Since \(h<q\) in these rows, a nonzero value cannot
occur. This holds at every listed place, giving \([R_{ij}]=0\) by
detection.

\smallskip\noindent\emph{Rows Q.}
Form the vector of labels of
\[
     uv+\frac{(u-v)^2}{2-w^i-w^{-i}},\qquad 1\le i\le n,
\]
subtracting its first entry from each coordinate. As above allow
all labels at a zero argument. These are the labels of \(B_i/B_1\).
Reciprocal slopes give the same vectors, so one may use zero in place
of infinity. In table order the cardinalities at the two listed primes
are respectively
\[
              (772,1228),\ (1900,2268),\ (544,1114),\ (962,1228).
\]
For each set \(V\), the test retaining \(v\in V\) only when
\(b^k v\in V\) for \(1\le k<\ord_q(b)\) leaves zero alone.
Using the action of \(\tau^j\) above, we obtain the claim by detection.

\smallskip\noindent\emph{The pair \((16,5)\).}
At \(401\), the equations \(a_i=a_{-i}\) leave fourteen slopes and
four distinct normalized vectors \((0,a_2-a_1)\). Only zero has
a full orbit under multiplication by \(2\). The same conclusion
holds for the labels of \((1,R_{21})\), since they are twice these
vectors. We explain why this prime detects the required character.
Write \(\chi\) for the character modulo \(16\) with
\(\chi(3)=2,\ \chi(-1)=1\) in \(\F_5\). The relevant character
on the real Galois group is \(\psi(a)=\chi(a)a^2\) for \(a\in I_{80}\).
The labels at \(241\) give an equivariant injection of real units
modulo fifth powers into the regular representation on these indices.
In particular the \(\psi\)-space has dimension at most one.
The matrix at \(401\) has rank \(14\), unchanged on adjoining
the column \((\psi(a))_{a\in I_{80}}\). This nonzero column is
therefore in the image. Since the label map is equivariant
(the action of \(b\) sends the entry at \(a\) to that at \(ab\)
under evaluation), projecting onto \(\psi\) gives a nonzero image
of the \(\psi\)-space. Thus this map is injective on that space.
It follows that \([R_{12}]=0\), completing all the residue tests.

\subsubsection{Iteration}
Choose \(i\ne j\) between \(1\) and \(n\). Take \(t'\in F\) with
\((t')^q=R_{ij}\). Indeed if \(u^q=R_{ij}\) in \(L\), then
\(\N_{L/F}(u)^{(q+1)/2}/R_{ij}\) is such a root.
Put \(F_j=(t-\zeta^j)(t-\zeta^{-j})\). We have
\[
          1-R_{ij}=(1-\lambda_j/\lambda_i)\frac{(1-t)^2}{F_j}.
\]
The first factor is a unit everywhere at finite places, by factoring
the difference of the \(\lambda\)'s into differences of roots of unity.
In particular \(t'\ne0,1\). Away from \(q\) the displayed quotient
has valuation zero at poles, and otherwise a multiple of \(q\) by
factorization of \(1-t^q\). Above \(q\) put \(D_v=v(1-t)\).
There \(v(F_j)=2\), so \(v(1-R_{ij})=2D_v-2\).
The reduction of \(t'\) is one, and \(v(1-t')\) is even since
\(L/F\) is totally ramified of degree two there. Binomial expansion
now gives
\[
              v(1-t')=2D_v-q-1>D_v .
\]
Thus \eqref{eq:Dinv} persists and its minimum depth increases strictly.
On the other hand the homogeneous pair
\((\lambda_j F_i:\lambda_i F_j)\) has integral coefficients and
archimedean coefficient sums at most \(16\) in either form at every
embedding. Consequently \(q h(t')\le2h(t)+4\log2\), keeping heights
bounded on iteration. This contradicts
\[
  h(t)+\log2\ \ge\ h((1-t)^{-1})
       \ \ge\ \frac{\log q}{q-1}\min_{v\mid q} D_v .
\]
This excludes case (D).

\subsection{The cube-root pattern at the smaller primes}\label{sec:smallE}
Here \(m\in\{16,20,28\}\), \(5\le q\le23\) is prime and \(q\nmid m\).
We exclude the pattern in which at every prime above \(q\) the signed
triple \(x^q+y^q+z^q=0\) reduces projectively to a permutation of
\(1,\rho,\rho^2\) with \(\rho\) a primitive cube root. No compatibility
between the permutations at different primes will be needed.

\subsubsection{Cyclic slopes and projections}
Let \(t=-x/y,\ t'=-y/z,\ t''=-z/x\). They have the same reduction at
each prime above \(q\), a primitive sixth root. For \(i\in\F_q^\times\)
put
\[
 C_i(t)=\frac{t-\zeta^i}{t-1},\qquad
 V_i(t,t')=\frac{C_i(t)}{C_i(t')}.
\]
Then \([V_i(t,t')]\in\UU\). Indeed \(1-t^q=-(z/y)^q\). Away from \(q\),
at a pole of \(t\) the numerator and denominator of \(C_i(t)\) have
equal valuation. At an integral \(t\), at most one factor \(t-\zeta^a\)
can have positive valuation, which must be divisible by \(q\).
At \(v\mid q\) use \(v(\pi)=1\) for \(\pi=\zeta-1\), so \(v(q)=q-1\).
Since \(t,t'\in K\), \(v(t-t')\ge q-1\). The identity
\(C_i(t)=1+(1-\zeta^i)/(t-1)\) gives \(v(V_i-1)\ge q\).
The monic polynomial \(((1+\pi Y)^q-V_i)/\pi^q\) is integral with
nonzero constant derivative on reduction. Hence its roots lift in an
unramified extension. Away from \(q\) remove the valuation by a local
\(q\)-th power and use separability of the unit equation.

Writing the classes additively, define
\[
 P_j(t,t')=\sum_{i=1}^{q-1}i^{-j}[V_i(t,t')]\quad\text{in }\UU.
\]
The same construction works for any two cyclic slopes.
Writing \(\sigma_a(\zeta)=\zeta^a\) over \(K\), reindexing shows that
\(\sigma_a P_j=a^jP_j\). Denote this component by \(\UU_j\), with
indices modulo \(q-1\).
The component \(\UU_1\) vanishes by Kummer duality, since its dual
class group component has index zero, which vanishes by the norm to
\(K\) and \(q\nmid\#\Cl(K)\).

\subsubsection{Additional components}
Since \(q\nmid\varphi(m)\), the actions are semisimple.
We use the following finite checks.
\[
\begin{array}{ccl}
m&q&\text{conclusion}\\ \hline
16&13&\UU_2=0\\
20&7&\UU_2=0\\
28&5&\UU_2=0\\
28&13&\UU_3=0\\
16&5&\UU_2\ \text{is even, with }\tau_3\text{ acting by }2 .
\end{array}
\]
Here \(\tau_b\) acts on \(\zeta_m\) by the exponent \(b\) and fixes
\(\zeta\). We detail the tests to specify exactly which components
are required. Write \(G_d=(\Z/d\Z)^\times\), taking \(G_1\) trivial.
For an odd class group character of index \(i\) and restriction
\(\beta\) to \(G_m\), the column \((\beta(a)^{-1})_{a\in G_m}\)
is orthogonal to all multiplicative translates of the following rows.
\[
 e_1-(-1)^{i+1}e_{-1},\qquad
 \left(\sum_{\substack{1\le u<dq,\ (u,dq)=1\\ u\equiv a\bmod d}}
  \left\lfloor\frac{bu}{dq}\right\rfloor u^{-i}\right)_{a\in G_m},
\]
where \(e_a\) is the coordinate row, \(d\mid m\), and
\(b\in\{2,3,5,7,11,13\}\) is coprime to \(dq\).
The first row expresses parity. The others are the Stickelberger
annihilators at conductor \(dq\) composed with norm and extension,
which sum over all lifts of each exponent to \(G_m\).
Translating multiplies the character evaluation by a scalar.

Over \(\F_q\) these rows have rank \(\varphi(m)\) at indices
\(2,q-2\) in the first three cases, at \(10\) in the fourth case,
and at \(2\) in the fifth case. In the fifth case at index \(3\)
the kernel is spanned in increasing order of the elements of \(G_{16}\) by
\[
                         (1,2,3,4,4,3,2,1).
\]
Indeed the ranks are obtained by ordinary elimination, including the
translates \(a\mapsto ha\) for every \(h\in G_m\).
For \(\UU_2\) the odd part is therefore zero by the virtual unit
sequence, and the even part is controlled by the dual odd class group
at index \(q-2\). At \((16,5)\) the dual action of \(\tau_3\)
on the radical is thus by \(2\). At \((28,13)\) the even part of
\(\UU_3\) vanishes by the test at \(10\), and its odd part vanishes
by the real unit calculation below.

\subsubsection{Two real unit checks}
Put \(N=mq\). At \(\ell\equiv1\bmod N\) choose \(r\) of order \(N\)
and set \(w=r^m\). Define the additive label \(\delta:\F_\ell^\times\to
\F_q\) by \(w^{\delta(a)}=a^{(\ell-1)/q}\).
For \(d>2\) dividing \(N\) take
\[
 U_d(b)=(1-\eta^{bN/d})(1-\eta^{-bN/d}),\quad
      1\le b<d/2,\quad (b,d)=1.
\]
Use these as columns for \(d\) divisible by at least two primes, and
use \(U_d(b)/U_d(1)\) for \(b>1\) if \(d\) is a prime power. These are
real circular units. For each \((\ell,r)\) take the rows of their
labels under \(\eta\mapsto r^a\) for \(a\in G_N\) modulo sign.
Stacking the rows gives the following ranks over \(\F_q\).
\[
\begin{array}{rrlr}
m&q&(\ell,r)&\text{rank}\\ \hline
16&5&(241,17)&15\\
28&13&(1093,2),\ (2549,11)&71 .
\end{array}
\]
Both ranks equal \(\varphi(N)/2-1\). By Dirichlet's unit theorem this
is the full dimension of real units modulo \(q\)-th powers.
Thus \(q\) does not divide the circular unit index. Sinnott's index
formula~\cite[Theorem~4.3.4]{Sh}, in which the extra factor is a power of two, gives
\(q\nmid\#\Cl(L^+)\). In particular even virtual unit classes come
from real units, by taking the norm under complex conjugation and
inverting \(2\) modulo \(q\). The indicated labels therefore detect
these classes. At \((16,5)\) a single place over \(241\) detects
\(\UU_2\), since the actions of \(\sigma_a,\tau_3,\tau_{-1}\)
are scalar there and these elements generate \(\Gal(L/\Q)\).
For this assertion an element having valuation divisible by \(q\)
is labelled after removal of its valuation using the uniformizer
\(\ell\), so the map on classes is well defined.

\subsubsection{The finite sieve}
Use each row of the table below, with \(\eta\mapsto r\) and
\(\zeta\mapsto w=r^m\). In every row \(q^2\nmid\ell-1\).
Scale locally at this place. If a coordinate vanishes, two of the
cyclic slopes have reductions \(0,\infty\), respectively.
Their \(C_i\)-values reduce to \(w^i,1\), so their projection at
\(j=1\) has label \((q-1)\delta(w)\ne0\), a contradiction.

All coordinates are therefore nonzero in the residue field.
Enumerate \(t,b\in\F_\ell^\times\) with \(t^q=1+b^q\), where
\(b=z/y\). The reduced slopes are \(t,-1/b,b/t\).
None of their \(q\)-th powers equals one, so the following labels
are defined.
\[
 L_j(t)=\sum_{i=1}^{q-1} i^{-j}
       \delta\left(\frac{t-w^i}{t-1}\right),\qquad
 D_j=\big(L_j(t)-L_j(t'),L_j(t')-L_j(t'')\big).
\]
These are the two projection labels in the ordered pair \(D_j\).
The table gives the initial count \(n_0\) and the count \(n_1\)
after requiring \(D_1=0\). Where \(n_1>0\), the last column gives
the additional index \(j\) to test.
\[
\begin{array}{rrrrrrc@{\qquad}rrrrrrc}
m&q&\ell&r&n_0&n_1&j&m&q&\ell&r&n_0&n_1&j\\ \hline
16&5&241&17&275&23&2&20&17&1361&4&1734&0&-\\
16&5&641&18&675&33&2&20&19&761&2&0&0&-\\
16&7&113&3&0&0&-&20&23&461&2&0&0&-\\
16&11&881&29&726&0&-&28&5&281&5&300&12&2\\
16&13&2081&32&3042&12&2&28&11&617&7&726&0&-\\
16&17&1361&28&1734&0&-&28&13&2549&11&2028&6&3\\
16&19&1217&15&0&0&-&28&17&953&9&1734&0&-\\
16&23&4049&12&0&0&-&28&19&2129&2&0&0&-\\
20&7&281&5&588&30&2&28&23&1289&5&0&0&-\\
20&11&881&25&726&0&-&20&13&521&2&0&0&-
\end{array}
\]
For every row with an additional index except \(\ell=241\),
the surviving vectors \(D_j\) omit zero. The script
\texttt{verify\_small\_E.py} checks this by listing the \(b\)'s
according to their \(q\)-th powers, then looking up the list
for \(t^q-1\) at each nonzero \(t\). Except at \((16,5)\) this
contradicts the vanishing of \(\UU_j\).

For \((16,5)\), at \(\ell=241\) the set of \(D_2\)-values is
\[
 \{(0,0),(0,1),(0,3),(1,4),(2,0),(3,2),(4,0)\}.
\]
Applying \(\tau_3\) to the global solution preserves the hypotheses
and doubles \(D_2\) at the same fixed place. Only zero has its full
doubling orbit in this set. By detection at \(241\), both corresponding
global projections vanish. Thus \(D_2=0\) also at \(641\), where
the \(33\) survivors give \(15\) distinct vectors excluding zero.
This rules out the cube-root pattern in all cases.

\subsection{Completion of the proof of Theorem~\ref{all}}\label{sec:finish}
\begin{proof}[Proof of Theorem~\ref{newfields}]
First take \(m\in\MM\). Proposition~\ref{ramified} handles prime
exponents \(q\ge5\) dividing \(m\), and Proposition~\ref{allbig}
handles all \(q\ge29\). For each remaining prime,
Proposition~\ref{prop:patterns} forces (D) or (E). Section~\ref{sec:smallD}
excludes (D). Corollary~\ref{noE25} and Section~\ref{sec:smallE}
exclude (E). Proposition~\ref{prop:low-new} supplies \(6,8,9\).
The divisor argument in Section~\ref{sec:strategy} now proves the
assertion for every integer \(n\ge5\).
\end{proof}

\begin{proof}[Proof of Theorem~\ref{all}]
If \(3\nmid m\), Theorem~\ref{newfields} together with
\cite[Theorem~1.1]{MS} and the inclusions of Section~\ref{sec:strategy}
gives the assertion for \(n\ge5\). If \(3\mid m\),
Remark~\ref{rem:three} gives a nontrivial solution for \(n=5\).
Among the indices with \(3\nmid m\), Theorem~\ref{thm:low} excludes
nontrivial solutions for both \(n=3\) and \(n=4\) precisely for
\(m=1,2,4,13,26\). Since \(K_1=K_2=\Q\) and \(K_{26}=K_{13}\),
this gives precisely the three fields listed after Theorem~\ref{all}.
\end{proof}

\section{Further results for general conductors}\label{sec:further}
We first prove the bounds for large exponents. We then give two
criteria for a fixed conductor and use the character calculations
to treat the four fields in Theorem~\ref{thm:extra}.

\subsection{Proof of Theorem~\ref{thm:general}}\label{sec:general-proof}
We first count the nontrivial solutions of height zero by
normalizing \(z=1\). This calculation applies to every \(n\ge3\).

\begin{lemma}\label{lem:zero}
Let \(w_m=\operatorname{lcm}(2,m)\) and \(g_{m,n}=\gcd(w_m,n)\).
For every \(m\ge1\) and \(n\ge3\), the number of ordered pairs
of roots of unity \(u,v\in K_m\) satisfying \(u^n+v^n=1\) is
\[
  \begin{cases}
     2g_{m,n}^2 & \text{if } 6\mid w_m/g_{m,n},\\
     0&\text{otherwise}.
  \end{cases}
\]
\end{lemma}
\begin{proof}
The roots of unity of \(K_m\)
form the cyclic group \(\mu_{w_m}\) \cite[Ch.~2]{Washington}.
For roots of unity \(x,y\), the equation \(x^n+y^n=1\) forces
\(x^n,y^n\) to be the two primitive sixth roots, in either order.
Indeed \(|x^n|=|1-x^n|=1\) gives \(\Re(x^n)=1/2\).
The image of the \(n\)-th power map has order \(w_m/g_{m,n}\)
and each nonempty fibre has size \(g_{m,n}\). This proves the count.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{thm:general}]
For \(m=1,2\) use \(K_m=\Q\subset K_{13}\) and \cite[Theorem~1.1]{MS}.
For \(m\ge3\) assume there is a nontrivial solution of positive height and
put \(p=n\) in the estimates of Section~\ref{sec:general-upper}. By
Lemma~\ref{lem:general-moduli},
\(H\ge(160+63\log3)(\log4)/6>46\).
The numerical bounds in
\eqref{eq:general-three} and \eqref{eq:general-two} follow from
\[
 0.6821308<B<0.68213081,\qquad g=2B-1,\qquad
 0.6931<\log2<0.6932 .
\]
The first enclosure follows by taking eighth powers and using
\(B^8=3/64\). For the second one can retain the first five terms of
\(2\sum_{j\ge0}3^{-2j-1}/(2j+1)\) and bound the tail by a geometric series.

Put \(s=\log m\). In the case of three distinct moduli, the left
side of \eqref{eq:general-three} is bounded below by
\[
 \big(0.09278(160+63s)-2.18558-4.4/160\big)\frac{\log2}{3}
 > 2.918+1.350s .
\]
Here we used Lemma~\ref{lem:general-moduli} and \(p\ge160+63s\).
This exceeds \(\Delta_m+0.70\).
If two moduli are equal, the left side of \eqref{eq:general-two}
is at least
\[
 \big(0.04639(160+63s)-4.4/160\big)\frac{\log2}{2}
 >2.562+1.012s ,
\]
which exceeds \(\Delta_m+2.56\). These contradictions rule out positive height.
Consequently any nontrivial solution gives a pair
\((u,v)=(x/z,y/z)\) of roots of unity satisfying \(u^n+v^n=1\).
Conversely every such pair gives the solution \((u,v,1)\).
Lemma~\ref{lem:zero} now gives the asserted count.
If \(3\nmid m\), then \(3\nmid w_m\), so this count is zero.
\end{proof}

\subsection{The exponent five in the cyclotomic tower}\label{sec:five-tower}

\begin{proposition}\label{prop:five-tower}
For every integer \(r\ge1\), the equation \(x^5+y^5=z^5\) has no
nontrivial solution over \(\Q(\zeta_{5^r})\).
\end{proposition}

We use the genus two curve and its Jacobian
\[
 C:\quad Y^2=W(X)=1-4X^5,\qquad J=\operatorname{Jac}(C).
\]
On the affine Fermat quintic \(x^5+y^5=1\), put \(X=xy\) and
\(u=x^5\). Then \(X^5=u(1-u)\), so \(Y=1-2u\) gives a map to \(C\).
We will show that every point of \(C\) in the tower is defined over
\(\Q(\zeta_{25})\). The key step is to bound the rank of \(J\)
strictly below the dimension needed for new points of infinite order
at each higher level. We then control translations by torsion.

Put \(K=\Q(\zeta_{5^r})\), \(F=\Q(\zeta_5)\), \(N=5^{r-1}\), and
write \(k,k_0\) for the completions at the unique primes over \(5\).
Write \(c\) for complex conjugation and use superscripts \(+,-\) for
its eigenspaces. Let \(\zeta=\zeta_5\) act on \(C\) by
\((X,Y)\mapsto(\zeta X,Y)\), and put \(\lambda=\zeta-1\).
The induced action on divisor classes gives an embedding
\(\OO=\Z[\zeta]\hookrightarrow\operatorname{End}_{F}(J)\).
Indeed the sum of the five powers of the automorphism factors through
the Jacobian of the quotient with coordinate \(Y\), hence vanishes.
The Rosati involution restricts to conjugation on \(\OO\).
The ideals generated by \(5\) and by \(d=\sqrt5=1+2(\zeta+\zeta^{-1})\)
are \((\lambda)^4\) and \((\lambda)^2\), respectively.
It follows from \(\deg[5]=5^4\) that \(\deg\lambda=5\).

\subsubsection{The descent functions}
Set \(w=\zeta^2+\zeta^3\), so \(d=-1-2w\). Consider the divisors
\[
 D_1=(0,1)-\infty,\qquad
 D_2=(-\zeta^2,-d)+(-\zeta^3,d)-2\infty
\]
and write \(T_i=[D_i]\). We have \(\lambda T_1=0\) and
\(\lambda T_2=T_1\). To see the second identity, put
\[
 Q(X)=X^2+wX+1,\qquad H(X)=-1-2\zeta^2X+2\zeta(1+\zeta)X^2.
\]
The function \((Y-H(X))/Q(X)\) has divisor
\(\zeta D_2-D_2+(0,-1)-\infty\), by substitution, with multiplicities
given by
\[
 H(X)^2-W(X)=4XQ(X)\,\zeta^2Q(X/\zeta).
\]
Here \(H(-\zeta^2)=d\), \(H(-\zeta^3)=-d\), and
\(H(-\zeta^4)=d\). The root \(-\zeta^3\) occurs twice and \(Y\)
is nonzero there, so \(X+\zeta^3\) is a local parameter.
Since a function with a single simple pole would have degree one,
\(T_1\ne0\). Thus the points \(T_1,T_2\) form a basis of \(J[d]\) over
\(\F_5\). The involution \(c\) fixes \(T_1\) and negates \(T_2\).

Take \(f_1=1-Y\), \(f_2=A(X)+B(X)Y\), where
\begin{align*}
 A(X)&=1+\tfrac52 wX+\tfrac52(1-w)X^2+5wX^3+5X^4+X^5,\\
 B(X)&=\tfrac12(\zeta-\zeta^{-1})\big((3+w)X+(1+2w)X^2\big).
\end{align*}
Then \(\operatorname{div}(f_i)=5D_i\). For \(f_2\), direct multiplication
using \(w^2+w=1\) gives
\[
 A^2-WB^2=Q^5,\qquad A-BH\equiv0\pmod Q.
\]
The two roots of \(Q\) are distinct, \(W\) and \(B\) are nonzero at
both, and \(f_2\) has a pole of order ten at infinity. This proves the
divisor assertion. In particular \(f_2\,c(f_2)=Q^5\), where \(c\)
acts on coefficients.

For \(E=K,k\), evaluation on degree zero divisors away from the
zeros and poles gives homomorphisms
\[
 \delta_i:J(E)\longrightarrow E^\times/E^{\times5}.
\]
In additive notation for fifth-power classes we have
\begin{equation}\label{eq:five-eval}
 \ker\delta_1=\lambda J(E),\qquad dJ(E)\subseteq\ker\delta_2,
 \qquad
 \delta_1(cP)=c\delta_1(P),\quad \delta_2(cP)=-c\delta_2(P).
\end{equation}
Indeed, evaluation of \(f_i\) on a divisor representing \(P\) gives
the Kummer class of \(P\) for multiplication by \(5\) paired with
\(T_i\) by the Weil pairing, up to the pairing
convention \cite[Theorem~2.3]{SchaeferFive}. Here we use the
principal polarization of \(J\). The rational point at infinity
allows us to represent classes by rational divisors, which we move
away from the zeros and poles before evaluation. The pairing against
\(T_1\) on \(J[5]\) has kernel \(\lambda J[5]\), by adjointness and
cardinality. Its quotient identifies with \(J[\lambda]\) by
\(5/\lambda\). On Kummer cocycles this is exactly the map induced by
sending a division point \(R\), \(5R=P\), to \((5/\lambda)R\).
This proves the first equality. The second follows from
\(\widehat dT_2=dT_2=0\), and the last two follow from the functions.

\begin{lemma}\label{lem:five-global}
The image of \(\delta_1\) over \(K\) maps injectively to
\(k^\times/k^{\times5}\). Its minus part has dimension at most one,
and \(\delta_2(J(K)^+)\) has dimension at most one.
\end{lemma}
\begin{proof}
The class number of \(K\) is prime to \(5\). Indeed, \(F\) has class
number one by Minkowski's bound. Each successive degree five extension
is cyclic with just one ramified prime. The ambiguous class number
formula therefore implies that the order of the fixed subgroup divides
the class number at the previous level. A nonzero finite \(5\)-group
acted on by a group of order five has a nonzero fixed element, which
proves the assertion by induction.

The curve has good reduction away from \(5\), using
\(u^2-u=-X^5\) also at \(2\) (the affine model is smooth there
and the chart at infinity is \(v^2-t^3v=-t\), where
\(t=1/X\), \(v=u/X^3\)). The Kummer classes above are unramified away
from \(5\), since multiplication by \(5\) on the good integral model of
\(J\) is then finite \'etale. Their valuations away from \(5\) are
therefore multiples of five. If such a class vanishes locally at
\(5\), adjoining a fifth root gives an everywhere unramified abelian
extension of degree dividing five, hence the class vanishes globally.

Away from \(5\) the principal ideal of a representative is the
fifth power of a fractional ideal. In the ring with \(5\) inverted,
the class group is a quotient of the original class group, hence it
has no five-torsion. Dividing by the fifth power of a generator gives
a representative which is a unit away from \(5\). For any such unit
\(a\), the quotient \(a/c(a)\) is an ordinary unit since the prime
over \(5\) is unique. Its conjugates have absolute value one, so it is
a root of unity. The minus part thus has dimension at most one, since
the group of roots of unity is cyclic. Now apply \eqref{eq:five-eval}.
\end{proof}

\subsubsection{The local image of the second function}
By \eqref{eq:five-eval}, the second function sends fixed classes to
the minus part of the target. We will exhibit many independent local
classes in that part by varying \(Y\) near a single point of \(C(k)\).
Normalize \(v\) on \(k\) by \(v(5)=4N\), and put
\(\pi=\zeta_{5^r}-1\). For \(i\ge1\) let
\(U_i=1+\pi^i\OO_k\) and let \(\overline U_i\) be its image modulo
fifth powers.
\begin{lemma}\label{lem:five-local}
For \(r\ge3\) put \(M=8N/5+1\). Then
\[
                 \overline U_M\subseteq\delta_2(J(k)).
\]
\end{lemma}
\begin{proof}
Put \(X_0=-1+\pi^{4N/5}\). We have
\[
 \frac5{\pi^{4N}}\equiv-1\pmod{\pi^N},\qquad
 W(X_0)\equiv4\pi^{24N/5}\pmod{\pi^{24N/5+1}}.
\]
Indeed, \((1+\pi)^N-1\equiv\pi^N\bmod\pi^{2N}\) by reduction of
the binomial coefficients modulo \(5\). Taking the product of
\(1-(1+\pi)^{iN}\) for \(1\le i\le4\) gives the first congruence.
In the expansion of \(W(-1+T)\) the terms \(5-4T^5\) therefore cancel
modulo \(\pi^{5N}\) at \(T=\pi^{4N/5}\), leaving \(-20T\) as the
leading term. Hence there exists \(Y_0\in k\) with
\(Y_0^2=W(X_0)\) and \(v(Y_0)=12N/5\).

Given \(b\in k\) with \(m=v(b)\ge13N/5+1\) finite, set \(Y=Y_0+b\).
There is an \(X\in k\) satisfying \(Y^2=W(X)\) and
\[
 j=v(X-X_0)=m-8N/5>N.
\]
Indeed \(X^5/X_0^5=(1-Y^2)/(1-Y_0^2)\) differs from one by
an element of value \(m+12N/5>5N\). Taking the logarithm,
dividing by \(5\), and exponentiating gives the desired root.

In ascending order the values of the coefficients of \(A(-1+T)\)
and \(B(-1+T)\) are
\[
       (6N,6N,6N,6N,\infty,0),\qquad (3N,3N,3N),
\]
by the displayed formulas and \(w=-(1+d)/2\). Thus
\[
 v(A(X_0))=4N,\qquad v(B(X_0))=3N.
\]
Both relative changes \(A(X)/A(X_0)-1\) and \(B(X)/B(X_0)-1\)
have value at least \(j\). For the term \(T^5\) of \(A(-1+T)\),
the mixed terms in the difference are divisible by \(5(X-X_0)\)
and \(5j\ge4N+j\). All other terms give the bound directly.

Write \(h=B(X)Y/A(X)\), and \(h_0=B(X_0)Y_0/A(X_0)\).
We have \(v(h_0)=7N/5>0\) and
\[
 h-h_0=\frac{B(X_0)}{A(X_0)}b+\varepsilon,\qquad
 v(\varepsilon)\ge 7N/5+j=m-N/5>m-N.
\]
Neither point is a zero or pole of \(f_2\) or \(c(f_2)\).
The class of \((1+h)/(1-h)\) equals the class of \(f_2(X,Y)^2\)
because \(f_2c(f_2)=Q^5\). Consequently evaluation on
\((X,Y)-(X_0,Y_0)\), followed by squaring, gives a representative
\[
 \frac{(1+h)(1-h_0)}{(1-h)(1+h_0)}
 \equiv 1+2\frac{B(X_0)}{A(X_0)}b
                      \pmod{\pi^{m-N+1}}.
\]
As \(b\) varies this realizes every nonzero leading coefficient at
each depth \(m-N\ge M\). Successive multiplication realizes all
classes at depth at least \(M\), since every unit of depth greater
than \(5N\) is a fifth power by the logarithm argument above.
\end{proof}

\subsubsection{Rank and torsion in the tower}
Write \(\Gal(K/\Q)=\Delta\times\Gamma\), where \(\#\Delta=4\)
and \(\Gamma=\Gal(K/F)\) is cyclic of order \(N\).
The subgroup \(\Delta\) maps isomorphically onto \(\Gal(F/\Q)\).

\begin{lemma}\label{lem:five-rank}
For \(r\ge3\) we have
\[
 \dim_{F}\big(J(K)\otimes_{\Z}\Q\big)\le16N/25+2.
\]
In particular \(J(K)\) and \(J(\Q(\zeta_{5^{r-1}}))\) have the same
rank over \(\Z\).
\end{lemma}
\begin{proof}
Write \(V=J(k)/dJ(k)\). We first show that \(\dim_{\F_5}V^+=2N+1\).
Since \(d\) commutes with \(c\), the natural map
\(J(k^+)/dJ(k^+)\to V^+\) is an isomorphism. Indeed the sum
\(1+c\) gives an inverse up to multiplication by two, which is
invertible on the quotients. On the compact group \(J(k^+)\) the
ratio of the cokernel size of \(d\) to its kernel size is \(5^{2N}\).
To see this, use the formal logarithm on a sufficiently small open
subgroup stable under \(d\). On the resulting \(\Z_5\)-lattice of rank
\(2[k^+:\Q_5]=4N\), the square of the endomorphism is multiplication
by five, so the index is \(5^{2N}\). On the finite quotient the kernel
and cokernel have equal orders. Finally \(J[d]^+=\langle T_1\rangle\),
which proves the dimension assertion.

For \(M\le i<5N\) with \(5\nmid i\), the class of \(1+\pi^i\)
is nonzero in \(\overline U_i/\overline U_{i+1}\). Indeed, a fifth
power congruent to one modulo \(\pi\) is the fifth power of a principal
unit. If that unit has depth \(j<N\), its fifth power has depth \(5j\),
whereas for \(j\ge N\) the resulting depth is at least \(5N\).
Since \(c(\pi)\equiv-\pi\bmod\pi^2\), for each odd such \(i\) the
minus projection of this class still has depth \(i\). They are
independent by their distinct depths. There are \(34N/25\) such
indices, by counting the residues \(1,3,7,9\bmod10\) in
\((8N/5,5N)\). Here \(25\mid N\).
By \eqref{eq:five-eval} and Lemma~\ref{lem:five-local}, these
minus classes lie in the image of \(\delta_2\) on \(V^+\), by
applying the plus projection to their preimages. Therefore
\[
 \dim_{\F_5}\ker(\delta_2|_{V^+})\le 2N+1-34N/25=16N/25+1.
\]

The image of \(J(K)^+\) in \(V^+\) consequently has dimension at most
\(16N/25+2\), by Lemma~\ref{lem:five-global}. As
\(dJ(k)\subseteq\lambda J(k)\), this also bounds the dimension of
the local \(\delta_1\)-image of \(J(K)^+\). Localization is injective
on the global \(\delta_1\)-image. Its plus part comes from \(J(K)^+\)
by applying \(1+c\) and dividing by two modulo five. Its minus part
has dimension at most one. Hence
\[
 \dim_{\F_5}J(K)/\lambda J(K)\le16N/25+3.
\]
Localizing the finitely generated \(\OO\)-module \(J(K)\) at the
prime \((\lambda)\) shows that the left side is the \(F\)-dimension
in the statement plus \(\dim_{\F_5}J(K)[\lambda]=1\).

On \(J(K)\otimes\Q\) the action of \(\Delta\) is semilinear over
\(F\), and \(\Gamma\) commutes with it. By Galois descent the
representation of \(\Gamma\) is obtained by extending scalars from
the rational representation on the \(\Delta\)-invariants. If the
rank increases at level \(r\), the subgroup of order five in
\(\Gamma\) acts nontrivially. Thus the rational representation
contains a primitive character of order \(N\) and all its conjugates.
Its dimension is at least \(\varphi(N)=4N/5\), which exceeds
\(16N/25+2\) since \(N\ge25\). This is a contradiction.
\end{proof}

\begin{lemma}\label{lem:five-torsion}
Every torsion point of \(J(K)\) is defined over \(F\).
\end{lemma}
\begin{proof}
Let \(a^5=1/4\), \(\theta=\zeta-1\), and \(L=k_0(a,\sqrt\theta)\).
Over \(L\) the substitutions \(X=a(1+\theta x)\) and
\(Y=\theta^{5/2}y\) give a model with good reduction. In fact the
reduced equation is \(y^2=x-x^5\), since \(5/\theta^4\equiv-1\)
modulo \(\theta\). The polynomial is separable and of degree five
also in the residue field.

We check that \(kL/k_0\) is totally ramified and
\(\Gal(kL/L)\to\Gal(k/k_0)\) is surjective. In \(k_0\) normalize
the valuation by giving \(\theta\) value one. All the nontrivial
classes \(\zeta^i(-1/4)^j\), \(0\le i,j<5\), \((i,j)\ne(0,0)\),
have representatives as written of depth one for \(i\ne0\), and
four otherwise. A fifth root then differs from one by an element
of value \(1/5\) or \(4/5\), respectively, by the binomial expansion.
In particular no
indicated product is a fifth power. For \(r\ge2\), the unique
degree five subextension of \(k/k_0\) is obtained by adjoining a
fifth root of \(\zeta\). Hence \(k\) and \(k_0(a)\) are disjoint
over \(k_0\). Every degree five subextension of their compositum
over \(k_0\) is obtained from one of the products just tested, by
Kummer theory applied to the maximal elementary abelian subextension.
They are all ramified, so the compositum, an abelian extension of
degree a power of five, is totally ramified. Adjoining
\(\sqrt\theta\) gives a further totally ramified quadratic extension,
since the ramification index so far is odd. This proves both claims,
the case \(r=1\) being immediate. Inertia over \(L\) therefore maps
onto \(\Gal(k/k_0)\). Good reduction over \(L\) shows that every
prime-to-five torsion point rational over \(k\) is fixed by this
group. Since five is totally ramified in \(K/\Q\), this gives the
assertion for the prime-to-five part.

For the five-primary part recall that \(J[5]=J[\lambda^4]\) is free
of rank one over \(\OO/(5)\). Indeed a point outside
\(J[\lambda^3]\) generates a module of order \(5^4\), which is all of
\(J[5]\). The same argument applies at each smaller exponent of
\(\lambda\). If \(J[\lambda^m]\) is rational over \(K\), \(1\le m\le4\),
then \(\Gamma\) acts by scalars in \((\OO/(\lambda^m))^\times\).
These scalars are fixed by \(\Delta\), since the actions commute and
\(\Delta\) acts semilinearly. The invariant ring is \(\F_5\), as is
seen by averaging any lift over \(\Delta\) and dividing by four
locally at five. Thus the group \(\Gamma\) of order a power of five
acts trivially. In particular \(J[5]\) cannot be rational over \(K\).
Otherwise it would be rational over \(F\), contradicting good
reduction at a prime over \(11\), which splits completely in \(F\),
since
\[
                    \#J(\F_{11})\le(1+\sqrt{11})^4<5^4.
\]
Any \(K\)-rational point of exact \(\lambda\)-power order
\(\lambda^m\) generates \(J[\lambda^m]\) over \(\OO\), by the same
cardinality argument. This excludes \(m\ge4\) and gives rationality
over \(F\) for \(m<4\), as desired.
\end{proof}

\subsubsection{Descent of the curve points}
\begin{proof}[Proof of Proposition~\ref{prop:five-tower}]
For \(r\ge3\) let \(\sigma\) generate the order five subgroup of
\(\Gamma\). By Lemma~\ref{lem:five-rank}, \(\sigma P-P\) is torsion
for all \(P\in J(K)\). By Lemma~\ref{lem:five-torsion} this difference
is fixed by \(\sigma\), hence killed by five. To exclude a nonzero
translation on a curve point, we use the Abel--Jacobi embedding
\(j:C\to J\), \(P\mapsto[P-\infty]\). If \(P\in C(K)\) is moved,
its five distinct conjugates have images \(j(P)+iT\), \(0\le i<5\),
where \(T=\sigma j(P)-j(P)\) is a fixed point of order five.
Thus \(P+\sigma^2P\sim2\sigma P\). Two distinct linearly equivalent
effective divisors of degree two on a genus two curve are canonical
by Riemann--Roch. Hence \(\sigma P\) is a Weierstrass point. All
its conjugates are then Weierstrass points, whose pairwise differences
are killed by two, contradicting the nonzero difference killed by five.
It follows by induction that \(C(K)=C(\Q(\zeta_{25}))\) for \(r\ge2\).

Suppose now \(x^5+y^5=1\) with \(xy\ne0\) in \(K\). The map
\((x,y)\mapsto(xy,1-2x^5)\) gives a point of \(C(K)\).
Applying it also to \((-x/y,1/y)\) shows that
\(xy,-x/y^2,x^5,y^5\) are all in \(\Q(\zeta_{25})\). Thus \(y^3\),
and then \(y\) and \(x\), belong to this same field. This contradicts
Kolyvagin's theorem \cite[Theorem~7(a)]{Kol2}, which also handles
\(r=1,2\) directly.
\end{proof}

\subsection{Higher prime powers and the proof of Theorem~\ref{thm:general-powers}}
\label{sec:layers}
We first establish a result for the multiples of the conductor
prime. We will use only part of it in the proof for all exponents.

\begin{proposition}\label{prop:diagonal}
Let \(p\ge5\) be prime and let \(r\ge1\) be an integer.
For every positive integer \(n\) divisible by \(p\), the Fermat equation
\[
                       x^n+y^n=z^n
\]
has no nontrivial solutions over \(\Q(\zeta_{p^r})\) in the ranges
given by the following table.
\[
\begin{array}{c|cccccc}
p &5&7&11,13&17\le p\le37&41\le p\le67&p\ge71\\ \hline
r &\text{all }r&r\le3&r\le5&r\le7&r\le13&r\le24
\end{array}
\]
The same conclusion holds whenever \(p\ge160+63r\log p\).
\end{proposition}

For a prime \(p\ge5\), put \(L_s=\Q(\zeta_{p^{s+1}})\), as in
\cite{Kol2}. Thus the index corresponding to conductor \(p^r\)
is \(s=r-1\). Write \(B_j\) for the Bernoulli numbers, and put
\[
 \mathcal I_p=\{2\le j\le p-3:\ j\ \text{even},\
                          B_j\equiv0\bmod p\},\qquad I(p)=\#\mathcal I_p .
\]
By Kummer's criterion, \(p\) is regular if and only if \(I(p)=0\).

\subsubsection{A criterion for a given level}
We recall the test in \cite[pp.~505--506]{Kol2}. Define
\(P_0=1\) and
\[
 P_{j+1}(X)=(j+1)XP_j(X)+X(1-X)P_j'(X).
\]
For \(t\in\F_p\setminus\{0,1\}\), write
\[
 G_t=\{t,1-t,1/t,1/(1-t),t/(t-1),(t-1)/t\}.
\]
Call an index \(j\) admissible for \(t\) if \(P_j\) is nonzero at
some element of \(G_t\). For \(s\ge1\), consider the following
condition for every \(t\). There exist integers
\[
 0=d_0<d_1<\cdots<d_s\le c\le p-3
\]
such that each interval \((d_{i-1},d_i]\) contains at least
\(I(p)+1\) admissible indices of each parity. The index \(c\) must
itself be even and admissible, with \(p-1-c\notin\mathcal I_p\).
This condition gives \(s\le\varphi_1(p)\) in Kolyvagin's notation,
since his \(c(t)\) is at least the chosen \(c\).

\begin{proposition}\label{prop:layer-test}
Suppose the condition above holds and set
\(D=p-1-2s(I(p)+1)\). The Fermat equation of exponent \(p\)
has no nontrivial solution over \(L_s\) if \(p\) is regular, or if
\(p\ge29\) and
\[
 U(p^{s+1},p)<
          \left(\frac{pD}{p-1}-1\right)\log p-\log2 .
\]
Here \(U\) is defined in \eqref{eq:Ubound}.
\end{proposition}
\begin{proof}
For regular \(p\) the assertion follows from \cite[Theorem~4]{Kol2}
and the inclusion \(L_s\subseteq L_{\varphi_1(p)}\).
In the other case suppose \(P=(x:y:z)\) is a nontrivial solution.
Take integral coordinates with at least one unit at the unique prime
\(\p\) above \(p\), by clearing denominators and dividing by
a common power of \(1-\zeta_{p^{s+1}}\). Counting the indices in
the intervals gives \(2s(I(p)+1)\le p-3\), so \(D\ge2\).

Apply \cite[Theorem~3(d)]{Kol2} to the signed triple \((x,y,-z)\).
One coordinate is divisible by \((1-\zeta_p)^D\) in \(\OO_{L_s}\).
The other two are units at \(\p\) by reduction of the equation.
Permuting the signed terms, we can assume \(x\) is the nonunit
and \(x^p+y^p=z^p\). For \(v(p)=1\) we obtain
\[
 v(x/y)\ge D/(p-1),\qquad
 \sum_{\xi^p=1}v(z/y-\xi)=p\,v(x/y).
\]
Thus one summand exceeds \(1/(p-1)\). Any two distinct \(p\)-th
roots of unity have difference of value \(1/(p-1)\), so all other
summands equal \(1/(p-1)\). For the exceptional \(\xi\) we find
\[
 v(z/y-\xi)\ge pD/(p-1)-1 .
\]
As \(x\ne0\) we have \(z/y\ne\xi\). Total ramification gives local
weight one, whence
\[
 \left(\frac{pD}{p-1}-1\right)\log p
 \le h\big((z/y-\xi)^{-1}\big)=h(z/y-\xi)\le h(P)+\log2 .
\]
This forces positive height and contradicts the upper bound following
\eqref{eq:Ubound}.
\end{proof}

\subsubsection{The finite calculation}
For each prime \(17\le p<15000\) let \(R\) be the largest level
listed in Proposition~\ref{prop:diagonal} for this prime. We verify
the criterion at \(s=R-1\). The columns headed by \(0,\ldots,4\)
count the primes with the indicated value of \(I(p)\). The final
two columns give minima over the irregular primes only.
\[
\begin{array}{c|rrrrr|r|r|rr}
 R &0&1&2&3&4&\#\{G_t\}&\max c&\min p&\min D\\ \hline
 7  &5&1&0&0&0&29&26&37&12\\
 13 &5&2&0&0&0&65&52&59&10\\
 24 &1031&542&138&23&1&2\,050\,094&230&101&8
\end{array}
\]
Here the orbit counts are summed over the primes in each row.
The following procedure reproduces the table.
\begin{enumerate}
\item Enumerate primes by trial division. Invert
\(\sum_{j=0}^{p-3}T^j/(j+1)!\) modulo \(T^{p-2}\) over \(\F_p\).
Its inverse has coefficients \(B_j/j!\), so vanishing at the even
indices \(2,\ldots,p-3\) determines \(\mathcal I_p\).
\item Compute \(P_j\) for \(1\le j\le\min(256,p-3)\) by the displayed
recurrence. Run through \(t=2,\ldots,p-1\), skipping elements of
previously tested sets \(G_t\). These sets are orbits under
\(t\mapsto1-t\) and \(t\mapsto1/t\).
\item Starting at \(d_0=0\), take \(d_i\) to be the first index
after \(d_{i-1}\) at which the interval has accumulated \(I(p)+1\)
admissible indices of each parity. Reset both counts and repeat
until \(i=s\). Starting at \(d_s\) itself, choose the first even
admissible \(c\) with \(p-1-c\notin\mathcal I_p\). Require that
all these indices be found within the computed range.
\end{enumerate}
All tests succeed. Section~\ref{sec:verification} gives the files
for reproducing these calculations.

\begin{proof}[Proof of Proposition~\ref{prop:diagonal}]
Writing \(n=pa\), a nontrivial solution of exponent \(n\) gives
one of exponent \(p\) by raising the three coordinates to the
power \(a\). It therefore suffices to consider \(n=p\).
For \(p=5\) use Proposition~\ref{prop:five-tower}.
For \(p=7,11,13\), Kolyvagin \cite[Theorem~7(a)]{Kol2}
treats \(L_2,L_4,L_4\), respectively. Each field contains all
the preceding levels of its tower.

For \(p\ge17\) the bound \(p\ge160+63r\log p\) suffices by
Theorem~\ref{thm:general}, since \(3\nmid p^r\).
For \(p\ge15000\) this covers \(r\le24\). Indeed
\(t-1512\log t\) increases for \(t\ge15000\) and
\(\log15000<14\log2<9.71\), so \(15000-1512\log15000>160\).

For the remaining primes we apply Proposition~\ref{prop:layer-test}
at the level in the table. Only the height comparison for irregular
primes remains. At \(p=37,59,101\), respectively, both denominators
in \eqref{eq:Ubound} exceed \(1,2,4\), respectively, and they increase
with \(p\). Since \(\log p>3\), \(\log2/\log p<1/4\), and
\(46/(p\log p)<1\), the three rows give
\[
\begin{array}{c|ccc}
  R&7&13&24\\ \hline
  U(p^R,p)/\log p & <8 & <7 & <25/4\\
  pD/(p-1)-1-\log2/\log p & >43/4 & >35/4 & >27/4
\end{array}
\]
using the last two columns of the preceding table. In each case the
required strict inequality follows. Inclusion of fields now proves
the result at every \(r\le R\).
\end{proof}

\subsubsection{Reduction of Theorem~\ref{thm:general-powers}}

For each listed prime it suffices to work at the largest indicated level, since
\(K_{p^r}\subseteq K_{p^R}\) for \(r\le R\). At that level we
must exclude \(6,8,9\) and the primes \(q\ge5\), by
Section~\ref{sec:strategy}. We use the three supplementary notes
\cite{PrimeNote,PS,Tower}. For the case \(q=p\) at level two,
\cite{PS} uses Proposition~\ref{prop:diagonal}, proved above.
The other inputs from this paper used for the ranges below are
Theorems~\ref{all} and~\ref{thm:general}, the height estimates of
Section~\ref{sec:general-upper} and Proposition~\ref{prop:five-tower}.

By \cite[Theorem~1.1]{PS} all exponents are settled for
\(5\le p\le31\) at levels one and two.
By \cite[Theorem~1.3]{PrimeNote} all prime exponents \(q\ge5\)
are settled for \(p\) in
\[
                     \mathcal P=\{59,107,179,263,359\}
\]
at level one. It remains to handle the higher levels at five,
the three composite exponents at the primes in \(\mathcal P\),
and conductor \(343\).

\subsubsection{The levels at five}

Proposition~\ref{prop:five-tower} handles \(q=5\), and
\cite[Theorem~1.2]{Tower} handles \(6,8,9\) and all primes
\(7\le q\le10000\) at every level. We apply
\cite[Corollary~5.3]{Tower} to the next \(476\) primes, from \(10007\)
through \(14551\). In the notation of \cite[\S4]{Tower}, the test
requires \(H_2=1\), either \(H_3=1\) or \(H_5=H_7=1\), and
constancy of every sequence with values in \(\{0,1,2\}\subset\F_q\) annihilated
by \((X-1)H_1\), with \(X\) acting by shift.

The calculation in \texttt{verify\_levels.py} gives
\(H_1=H_2=H_3=1\) except at \(q=11251\), where
\[
 H_1=X+6835,\quad H_3=X+3375,\quad H_2=H_5=H_7=1.
\]
Here a nonconstant sequence would have the form
\(A+B(-6835)^j\), \(B\ne0\). The first four powers of \(-6835\)
are distinct modulo \(11251\), which is impossible on three symbols.

For \(q\ge14557\), the prime is unramified and \(K_{5^r}\)
contains no primitive cube roots of unity. Thus
\cite[Theorem~1.1]{PrimeNote} gives \(h\ge\log(q/3)\).
For \(t\ge14557\) the last fraction in \eqref{eq:Ubound} dominates
the other two at \(m=5^{3559}\), by direct comparison. At \(t=14557\)
we have
\[
 \frac{(0.04639t-4.4/t)\log(t/3)-2.56}{\log5}>3559.53 .
\]
Consequently \(U(5^{3559},q)<\log(q/3)\) throughout this range,
by monotonicity. This proves the first row.

\subsubsection{The exponents 6, 8 and 9 at the remaining conductors}

Let \(L=K_m\), with either \(m=p\in\mathcal P\) and
\(F=\Q(\sqrt{-p})\), or \(m=343\), \(p=7\) and \(F=K_{49}\).
In both cases \([L:F]\) is a prime greater than three. Consider
\[
 E_{27}:\ Y^2=X^3-432,\qquad E_{32}:\ Y^2=X^3+4X.
\]
For each curve we check all characters of \(\Gal(L/\Q)\)
nontrivial on \(\Gal(L/F)\). These are the characters of order
greater than two in the first case, and the primitive characters
modulo \(343\) in the second. The following are lower bounds for
\(10^6|L(E_N,\chi,1)|\), rounded down after allowance for the tails.
\[
\begin{array}{c|rrrrrr}
 m&59&107&179&263&359&343\\ \hline
 \#\chi&56&104&176&260&356&252\\
 E_{27}&42501&21474&7863&8970&3004&50303\\
 E_{32}&56962&48972&79009&1492&7350&3864
\end{array}
\]
Specifically, using the formula of \cite[\S3.5]{MS}, put
\[
 T=\sum_{j\ge1}\frac{a_j\chi(j)}j e^{-2\pi j/(m\sqrt N)},\qquad
 L(E_N,\chi,1)=T+\chi(N)\frac{\tau(\chi)^2}{m}\overline T ,
\]
where \(\tau(\chi)=\sum_{b\bmod m}\chi(b)e^{2\pi i b/m}\).
The root numbers of both untwisted curves are \(+1\).
The scripts \texttt{verify\_689.py} and \texttt{verify\_343.py}
use \(12000\) terms and round outwards to multiples of \(10^{-36}\).
Since \(|a_j|\le j\) and the exponential ratio is below \(0.997\),
the combined tail is at most \(2(0.997)^{12001}/0.003<10^{-11}\).

By \cite[Corollary~14.3(2)]{Kat}, for \(R\in E_N(L)\) and
\(\sigma\in\Gal(L/F)\), the difference \(\sigma R-R\) is torsion.
It reduces to zero at \(p\) by total ramification, hence has
\(p\)-power order by good reduction. Choose a prime
\(\ell\equiv1\bmod m\), \(\ell\equiv-1\bmod12\) by Dirichlet's
theorem. Both reduced groups have order \(\ell+1\), by bijectivity
of cubing for \(E_{27}\) and cancellation at \(X,-X\) in the
character sum for \(E_{32}\). Since \(\ell\) splits in \(L\)
and \(p\nmid\ell+1\), reduction kills no nonzero \(p\)-torsion.
Thus \(E_N(L)=E_N(F)\).

Normalize \(z=1\). For \(n=6,9\), put \(u=x^{n/3}\), \(v=y^{n/3}\).
The point \((12/(u+v),36(u-v)/(u+v))\) on \(E_{27}\) recovers
\(u,v\) over \(F\). For \(n=8\), take \(u=x^2,v=y^4\) in the
map to \(E_{32}\) of Section~\ref{sec:eighth}, and then interchange
\(x,y\). Thus \(x^2,y^2\in F\). In each case the degrees of \(x,y\)
over \(F\) are at most three and divide \([L:F]\), so \(x,y\in F\).
For \(F=K_{49}\) this contradicts \cite[Theorem~1.1]{PS}.
For the quadratic fields use Aigner's results~\cite{Aig4,Aig69}, as recalled in
\cite[\S5]{JM} for \(6,9\) and for the quartic obtained from \(8\)
by squaring the coordinates. None of these fields is \(\Q(\sqrt{-7})\).

\subsubsection{Prime exponents at conductor 343}

Put \(K=K_{343}\), \(F=K_{49}\). Proposition~\ref{prop:diagonal}
settles \(q=7\). For \(q\ge67\) we have
\[
              h\le U(343,q)<\log(q/3)\le h
\]
by \eqref{eq:Ubound} and \cite[Theorem~1.1]{PrimeNote}. The strict
inequality holds at \(67\) and then follows by monotonicity.
We use the notation of \cite[\S\S3--4]{PS}. The script
\texttt{verify\_343.py} performs the finite tests.

For \(5\le q<67\), \(q\ne7\), write the signed equation \(x^q+y^q+z^q=0\). Use \cite[\S3]{PS} over \(L=K(\zeta_q)\), replacing \(m,d,g\) by \(343,147,3\). The Stickelberger gcds \(H_i\) use conductors \(343q,7q,q\) for positive indices and 343 at index zero. These are valid norm targets, and the proof needs no intermediate conductor. The local logarithmic coefficients and their parity use only that \(K\) is unramified at \(q\).

For \(q\le29\), \(q\ne7\), we have \(H_1=H_2=H_3=1\). Hence a vanishing coordinate above \(q\) vanishes everywhere above it. Indeed the second coefficient detects zeros in conjugate pairs, and placing that zero in the second position forces the constant \(c_1+\bar c_1\) to be zero, as in \cite[\S3]{PS}. For \(q\ge29\) a zero gives
\[
h\ge(q-1)f\log(q)/294-\log2,\qquad f=\operatorname{ord}_{343}(q),
\]
which exceeds \(U(343,q)\) for \(31\le q\le61\). At \(29\) replace \(f\) by 294 using synchronization, again a contradiction.

In the absence of a zero, the slope \(t=y/(x+y)\) has \(c_2=w=t(1-t)\), \(c_3=w(1-2t)\). For \(q\le29\), the tests at indices two and three give
\(\bar c_i=(-1)^i c_i\) for \(i=2,3\). For the remaining primes
the script checks directly that \(c_2,c_3\) are linear combinations
of products of the \(c_i\) with \(2\le i\le24\), \(H_i=1\), of
total index at most \(24\). The recurrence
\(c_{i+1}=t(1-t)c_i'(t)\), \(c_1=t\), gives
\(c_i(1-t)=(-1)^i c_i(t)\) for \(i\ge2\), so evaluation at
\(\bar t\) and at \(1-t\) agrees on both \(c_2,c_3\). To see the
exceptional calculation explicitly, consider \(q=43\). There \(H_3=H_5=1\), so the quotient \(c_5/c_3=1-12w\) fixes \(w\) under conjugation whenever defined. If \(c_3=0\) then \(t=1/2\) on that component and its conjugate. Thus always \(\bar t=1-t\). Applying this to the next cyclic slope gives \(t^2-t+1=0\), pattern (E) of \cite[Lemma~3.2]{PS}.

Consequently either \(f\) is odd and \(q\equiv1\pmod3\), or \(f\equiv2\pmod4\) and \(q\equiv-1\pmod3\), by the action of Frobenius on the sixth roots. For eligible \(q\ge29\) other than 43, the script checks \(H_0=1\) and \(q\log(q/3)/4-\log2>U(343,q)\). The lower bound in \cite[\S3.2]{PS} still applies since the roots of unity have order dividing \(686\), prime to \(q\). Hence (E) remains only for \(q=5,17,43\).

\subsubsection{The vanishing coordinate and two split primes}

For \(q<29\), \(q\ne7\), all \(H_i\) are one except \(H_8=X+9\) at 13 and \(H_8=X+7\) at 19. Every gcd with \(\sum_{j=0}^{48}X^{6j}\) is one. As in the proof of \cite[Lemma~3.1]{PS}, the unramified Kummer radical comes from \(\Q(\zeta_{7q})\), since the transfer group has order \(49\), prime to \(q\). The subspace fixed by \(s:\zeta_q\mapsto\zeta_q^{-1}\) over \(K\) vanishes by \cite[Proposition~4.3]{MS}. Put the vanishing coordinate last and start the descent of
\cite[\S4.2]{PS} with the new slope \(t=-x/y\). For
\(\zeta=\zeta_q\), put
\[
 B_i=t+\frac{(1-t)^2}{2-\zeta^i-\zeta^{-i}},\qquad R=B_1/B_2.
\]
At a place \(v\mid q\) normalize \(v(\zeta-1)=1\). Initially
\(D_v=v(1-t)\ge(q-1)^2\), and \(1-t^q\) has valuations divisible
by \(q\) away from \(q\). At every step these conditions imply
that \(R\) represents an unramified class fixed by \(s\), hence
\(R=u^q\) in \(L\). Since \(R\) is fixed by \(s\), the element
\(t'=(u\,s(u))^{(q+1)/2}/R\) is fixed by \(s\) and satisfies
\((t')^q=R\). The identity for \(1-R\) in \cite[\S4.2]{PS}
preserves the valuation condition away from \(q\), and gives
\(v(1-R)=2D_v-2\) above \(q\). As \(v(1-t')\) is positive
and even, it equals \(2D_v-q-1>D_v\). The same homogeneous
quadratics give \(q h(t')\le 2h(t)+4\log2\). Iteration forces arbitrarily large valuations of \(1-t\)
at a fixed place of \(L\), while \(h(1-t)\le h(t)+\log2\)
stays bounded. This contradicts the product formula.

For pattern (E) at \(q=17,43\), apply the even-index tests of \cite[\S4.1]{PS}. Each indicated prime splits completely in \(L\) and each index satisfies \(H_k=H_{q-k}=1\). This annihilates the corresponding unramified component. After permuting coordinates so that the second and third
are units, enumerate \(t=-x/y\) modulo \(\ell\) with \(t^q-1\)
a nonzero \(q\)-th power. If \(w\) is the indicated root and
\(w^{\delta(a)}=a^{(\ell-1)/q}\), the test at index \(k\) retains
precisely the slopes satisfying
\[
 \sum_{i=1}^{(q-1)/2} i^{-k}
 \delta\left(t+\frac{t^2-t+1}{1-w^i-w^{-i}}\right)=0
 \quad\text{in }\F_q .
\]
No slope survives.

\[
\begin{array}{c|rrcc}
q &\ell&\text{root of order }q&\text{indices}&\text{successive counts}\\ \hline
17&46649&41883&2,4 &2959,\ 156,\ 0\\
43&58997&53021&4,10&775,\ 14,\ 0
\end{array}
\]

\subsubsection{The quintic at conductor 343 in pattern (E)}

It remains to exclude pattern (E) for \(q=5\). The prime \(5\) is inert, of order 294 modulo 343. Put \(H=\operatorname{Gal}(K/F)=\langle h\rangle\), extended to fix \(\zeta_5\), and \(e=1-\frac17\sum_{u\in H}u\). All four \(H_i\) equal one. Thus the odd class group modulo five of \(L\) vanishes. By the virtual-unit sequence and Kummer pairing of \cite[\S3]{PS}, the new part \(e\operatorname{Cl}(L)[5^\infty]\) vanishes as well. Indeed the odd unit classes are fixed by \(H\), so the new odd unramified radical is zero, giving the even assertion by duality.

We adapt the local calculation of \cite[\S5]{Tower} to \(q=5\). Its local group \(H\) now has order seven, prime to five and acting trivially on \(\mathbb F_{25}\). Write \(k=\mathbb F_{5^{294}}\), \(V=ek\), and \(\Phi z=z^5\). Both \(1\pm\Phi\) are invertible on \(V\) because their kernels in \(k\) are fixed by \(H\).

Write \(\rho(u,Y)=(\zeta_5 u,Y)\). For the Jacobian of \(Y^2=1-4u^5\) with \(\lambda=1-\rho_*\), the local logarithm calculation has genus two and \(D=-2(2^4-1)/5\equiv4\). In the nonzero-\(D\) construction of \cite[\S5]{Tower} the two evaluation families have leading coefficients \(-z/2\) and \(-(z-\Phi z)/2\) at depths four and three. Here \(L_j\) are the logarithms dual to
\(u^{j-1}du/Y\), \(j=1,2\). The coefficients of the integrated
series in the critical case are
\[
 C_j=2D^{-1}j^{-1}-2D^{-2}j^{-2}=1\quad(j=1,2)\quad\text{in }\mathbb F_5.
\]
The denominator estimate \(l-1-4v_5(l)\ge0\) has equality only at 1 and 5, and \(\binom{-1/2}{4}=35/128\) removes the latter term. Thus after averaging over \(\operatorname{Gal}(L/K)\), the scaled logarithm rows \((4L_1,4^2L_2)\) give the families \((z,z)\) and \((w,2w)\) up to sign, with \(w=z-\Phi z\). Their interpolants are \(z\) and \(wX\). More precisely, let \(A\) be this Jacobian and put
\(M=eA(L_{\mathfrak P})^{\wedge}_5\), \(N=M^{\Gal(L_{\mathfrak P}/K_{\mathfrak p})}\), where
\(K_{\mathfrak p}\) and \(L_{\mathfrak P}\) denote the completions of \(K\) and \(L\)
at five. The superscript \(\wedge\) denotes pro-five completion.
Since \(A[\lambda]\) is fixed by \(H\), the module \(M\) is free
of rank \(2\dim_{\F_5}V\) over \(\Z_5[\zeta_5]\) by the logarithm
on an open subgroup. The two evaluation families indexed by a
basis of \(V\) give a basis modulo \(\lambda\), by their distinct
depths and invertible leading maps. Their characters under
\(\zeta_5\mapsto\zeta_5^a\) are \(1,a^{-1}\) modulo five. Thus
after multiplying the second family by \(\lambda\) and averaging,
they give a basis of \(N\) as in \cite[Lemma~5.2]{Tower}. The two displayed logarithm families form a
basis modulo five, so the logarithm identifies \(N\) with
\((e\OO_{K_{\mathfrak p}})^2\). Vanishing of the interpolation constant
corresponds precisely to membership in \(N\cap\lambda M\).

Put \(\mathcal M=e(A(L)\otimes\Z_5)\).
By Kummer evaluation of \((1-Y)/2\) as in \cite[\S5]{Tower}, the
image of \(\mathcal M/\lambda\mathcal M\) consists of virtual units.
A class in the kernel of localization gives an everywhere
unramified fifth-root extension, since it is locally trivial
above five. Its new part vanishes by the class group calculation
and Kummer duality. Thus localization is injective modulo
\(\lambda\). As \(\lambda^4\) is five times a unit and both modules
are \(\lambda\)-torsion free, successive division shows that
local divisibility by \(5^d\) implies global divisibility by
\(5^d\). Full conjugation acts trivially modulo \(\lambda\) on the global new module, since its odd evaluation image is zero. Therefore the interpolation constant of a global invariant class is fixed by conjugation on \(K\).

Normalize back to \(x^5+y^5=1\). The residues \(a,b\) are distinct primitive sixth roots with \(ab=1\) and \(\bar a=b\). If \(hx\ne x\), put \(d=v_5(hx-x)\ge1\) and \(Z=((hx-x)/5^d\bmod 5)/b^4\ne0\). Use the map \((u,(1-Y)/2)=(xy,x^5)\) and apply the
cube-root calculation of \cite[\S5]{Tower} to \((x,y)\) and \((-y/x,1/x)\). The local integration bounds remain valid since \(1-1/5-1/4>1/2\). Dividing the differences of the corresponding points and their translates by \(5^d\) gives global new invariant classes with unscaled logarithms \((Z,Z)\) and \((a^2Z,a^2Z)\) modulo five. Their scaled interpolation constants are \(2Z\) and \(2a^2Z\). Both must be fixed, impossible since \(a^2\ne b^2\). Hence \(hx=x\), and \(hy=y\) because \(K\) has no nontrivial fifth roots of unity. The point descends to \(F\), contradicting \cite[Theorem~1.1]{PS}.

\begin{proof}[Completion of the proof of Theorem~\ref{thm:general-powers}]
The two residue patterns exhaust the cases at \(343\). We have
now excluded all prime exponents \(q\ge5\) and \(6,8,9\) at the
top of every indicated range. Raising the coordinates to the
appropriate power and using the inclusions of fields proves
the assertion for every integer \(n\ge5\).
\end{proof}

\subsection{Proof of Theorem~\ref{thm:towers} and Remark~\ref{rem:towers}}\label{sec:frob}
We extend the Frobenius argument of \cite[v1, proof of Proposition~4.11]{MS}.
We use \(U(m,t)\) from \eqref{eq:Ubound} and derive a further height
estimate for integer exponents by adjoining a sixth root. We treat
powers of the ramified prime separately.

\subsubsection{A power of Frobenius}
\begin{lemma}\label{lem:frobminor}
Let \(q\ge5\) be prime, \(q\nmid m\), and put
\[
 E=\operatorname{lcm}(1,2,\ldots,q-3),\qquad
 \sigma=\Frob_q^{E}\in\Gal(K_m/\Q).
\]
Let \((x,y,z)\) be a nontrivial solution of \(x^q+y^q=z^q\)
over \(K_m\) and put \(P=(x:y:z)\). Then either \(\sigma P=P\)
or \(2h(P)+\log2\ge\log q\).
\end{lemma}

\begin{proof}
Change sign on the third coordinate and scale locally at a place
over \(q\) so the minimum valuation is zero. Write the resulting
coordinates as \(x,y,z\). Reduction gives \(x+y+z=0\) by Frobenius.
If any coordinate vanishes, the reduced point is rational over
\(\F_q\). Otherwise let \(u=y/(x+y)\). Since \(q\) is unramified,
\[
 u^q+(1-u)^q=\left(\frac{-z}{x+y}\right)^q\equiv1\bmod q^2 .
\]
It follows that the reduction of \(u\) is a root of the polynomial
\((T^q+(1-T)^q-1)/(qT(T-1))\) modulo \(q\).
Its degree is \(q-3\), with leading coefficient one. The projective
reduction is determined by this root, and its field of definition
has degree at most \(q-3\). Thus \(\sigma\) fixes the reduction at
every such place. We use here that arithmetic Frobenius on \(K_m\)
is the single automorphism with exponent \(q\) on \(\zeta_m\).

If \(\sigma P\ne P\), choose a nonzero two-by-two minor of coordinate
vectors of \(P,\sigma P\). At every finite place its absolute value
is at most the product of their maximum norms. At every place above
\(q\) there is a further factor \(q^{-1}\) by equality of reductions.
At infinity allow a factor two. The product formula proves the claim.
\end{proof}

\subsubsection{Descent to a smaller conductor}
\begin{proposition}\label{prop:explicit-tower}
Let \(m\ge3\) and let \(q\ge29\) be a prime with \(q\nmid m\).
Suppose that \(\ell-1\mid E\) for each odd \(\ell\mid m\). Set
\(m_0=\gcd(m,q^E-1)\). If
\[
 2U(m,q)<\log(q/2),\qquad q\ge160+63\log m_0 ,
\]
then every nontrivial solution of \(x^q+y^q=z^q\) over \(K_m\)
satisfies \(h(x:y:z)=0\).
\end{proposition}
\begin{proof}
A positive-height point would be fixed by \(\sigma\).
For \(\ell^a\Vert m\), write \(b=\min(a,v_\ell(q^E-1))\).
Here \(b\ge1\), and for \(\ell=2\) one has \(b\ge\min(a,2)\).
The projection of \(\sigma\) generates the kernel of reduction
from units modulo \(\ell^a\) to units modulo \(\ell^b\).
Indeed if \(b<a\), raising \(q^E\) successively to the \(\ell\)-th
power increases the valuation of the difference from one by precisely
one each time, by the binomial expansion. Thus the order equals
\(\ell^{a-b}\). These orders are pairwise coprime, so the cyclic
group generated by \(\sigma\) is the product of the kernels.
Its fixed field is \(K_{m_0}\). Normalize the third coordinate to
one to see that the point is defined there. Theorem~\ref{thm:general}
now excludes it.
\end{proof}

\begin{example}\label{ex:two-tower}
Over \(K_{2^{200}}\), every prime exponent \(q\ge1039\) is excluded.
Indeed for any \(m=2^a\) the fixed index in
Proposition~\ref{prop:explicit-tower} satisfies
\[
 m_0\le 2^{v_2(q^2-1)+v_2(E)-1}
     \le (q+1)(q-3)<q^2 .
\]
One of \(q-1,q+1\) has 2-adic valuation one, and \(2^{v_2(E)}\le q-3\).
Thus \(q>160+63\log m_0\) for \(q\ge1039\) since
\(t-126\log t\) increases for \(t\ge1039\) and
\(\log1039=10\log2+\log(1+15/1024)<6.95\). At \(q=1039\) one has
\(2U(2^{200},1039)<5.87<6.25<\log(1039/2)\).
Monotonicity now gives the result. By inclusion this covers every
\(K_{2^a}\) with \(a\le200\).
\end{example}

\subsubsection{The three absolute values}

\begin{lemma}\label{lem:distinct-absolute-values}
Let \(n\ge3\) be an integer and \(P=(x:y:z)\) a nontrivial
solution of \(x^n+y^n=z^n\) over \(K_m\).
If \(|x|,|y|,|z|\) are pairwise distinct at one complex embedding, then
\[
                       h(P)\ge\tfrac12\log n-\log 2 .
\]
\end{lemma}
\begin{proof}
Write \(c\) for complex conjugation and put
\[
   W=(x c(x)-y c(y))(y c(y)-z c(z))(z c(z)-x c(x)).
\]
This is nonzero. At an infinite place divide the three squared
absolute values by the largest one, and arrange the results as
\(1>B>A>0\). Since \(c\) commutes with all embeddings, the
absolute value of \(W\) divided by the sixth power of the maximum
norm is \((1-B)(B-A)(1-A)\).
The triangle inequality gives \(1-B^{n/2}\le A^{n/2}\) and
\(B^{n/2}\ge1/2\). The derivative of \(t^{n/2}\) on \([B,1]\)
is at least \(n/4\). Consequently
\[
 (1-B)(B-A)(1-A)
 \le\frac4n A^{n/2}(1-A)^2\le\frac{64}{n^3},
\]
where the maximum of \(A^{n/2}(1-A)^2\) occurs at \(A=n/(n+4)\).
At each finite place \(v\) the absolute value of \(W\) is at most
\(\norm{(x,y,z)}_v^3\norm{(c(x),c(y),c(z))}_v^3\), with maximum norms.
The product formula and \(h(cP)=h(P)\) give
\(0\le6h(P)+\log64-3\log n\).
\end{proof}

This proves the assertion following Remark~\ref{rem:towers} about
equal moduli. Indeed, for \(Q=44\log m/\log\log m\) and \(n\ge Q\),
\[
 2h(P)\le2U(m,Q)=\left(\frac{2}{44\cdot0.04639}+o(1)\right)\log\log m
             <\log Q-2\log2
\]
for sufficiently large \(m\), by \eqref{eq:Ubound}. Apply
Lemmas~\ref{lem:distinct-absolute-values} and~\ref{lem:general-moduli}.

\subsubsection*{A sixth-root estimate}
Let \(m\ge3\), \(n\ge100\) and let \(P=(x:y:z)\) be a nontrivial
solution of \(x^n+y^n=z^n\) over \(K_m\) with \(h=h(P)>0\).
We claim that
\begin{equation}\label{eq:sixth-towers}
                       (0.068n-2)h\le\log m+6.
\end{equation}
\begin{proof}[Proof of \eqref{eq:sixth-towers}]
We follow \cite[\S4.3.2, proof of Theorem~1.5]{MS}, keeping track of
the ramification at the primes dividing \(m\). Put \(H=nh\).
By Lemma~\ref{lem:general-moduli}, we may arrange the signed \(n\)-th
powers as \(A=B+C\) with \(|A|\ne|C|\) at a complex embedding.
With the notation of Section~\ref{sec:general-prelim}, the estimate
for the contribution at infinity in Case~1 of
Section~\ref{sec:general-upper} applies to \(B\), since it only
uses the inequality of the moduli of \(A,C\). Thus
\[
             \sum_{v\nmid\infty}n_v\lambda_B(v)\ge H-2h-\log2.
\]
Let \(\omega\) be a primitive cube root of unity and put
\[
 U^6=C/A,\qquad F=K_m(\omega,U),\qquad
 W(V)=(1-V,\omega-\omega^2 V),\quad V=U,-U.
\]
Then \(d=[F:\Q]\le12\varphi(m)\) and \(6h(U)=h(C:A)\le H\).
For \(\xi=1,\omega,\omega^2\), the directions of \(W(\xi)\) and
\(W(-\xi)\) are given, respectively, by the rows in
\[
 \A=\{(0,1),(1,-1),(1,0)\},\qquad
 \mathcal B=\{(2,-1),(1,1),(1,-2)\}.
\]
Neither \(W(U)\) nor \(W(-U)\) lies on any of these lines, since
\(1-U^6=B/A\ne0\).

At each finite place of \(F\) put
\[
 c_v=(\lambda_B(v)-2\nu_v(6))_+,\qquad
 \mathcal C=\sum_{v\nmid\infty}n_vc_v\ge H-2h-\log72.
\]
If \(c_v>0\), then \(|V|_v=1\) and \(\nu_v(1-V^6)=\lambda_B(v)\).
Choose \(\xi\in\mu_6\) nearest to \(V\) at \(v\). For
\(\eta\in\mu_6\) different from \(\xi\) we have
\(\nu_v(V-\eta)\le\nu_v(\xi-\eta)\). Since
\(\prod_{\eta\ne\xi}(\xi-\eta)=6\xi^5\), it follows that
\(\nu_v(V-\xi)\ge\lambda_B(v)-\nu_v(6)\).
For the row \(\alpha_v\) in the direction of \(W(\xi)\), the
determinant \(\det(\alpha_v,W(V))\) is an integral multiple of
\(V-\xi\) over \(\OO_F\). Also
\(W_2(V)-\omega^2W_1(V)=\omega-\omega^2\), whence
\(\|W(V)\|_v\ge|6|_v\). Thus
\[
           |\det(\alpha_v,W(V))|_v\le e^{-c_v}\|W(V)\|_v.
\]
For \(-V\) choose \(-\xi\), interchanging the two sets of rows.
For either sign the sum of \(n_vc_v\) on each line is at most
\(h((V-\xi)^{-1})\le H/6+\log2\).

Each of the six primitive rows admits a completion in
\(\mathrm{SL}_2(\Z)\). Choose the complementary row and the slope as in
Section~\ref{sec:spectral}, using a coordinate of maximal absolute
value as denominator when \(c_v=0\). By \eqref{jets} we may take
\(\epsilon_v=(b_v+\ind_{\{c_v>0\}})\log\ell/e_v\) at \(v\mid\ell\),
where \(b_v,e_v\) are computed in \(F\). We claim that
\[
             \sum_{v\nmid\infty}n_v\epsilon_v\le\log m+\log72+3h.
\]
Indeed \(F\) is the splitting field of \(T^6-C/A\) over \(K_m\),
of degree dividing \(12\). If \(\ell^r\Vert m\) with \(r\ge1\),
then \(e_v\mid12\varphi(\ell^r)\), so
\[
 \frac{b_v+1}{e_v}\le1+\ord_\ell(e_v)\le r+\ord_\ell(12).
\]
For \(\ell\mid6\) with \(\ell\nmid m\) use \(1+\ord_\ell(12)\).
This gives at most \(\log m+\log72\) above \(6m\). Elsewhere the
extension is tame. If no term is small, \(C/A\) is a unit and the
extension is unramified, so \(\epsilon_v=0\). At the remaining
places \(\epsilon_v\le\log\ell\), and \eqref{eq:general-support}
applied to each of \(A,B,C\) gives the claim.

We use the general spectral inequality of
\cite[\texttt{Spectral.lean}, \texttt{Input.Bound}]{Lean} on
\([1,3)\), of width \(\Delta=2/3\). Put
\[
 S_1=\tfrac14\log(4/3),\quad S_2=\tfrac14\log12,\quad
 a_j=3^{-1/2}e^{-S_j/2},\quad w_v=a_jc_v,
\]
where \(j=1\) on \(\A\) and \(j=2\) on \(\mathcal B\).
Pull the local data up to the Galois closure of \(F\). A nonzero
vector lies on at most one of the six lines. Thus the stability
expression for each sign is at least
\[
 \tfrac12\big(a_2\mathcal C-2a_1(H/6+\log2)\big)>\Delta,
\]
using \(h\ge(\log4)/6\) from Lemma~\ref{lem:general-moduli},
\(n\ge100\), \(0.55695<a_1<0.55696\) and
\(0.42319<a_2<0.42320\). The last two bounds follow by taking
eighth powers. With \(J,S_v,\delta_v\) as in the proof of
Lemma~\ref{lem:balanced}, the inequality reads
\[
 \begin{aligned}
 \sum_{v\nmid\infty}n_v(\psi_v+2\Delta\delta_v-w_vS_v)
     &\le\Delta(J+2\kappa),\\
 \psi_v&=\int_1^3\min\{tw_v,2c_v-tw_v,c_v-\epsilon_v\}\frac{dt}{t^2},
 \end{aligned}
\]
where \(\kappa=\tfrac52\log3-\log(4\pi)-\gamma_{\rm Euler}<0.3\).

For each embedding \(\tau:F\hookrightarrow\mathbb C\) put
\(N_\tau=(1+|\tau U|^2)^{1/2}\). As in the proof of
Lemma~\ref{lem:balanced}, choose \(\lambda_R\in\OO_F\) with
\(\lambda_R U\in\OO_F\) and \(\tau(\lambda_R)=R/N_\tau+O(1)\).
Indeed these scalars form a nonzero ideal before imposing the
archimedean conditions, and the targets agree on conjugate pairs.
For \(X=\lambda_R W(V)\) take the two rows
\(\tau(\lambda_R W(U))\) and \(\tau(\lambda_R W(-U))\) for every
embedding \(\tau\) of \(F\), retaining multiplicities, and append two zero
rows. Adding the two signs cancels the terms linear in \(\tau U\)
and its conjugate. Pairing conjugate embeddings gives
\[
 \Xi_\sigma=I+\left(\sum_\tau|\tau(\lambda_R)|^2N_\tau^2\right)G
\]
for every embedding of the Galois closure, with \(G\) as in
Section~\ref{sec:spectral}. Hence \(S_v\to S_j\), since
\(\alpha_vG^{-1}\alpha_v^{\mathsf t}\) is \(2/3\) on \(\A\)
and \(2\) on \(\mathcal B\). Moreover,
\[
 \begin{aligned}
 \tfrac12 J&=\log R+\tfrac12\log d+\tfrac14\log3+o(1),\\
 \sum_{v\nmid\infty}n_v\delta_v
 &=\frac1d\sum_\tau\log|\tau(\lambda_R)|
       -\sum_{v\nmid\infty}n_v\log\|W(V)\|_v\\
 &\ge\log R-h(U)-\tfrac12\log2+o(1),
 \end{aligned}
\]
by the product formula, since \(N_\tau\le\sqrt2\max(1,|\tau U|)\)
and \(\|W(V)\|_v\le\max(1,|U|_v)\) at finite places.

Splitting the integral at \(1/a_j\) gives
\[
 \int_1^3\min\{ta_j,2-ta_j\}\frac{dt}{t^2}
   =2a_j-\tfrac23+a_j\log(1/(3a_j^2))=2a_j-\tfrac23+a_jS_j.
\]
The term \(c_v-\epsilon_v\) lowers the integral defining \(\psi_v\)
by at most \(\Delta\epsilon_v\). Divide by \(2\Delta\), let
\(R\to\infty\) with \(F,U\) fixed and average over the two signs.
Each place of positive weight uses each set of rows once. We obtain
\[
 g\mathcal C\le\tfrac16 H+\tfrac12\log d+\tfrac14\log3
      +\tfrac12\log2+\kappa+\tfrac12\sum_{v\nmid\infty}n_v\epsilon_v,
 \qquad g=\frac{3(a_1+a_2)-2}{4}.
\]
Since \(0.2351<g<0.2352\) and \(d\le12m\), this gives
\[
 \big((g-\tfrac16)n-2g-\tfrac32\big)h
 \le\log m+(\tfrac12+g)\log72+\tfrac12\log24+\tfrac14\log3+\kappa
 <\log m+6.
\]
This proves \eqref{eq:sixth-towers}.
\end{proof}

\subsubsection{A determinant at an unramified divisor of the exponent}

The reduction of a point of composite exponent can have larger
degree than in Lemma~\ref{lem:frobminor}. Moreover, a prime divisor
of the exponent may be small. To accommodate both possibilities
we compare several conjugates at once.

\begin{lemma}\label{lem:orbit-det}
Let \(n\) be a sufficiently large integer and \(q\mid n\) a prime
with \(q\nmid m\). Put
\[
 E_n=\operatorname{lcm}(1,2,\ldots,n^2),\quad
 \sigma=\Frob_q^{E_n},\qquad D=\lfloor 9n/20\rfloor .
\]
If \(P=(x:y:z)\) is a nontrivial solution of \(x^n+y^n=z^n\)
over \(K_m\) with \(h(P)\le n/53\), then its orbit
under \(\langle\sigma\rangle\) has size at most \(2Dn\).
\end{lemma}

\begin{proof}
First we show that the orbit reduces to one point at each place
over \(q\). Put \(d=n/q\) and consider the point
\((x^d:y^d:z^d)\) of exponent \(q\). If a coordinate vanishes
on reduction this reduced point is rational over \(\F_q\).
Write \(X=x^d,Y=y^d,Z=z^d\) after local normalization.
For \(q=2\) we have \(X+Y\equiv Z\bmod 2\), hence
\(2XY=(X+Y)^2-Z^2\equiv0\bmod 4\), so \(X,Y\) cannot both
be units.
For odd \(q\), if no coordinate vanishes on reduction, the slope
\(T=Y/(X+Y)\) satisfies
\[
               T^q+(1-T)^q\equiv1\bmod q^2,
\]
as in Lemma~\ref{lem:frobminor}. Thus its reduction is a zero of
the nonzero polynomial
\((T^q+(1-T)^q-1)/(qT(T-1))\bmod q\), of degree \(q-3\).
For \(q=3\) the polynomial is the constant one, so this case is
impossible. In all cases the reduced point of exponent \(q\)
has degree at most \(q-1\) over \(\F_q\).
The coordinate power map of degree \(d\) on each coordinate has
at most \(d^2\) geometric points in each fibre on \(\PP^2\).
Hence the reduction of \(P\) has degree at most
\((q-1)d^2\le n^2\). This proves the assertion about \(\sigma\).

Suppose the orbit contains more than \(2Dn\) points.
Evaluate the \(t=\binom{D+2}{2}\) monomials
\[
                x^{2i}y^{2j}z^{2(D-i-j)},\qquad i,j\ge0,\quad i+j\le D,
\]
on the points of the orbit. The resulting matrix has rank \(t\).
Indeed \(2D<n\), and a nonzero linear combination vanishing on
the orbit would contradict B\'ezout's theorem on the smooth,
geometrically irreducible Fermat curve of degree \(n\).
Select \(t\) rows with nonzero determinant \(\delta\).

Fix a place \(v\mid q\), and use the valuation \(v(q)=1\).
At least two coordinates are units after local normalization.
As the monomials are symmetric as a set under permutations,
we can use one unit as the denominator and the other as the
second affine coordinate. Write the first point as \((a,b)\)
in this chart, so that \(a\) is integral and \(b\) is a unit.
Every selected point \((X,Y)\) has \(X=a+qS\) with \(S\) integral,
\(Y\equiv b\bmod q\), and
\[
 Y^n=b^n(1+nB(S)),\qquad
 B(S)=\pm\frac{(a+qS)^n-a^n}{nb^n}.
\]
The sign depends only on the permutation. For \(j\ge1\),
the coefficient of \(S^j\) in \(B\) has valuation at least
\(j-v_q(j)\), by \(\binom nj/n=\binom{n-1}{j-1}/j\).

Consider the series
\[
             V(S)=b^2\sum_{k\ge0}
                \frac{\prod_{i=0}^{k-1}(2-in)}{k!}\,B(S)^k .
\]
The coefficient of \(S^j\) has valuation at least \(j/2\).
Indeed for odd \(q\), in the term with \(k\ge1\) and
\(j_1+\cdots+j_k=j\), \(j_i\ge1\), the loss from \(j\) is at most
\[
 v_q(k!)+\sum_i v_q(j_i)
       \le\frac{k-1}{q-1}+\frac{j-k}{q-1}
       =\frac{j-1}{q-1}.
\]
For \(q=2\) the product in the numerator has valuation at least
\(k\), which exceeds \(v_2(k!)\) when \(k>0\), and
\(j_i-v_2(j_i)\ge j_i/2\).
Thus the series converges on the closed unit disc.
For odd \(q\), \(V(S)^n=Y^{2n}\) by the formal binomial identity,
and \(V(S)/Y^2\equiv1\bmod q\). This quotient is one since the
principal units of an unramified extension of \(\Q_q\) are
torsion free for odd \(q\). At two, \(B(S)\equiv0\bmod2\) and
each coefficient of \(B(S)^k\) in the displayed expansion for
\(k>0\) is even. Thus \(V(S)\equiv b^2\equiv Y^2\bmod4\).
The formal identity \(V(S)^{n/2}=Y^n\) and torsion freeness of
\(1+4\OO_{K_{m,v}}\) again give \(V(S)=Y^2\).

Each normalized row is therefore a vector power series in \(S\)
whose coefficient of degree \(j\) has valuation at least \(j/2\).
In the multilinear expansion of the determinant, two equal
degrees give proportional rows. The normalized determinant
has valuation at least
\[
                    \tfrac12(0+1+\cdots+(t-1))=\tfrac{t(t-1)}4.
\]
One may first truncate and then pass to the limit by convergence.
Undoing the normalization gives the usual product of the \(2D\)-th
powers of the row coordinate norms, with the additional factor
\(q^{-t(t-1)/4}\) at every \(v\mid q\). At other finite places
the product alone suffices, and at infinity we allow a factor \(t!\).
All selected points have height \(h(P)\). The product formula for
\(\delta\) now yields
\[
       \tfrac{t-1}4\log q
        \le 2D h(P)+\frac{\log(t!)}t
        \le \frac{2Dn}{53}+\log t.
\]
Since \(t-1=D(D+3)/2\), division by \(Dn\) gives
\[
          \frac{9\log2}{160}\le\frac{(D+3)\log2}{8n}
              \le\frac{2}{53}+\frac{\log t}{Dn}.
\]
This is impossible for large \(n\), since \(9\log2/160>2/53\).
\end{proof}

\subsubsection{Powers of the same prime}

\begin{lemma}\label{lem:last-class}
Fix a prime \(p\). For all sufficiently large \(a\) and every
\(s>2a\), the group \(\Gal(K_{p^s}/K_{p^{s-1}})\) acts trivially on
\(\Cl(K_{p^s})[p^a]\).
\end{lemma}
\begin{proof}
Put \(b=1\) for odd \(p\) and \(b=2\) for \(p=2\).
The tower over \(K_{p^b}\) is a cyclotomic \(\Z_p\)-extension.
By Iwasawa's class number formula and the vanishing of the
\(\mu\)-invariant for abelian fields (Ferrero--Washington,
see \cite[Introduction and \S6.2]{Sh}), we have
\(v_p(\#\Cl(K_{p^s}))\le C_p s\) for a constant \(C_p\ge1\).
Let \(A=\Cl(K_{p^s})[p^a]\) and let \(\gamma\) generate
\(\Gal(K_{p^s}/K_{p^b})\). Its action on \(A/pA\) is unipotent,
since its order is a power of \(p\). The dimension is at most
\(C_p s\), so \(\gamma^{p^j}\) acts trivially on \(A/pA\) for
\(j=\lceil\log_p(C_p s)\rceil\).
If \((T-1)A\subset p^i A\) with \(i\ge1\), the binomial expansion
gives \((T^p-1)A\subset p^{i+1}A\). Thus \(\gamma^{p^{j+a-1}}\)
acts trivially on \(A\). For all sufficiently large \(a\), uniformly
for \(s>2a\), we have \(j+a-1\le s-b-1\). The last subgroup is
generated by \(\gamma^{p^{s-b-1}}\), as required.
\end{proof}

\begin{proposition}\label{prop:pure}
Fix a prime \(p\). For every sufficiently large \(a\), put \(n=p^a\).
At every level \(K_{p^r}\), a nontrivial solution \(P\) of exponent
\(n\) with \(h(P)\le n/53\) has height zero.
\end{proposition}
\begin{proof}
If \(r\le2a\), then \(n\ge160+63\log(p^{2a})\) for large \(a\),
and Theorem~\ref{thm:general} applies. Suppose that \(r>2a\) and
\(h(P)>0\). By Lemma~\ref{lem:general-moduli} the three moduli
are not all equal. Divide by a coordinate whose modulus differs
from both the others. Since \(\mu_{2n}\subset K_{p^r}\), we can
absorb the signs by roots of unity and obtain
\[
 u^n+v^n=1,\qquad u\bar u\ne1,\quad v\bar v\ne1,\qquad
 h(u:v:1)=h(P).
\]
Choose \(s\ge1\) minimal with \(u,v\in L=K_{p^s}\).
If \(s\le2a\), Theorem~\ref{thm:general} applied to \((u:v:1)\)
gives a contradiction. Thus \(s>2a\). Let \(\sigma\) generate
\(\Gal(L/K_{p^{s-1}})\). It fixes \(\mu_n\) and moves at least
one of \(u,v\). Interchanging them if necessary, assume \(\sigma u\ne u\).
For every \(t\in\mu_n\) put
\[
        D_t=\frac{u-t}{u-1},\qquad R_t=\frac{D_t}{\overline{D_t}}.
\]
We have \((R_t)=\mathfrak a_t^n\) for a fractional ideal of \(L\).
Indeed, at any pole of \(u\) the numerator and denominator of \(D_t\)
have the same valuation. At a prime away from \(p\) where \(u\) is
integral, the elements of \(\mu_n\) have distinct reductions since
\(n=p^a\). Thus at most one factor in
\(\prod_{t\in\mu_n}(u-t)=u^n-1=-v^n\) has positive valuation,
and that valuation is divisible by \(n\). This proves the required
divisibility for \(D_t\) and its conjugate away from \(p\).
The unique prime above \(p\) is fixed by conjugation, so its
valuation on \(R_t\) is zero.

By Lemma~\ref{lem:last-class}, \(\sigma\) fixes the class of
\(\mathfrak a_t\). Thus \(\sigma(R_t)/R_t=\varepsilon w^n\) for a
unit \(\varepsilon\) and \(w\in L^\times\), both depending on \(t\).
Dividing by the conjugate gives
\[
 \left(\frac{\sigma(R_t)}{R_t}\right)^2
   =\frac{\varepsilon}{\bar\varepsilon}
        \left(\frac{w}{\bar w}\right)^n,
\]
since \(\overline{R_t}=R_t^{-1}\) and \(\sigma\) commutes with
conjugation. By Kronecker's theorem
\(\varepsilon/\bar\varepsilon\) is a root of unity. At each finite
place the maximum norm of \((u-t,u-1)\) is at most that of
\((u,1)\), and at infinity we allow a factor two. Hence
\[
 h(D_t)=h(u-t:u-1)\le h(u)+\log2\le h(P)+\log2,
\]
and consequently
\[
 n h(w/\bar w)\le4h(R_t)\le8h(D_t)\le8(h(P)+\log2).
\]

Take \(B=5\) if \(p\ne5\) and \(B=7\) if \(p=5\).
Write \(\tau=\Frob_B\) in \(L\).
For any \(\alpha\in L^\times\) of positive height the points
\((\tau\alpha:1)\) and \((\alpha^B:1)\) have different heights
and identical reductions at all primes over \(B\). Applying the
product formula to their nonzero determinant gives
\((B+1)h(\alpha)\ge\log(B/2)\), since \(B\) is unramified.
For large \(a\) we have
\[
 h(w/\bar w)\le\frac8{53}+\frac{8\log2}{n}
 <\min\left\{\frac{\log(5/2)}6,\frac{\log(7/2)}8\right\}.
\]
Thus \(w/\bar w\), and hence \(\sigma(R_t)/R_t\), is a root of
unity for every \(t\).

Consider the rational functions
\[
 f(T)=\frac{(\sigma u-T)(\bar u T-1)}
              {(u-T)(\sigma\bar u T-1)},\qquad
 g(T)=\frac{f(T)}{f(1)}.
\]
Since \(u^n\ne1\), \(f\) has neither a zero nor a pole on
\(\mu_n\). For \(t\in\mu_n\) we have \(g(t)=\sigma(R_t)/R_t\).
As \(\tau\) raises all roots of unity in \(L\) to the \(B\)-th
power, \(g^\tau(t^B)=g(t)^B\), with \(\tau\) acting on coefficients.
Clearing denominators gives a polynomial of degree at most \(4B<n\).
Thus \(g^\tau(T^B)=g(T)^B\) in \(L(T)\). Iteration with \(d=\ord(\tau)\)
gives \(g(T^{B^d})=g(T)^{B^d}\). A zero or pole away from zero and
infinity would have infinitely many iterated preimages of the same
type. Since \(g(0)\) is finite and nonzero, \(g\) is constant.
So is \(f\). Clearing denominators in \(f(T)=f(1)\) and evaluating
at \(T=u\) gives \((\sigma u-u)(u\bar u-1)=0\), contrary to our
choice of \(u\).
\end{proof}

\subsubsection{Completion of the argument}
\begin{proof}[Proof of Theorem~\ref{thm:towers} and Remark~\ref{rem:towers}]
Fix \(S,k,B_0\) and write \(m=aP_1\cdots P_j\) as in the definition
of \(\mathcal F(S,k,B_0)\). Let \(n\ge28\sqrt{\log m}\) be an integer
and assume the hypotheses of Remark~\ref{rem:towers}.
Suppose that \(P=(x:y:z)\) is a nontrivial solution over \(K_m\) of
exponent \(n\) with \(h=h(P)>0\). As \(m\) tends to infinity, so does \(n\).
By \eqref{eq:sixth-towers}, for \(n\ge5400\) we have
\[
 h\le\frac{\log m+6}{0.068n-2}
   \le\frac{n^2/784+6}{0.068n-2}<\frac n{53},
\]
where the last inequality follows from
\((0.068-53/784)n^2>2n+318\).

If no prime divisor of \(n\) lies outside \(m\), the hypotheses
force \(m=p^r\) and \(n=p^e\). If \(p\in S\), then \(e\) tends to
infinity with \(m\), uniformly over this finite set of primes,
and Proposition~\ref{prop:pure} gives a contradiction.
If \(p\notin S\), the definition of the family forces \(m=p\).
Then \(n\ge p\ge160+63\log p\) for large \(p\), contradicting
Theorem~\ref{thm:general}.

Suppose now that \(q\mid n\) is a prime with \(q\nmid m\).
By Lemma~\ref{lem:orbit-det}, \(P\) is fixed by
\(\gamma=\Frob_q^{E_n u}\) for some \(1\le u\le2Dn\le n^2\).
Set \(a_0=\gcd(a,q^{E_n u}-1)\). For an odd \(\ell\in S\)
dividing \(a\), we have \(\ell\ne q\) and \(\ell-1\mid E_n\)
for large \(n\). Hence
\[
 v_\ell(q^{E_n u}-1)
 =v_\ell(q^{\ell-1}-1)+v_\ell(E_n)+v_\ell(u)
 \le(\ell+3)\frac{\log n}{\log\ell}.
\]
For \(2\mid a\) use \(v_2(q^2-1)+v_2(E_n)+v_2(u)-1
\le6\log n/\log2\). Thus \(\log a_0=O_S(\log n)\).
The projection to \(K_a\) fixes precisely \(K_{a_0}\), by the
prime power calculation in Proposition~\ref{prop:explicit-tower}.

For each \(P_i\), the projection of \(\gamma\) has order either
one or \(r_i\), since \(b_i\mid E_n\). If \(r_i\in S\), then
\(P_i-1\) is bounded in terms of the fixed parameters and divides
\(E_n\) for large \(n\). Thus the nontrivial projection orders
are distinct primes outside \(S\), coprime also to the order of the
projection to \(K_a\). The cyclic subgroup generated by \(\gamma\)
is therefore the direct product of its projections. Its fixed field
\(F\) is the compositum of \(K_{a_0}\) and the individual fixed
fields \(F_i\subset K_{P_i}\).

Put
\[
       T=\max\{n^{B_0+2},\exp(B_0(2h+\log2))\}.
\]
If \(P_i>T\), then \(r_i>n^2\) for large \(n\), so
\(r_i\nmid E_n u\). Since \(1<q^{b_i}<P_i\), the order of \(q\)
modulo \(P_i\) does not divide \(b_i\). The projection of \(\gamma\)
has order \(r_i\) and \([F_i:\Q]=b_i\). The inertia group at
\(P_i\) in \(F\) acts on \(F_i\) as its full Galois group and
trivially on the other factors, by total ramification in \(F_i\)
and unramifiedness elsewhere in the compositum. It is the same
at every place over \(P_i\), since \(F/\Q\) is abelian.
If an inertia element moves the point, a nonzero minor as in
Lemma~\ref{lem:frobminor} gives
\[
           2h+\log2\ge\frac{\log P_i}{b_i}>2h+\log2,
\]
a contradiction. Indeed equality of reductions saves \(P_i^{-1/b_i}\)
at every place above \(P_i\), and the strict inequality follows
from the choice of \(T\).

Consequently \(P\) is defined over \(K_{m'}\), where
\[
    m'=a_0\prod_{P_i\le T}P_i,\qquad
    \log m'\le\log a_0+k\log T\le 2kB_0h+O_{S,k,B_0}(\log n).
\]
Apply \eqref{eq:sixth-towers} again, now over \(K_{4m'}\) to include
the cases \(m'=1,2\). Since the height is absolute, we obtain
\[
       (0.068n-2-2kB_0)h\le O_{S,k,B_0}(\log n).
\]
This contradicts \(h\ge(\log4)/6\) from
Lemma~\ref{lem:general-moduli} for all sufficiently large \(n\).
Finally, all height-zero solutions, including their count after
normalizing \(z=1\), are given by Lemma~\ref{lem:zero}.
In particular, if \(3\nmid m\), then \(3\nmid w_m\), which proves
Theorem~\ref{thm:towers}.
\end{proof}

\begin{corollary}\label{cor:towerexamples}
For all sufficiently large \(m\) in each of the following families
and every prime \(q\ge28\sqrt{\log m}\), the Fermat equation
\(x^q+y^q=z^q\) has no nontrivial solutions over \(K_m\).
\begin{enumerate}
\item All \(m\) supported on a fixed finite set of primes excluding
three, for example \(m=2^a5^b\).
\item All products \(m\) of at most \(k\) distinct safe primes
greater than three with each prime factor exceeding \(160+63\log m\).
\item Indices \(m=aP\), where \(a\) is supported on a fixed finite
set of primes excluding three, \(P>3\) is prime, and \(a\le P^A\)
for a fixed \(A>0\). If \(a>1\), assume that \(P\) is safe.
If \(a=1\), assume that \(P-1=br\) for some prime \(r\) and
some integer \(1\le b\le\sqrt{\log P}\).
\end{enumerate}
\end{corollary}
\begin{proof}
In the first case the lower bound on \(q\) eventually exceeds all
prime divisors of \(m\), so Remark~\ref{rem:towers} applies.
In (2) and in (3) with \(a>1\), take \(B_0=2\) and apply the same
remark if \(q\nmid m\). If \(q\mid m\), Theorem~\ref{thm:general}
applies by hypothesis in (2). In (3) with \(a>1\), \(P\) tends to infinity with
\(m\), and \(q\) eventually exceeds all prime divisors of \(a\).
Thus \(q\mid m\) implies
\(q=P>160+63(A+1)\log P\ge160+63\log m\) for sufficiently large \(m\).

It remains to consider (3) with \(a=1\). Put \(t=\sqrt{\log P}\).
By Theorem~\ref{thm:general} we may assume
\[
             28t\le q<160+63t^2<64t^2.
\]
For sufficiently large \(P\) we have \(q<P\) and
\[
 b\log q\le t\log(64t^2)<t^2,\qquad
 r=\frac{P-1}{b}\ge\frac{e^{t^2}-1}{t}>q^2.
\]
Suppose that \(Q=(x:y:z)\) is a nontrivial solution over \(K_P\).
By Lemma~\ref{lem:zero}, \(h=h(Q)>0\), since \(3\nmid P\).
As in the proof of Theorem~\ref{thm:towers}, \eqref{eq:sixth-towers}
gives \(h<q/53\).

Put \(E_q=\operatorname{lcm}(1,\ldots,q^2)\) and
\(\sigma=\Frob_q^{E_q}\). Since \(1<q^b<P\) and
\(q^{br}\equiv1\bmod P\), the order of \(\Frob_q^b\) is \(r\).
As \(b\le t<q^2\) and \(r>q^2\), we have \(b\mid E_q\) and
\(r\nmid E_q\). Thus \(\sigma\) also has order \(r\).
By Lemma~\ref{lem:orbit-det} the orbit of \(Q\) under
\(\langle\sigma\rangle\) has size at most
\(2q\lfloor9q/20\rfloor<r\). Since \(r\) is prime, \(\sigma Q=Q\).
After normalizing \(z=1\), we have \(x,y\in L=K_P^{\langle\sigma\rangle}\),
where \([L:\Q]=b\).

We repeat the proof of \eqref{eq:sixth-towers} over \(L\), keeping
the degree term. Arrange the signed \(q\)-th powers as \(X=Y+Z\)
with \(|X|\ne|Z|\) at a complex embedding. Take \(U^6=Z/X\) and
\(F=L(\omega,U)\), where \(\omega\) is a primitive cube root of unity.
Then \(F\) is totally imaginary,
\([F:L]\mid12\) and \(d=[F:\Q]\le12b\). The archimedean estimate
and \eqref{eq:general-support} are unchanged, as one sees by
passing to the compositum \(FK_P\). The field \(L\) is unramified
outside \(P\). At \(v\mid P\) we have \(e_v\mid12b\), so the
ramification is tame. The primes above \(2,3\) contribute at most
\(\log72\). Thus, by \eqref{jets} and \eqref{eq:general-support},
\[
       \sum_{v\nmid\infty}n_v\epsilon_v\le\log P+\log72+3h.
\]
Using \(\tfrac12\log d\le\tfrac12\log(12b)\) in the last step
of the proof of \eqref{eq:sixth-towers}, we obtain
\[
                 (0.068q-2)h\le\tfrac12\log(Pb)+6.
\]
Consequently, for sufficiently large \(t\),
\[
          2h+\log2\le\frac{t^2+\log t+12}{1.904t-2}+\log2
                     <t\le\frac{\log P}{b}.
\]
Since \(P\) is totally ramified in \(L\), every conjugate of \(Q\)
has the same reduction at the unique prime above \(P\). If a conjugate
differs from \(Q\), a nonzero minor as in Lemma~\ref{lem:frobminor}
gives \(2h+\log2\ge(\log P)/b\), since the saving at this prime is
\(P^{-1/b}\). Thus \(Q\) is rational, contrary to
Theorem~\ref{thm:general} with \(m=1\).
\end{proof}

The first family is infinite without any hypothesis on safe primes.
The last two assertions are uniform statements and require no
assumption on the number of safe primes. When \(a=1\) in (3), the
case \(b=2\) gives the safe primes. The bound \(q\ge28\sqrt{\log P}\)
holds uniformly for \(1\le b\le\sqrt{\log P}\), whereas \(B_0\) in
Remark~\ref{rem:towers} is fixed. For every sufficiently large prime
\(P\), \cite[Theorem~1.5]{MS} gives the same
conclusion over \(K_P\) for primes \(q\ge15\log P/\log\log P\).
This improves the constant \(22\) in \cite[Theorem~1.2(ii)]{PrimeNote}.

\subsection{Criteria for a fixed conductor}\label{sec:criteria}
Here \(m\ge3\), \(3\nmid m\), \(q\ge5\) is prime and \(q\nmid m\).
Write \(K=K_m\), \(L=K_{mq}\) and retain the notation for the
two Galois factors in Section~\ref{sec:red}. We extend the two criteria
of \cite[Propositions~4.9 and~4.10]{MS}. We use the character test
in the proof of Theorem~\ref{thm:extra}.

\subsubsection{A class number criterion}
\begin{proposition}\label{prop:classmore}
Suppose \(q\nmid\#\Cl(L)\). The equation \(x^q+y^q=z^q\) has no nontrivial
solutions over \(K_m\) if at least one of the following conditions holds.
\begin{enumerate}
\item There is an integer \(j\ge0\) for which either
\(q^j\equiv1\bmod m,\ q^j\not\equiv1\bmod3\), or
\(q^j\equiv-1\bmod m,\ q^j\not\equiv-1\bmod3\).
\item There is a prime \(\ell\equiv1\bmod mq\) such that
\(x^q+y^q=z^q\) has no nontrivial solutions over \(\F_\ell\) and either
\(q^2\nmid\ell-1\) or the elements
\(1-w^i-w^{-i}\), \(1\le i\le(q-1)/2\), occupy at least two
cosets modulo \(q\)-th powers for a primitive \(q\)-th root
\(w\in\F_\ell\).
\end{enumerate}
\end{proposition}
\begin{proof}
The unramified radical \(\UU\) is zero by class field theory.
Sequence \eqref{eq:kummer} and the unit calculation give only the
cyclotomic character in the odd part of \(\SSS\).
The coefficient maps of Proposition~\ref{prop:patterns} therefore
give \(c_2=\bar c_2\), \(c_3=-\bar c_3\), and constant
\(c_1+\bar c_1\) for each cyclic ordering. These assertions use only
the projections for \(c\) and \(G_q\), even if \(q\mid\varphi(m)\).
Equality of the even tests matches the zero patterns on each pair.
If a coordinate vanishes somewhere, rotate it to \(y\), so the
constant sum is zero. A pair with all entries nonzero would give
\(2t\) or \(1\), and a pair with a different zero gives \(1\) or \(2\).
This yields (D). Otherwise \(c_3=-\bar c_3\) implies
\(\bar t=1-t\) for each ordering, giving (E) with conjugate inversion.

In (D) the invariant \eqref{eq:Dinv} and iteration in
Section~\ref{sec:smallD} apply without change. All ratios \(R_{ij}\)
are \(q\)-th powers because \(\UU=0\). The depth tends to infinity
while the heights remain bounded, which is impossible.
In (E), the first condition contradicts the action of Frobenius on
primitive cube roots. In particular we do not assume that a cyclic
subgroup of even order modulo composite \(m\) contains \(-1\).

Under the second condition permute the signed coordinates so that
\(x\) reduces to zero at a place over \(\ell\). The slopes
\(t=-x/y\) and \(t''=-z/x\) reduce to zero and infinity.
The argument in Section~\ref{sec:smallE} places
\([V_1(t,t'')]\) in \(\UU\), but its residue is \(w\), which is
not a \(q\)-th power if \(q^2\nmid\ell-1\).
For the other test, put
\[
 d_i=1-\zeta^i-\zeta^{-i},\qquad
 J_i=\frac{(t-\zeta^i)(t-\zeta^{-i})}{d_i}
     =t+\frac{t^2-t+1}{d_i}.
\]
Each \(d_i=-\zeta^{-i}(1+\zeta^{3i})/(1+\zeta^i)\) is a unit.
Away from \(q\), the factorization of \(1-t^q\) gives valuations
divisible by \(q\) for the ratios \(J_i/J_j\). At \(v\mid q\)
with \(v(\zeta-1)=1\), we have \(v(t^2-t+1)\ge q-1\)
and \(v(d_i-d_j)\ge2\), whence \(v(J_i/J_j-1)\ge q+1\).
Each ratio is locally a \(q\)-th power there and represents a
class in \(\UU=0\). Reduction at \(t=0\) forces all the indicated
cosets to agree, a contradiction.
\end{proof}

\subsubsection{A test using characters}
Assume now \(q\nmid\varphi(m)\). Write \(T_i\) for the assertion
that the odd part of \(\Cl(L)[q]\) of index \(i\) is zero.
For an explicit sufficient test, take the coefficient rows
\((W(h))_{h\in G_m}\) of Section~\ref{sec:stick} for all indicated
\(e,b\), the parity row \(e_1-(-1)^{i+1}e_{-1}\), and their
multiplicative translates as in Section~\ref{sec:smallE}.
Full rank \(\varphi(m)\) over \(\F_q\) implies \(T_i\), since a
surviving character would give a nonzero orthogonal column over
\(\Fbar\). This applies without choosing a generator modulo sign.
The scalar test at index three means that, for some \(b\) prime to
\(q\),
\[
      \sum_{a=1}^{q-1}\lfloor ba/q\rfloor a^{-3}\ne0
      \quad\text{in }\F_q .
\]
By taking \(e=1\), this excludes the trivial \(G_m\)-character at
that index.

\begin{proposition}\label{prop:selectmore}
Let \(q\ge29\), \(q\nmid\varphi(m)\#\Cl(K)\), and suppose the scalar
test at three holds. Suppose \(T_1,T_2\) hold and
\[
              U(m,q)< \frac q4\log(q/3)-\log2 .
\]
Then \(x^q+y^q=z^q\) has no nontrivial solutions over \(K_m\).
\end{proposition}
\begin{proof}
By \(T_2\), we have \(c_2=\bar c_2\) in each ordering. By \(T_1\)
and the scalar test, \(c_1+\bar c_1\) is constant and the sum of
\(c_3\) is zero. The \(H_1=1\) argument in
Proposition~\ref{prop:patterns} now applies, using
\(q\nmid\varphi(m)\). In (D) we obtain \(h\ge(q-1)\log q-\log2\).
In (E) the proof of \eqref{eq:amp} only needs \(q\nmid\#\Cl(K)\),
since the ideal whose \(q\)-th power is principal is then principal.
It gives \(h\ge(q/4)\log(q/3)-\log2\). Both contradict
\eqref{eq:Ubound}.
\end{proof}

\subsection{Proofs of Theorem~\ref{thm:extra} and Corollary~\ref{cor:classone}}\label{sec:extra}
\begin{proof}[Proof of Theorem~\ref{thm:extra}]
The fields \(K_m\) for \(m=32,35,40,44\) have class number one \cite{MM}. We may assume
\(q<400\), since \(160+63\log44<400\). We have
\(q\nmid m\varphi(m)\) and \(U(m,q)\le U(44,29)<13\), whereas
\((q/4)\log(q/3)-\log2>15\). Thus it suffices to obtain the
patterns (D) and (E) with conjugate inversion.

The scalar test passes in every case. The complete lists where
the matrix test for \(T_i\) fails to have full rank are
\[
\begin{array}{c|l|l}
 m&i=1&i=2\\ \hline
32&29,31,37&29,31,149,241\\
35&37,61,397&31,73,109,211\\
40&31,137,191&37,89,103,109,149,241\\
44&\text{none}&61,137,149,241
\end{array}
\]
A rank deficiency only records that the test is inconclusive.
For a pair in the last column use the following replacement for
the equality of \(c_2\). Put \(P_j(w)=c_{2j}\) at a place where
\(z\) is a unit. Differentiating twice gives
\[
 P_1=w,\qquad P_{j+1}=w(1-6w)P_j'+w^2(1-4w)P_j''.
\]
Take \(J\) to consist of \(2\le j\le8\) for which the test at
\(2j\) has full rank. In every row and at each exceptional prime,
\(J\) contains \(2\) or \(3\), and the vector for \(w\) lies in
the span over \(\F_q\) of the coefficient rows of
\[
                \prod_{j\in I}P_j(w),\qquad
             I\subseteq J,\quad \sum_{j\in I}j\le8 .
\]
This is a rank comparison with nine columns, including the empty
product among the rows. Thus the tested values determine \(w\).
If \(z\) vanishes, the expansion of
\(\log((\exp T-1)/T)\) gives \(c_4=-1/120,\ c_6=1/252\);
at least one is tested and both are nonzero. Hence the entire
tested vector vanishes exactly when \(x\) or \(y\) vanishes.
Using all cyclic orderings matches the zero patterns and gives
\(\bar t=t\) or \(1-t\) on each pair without zeros.

For pairs outside the middle column we can now use the proof
of Proposition~\ref{prop:selectmore}. For each pair in that column,
a single zero is impossible because the finite comparison gives
\[
     \frac{\ord_m(q)}{\varphi(m)}(q-1)\log q-\log2>U(m,q).
\]
In the absence of zeros the test for \(T_3\) succeeds except at
\((32,37),(35,61)\). There the tests for \(T_7,T_9\) both succeed,
and the gcd of \(c_7,c_9\) is proportional to \(t(1-t)(1-2t)\).
The odd coefficient argument in Proposition~\ref{prop:patterns}
gives (E), finishing the proof.

All the finite comparisons above are implemented by
\texttt{extra\_fields} in \texttt{verify\_extensions.py}. The
auxiliary multipliers in the rank tests are \(2,3,5,7,11,13\).
The logarithm comparisons use rational enclosures from
\texttt{verify\_higher.py}.
\end{proof}

\begin{proof}[Proof of Corollary~\ref{cor:classone}]
By the classification in \cite{MM}, after choosing the least conductor,
the fields satisfying the hypotheses with conductor greater than \(31\)
have conductors \(32,35,40,44\). Apply Theorems~\ref{all}
and~\ref{thm:extra}, and raise coordinates to the appropriate power.
\end{proof}

\subsection{A nontrivial solution of the Fermat equation of exponent five}\label{sec:general-examples}
The hypothesis \(3\nmid m\) rules out all nontrivial solutions of
height zero. The following example shows why a restriction on
the conductor is needed in Theorem~\ref{all}.

\begin{proposition}\label{prop:general-quintic}
For every positive integer \(m\) divisible by \(80\), the equation
\(x^5+y^5=z^5\) has a nontrivial solution over \(K_m\).
In particular, \(m=400\) gives an example with \(3\nmid m\)
and \(5^2\mid m\).
\end{proposition}

\begin{proof}
We use the quartic point of Kraus \cite[Theorem~2.1(2)]{Kraus},
moving its third coordinate across the equality. Put
\[
 P(T)=31T^4-36T^3+26T^2-36T+31 .
\]
Since
\[
 32+32T^5-(1+T)^5=(1+T)P(T),
\]
each root \(\alpha\) gives the point \((2:2\alpha:1+\alpha)\).
Neither \(0\) nor \(-1\) is a root.

We exhibit a root in \(\Q(\zeta_{80})\) directly. Write
\(\xi=e^{2\pi i/5}\), \(\eta=e^{2\pi i/16}\) and set
\[
 s_j=\xi^j-\xi^{-j},\qquad c_j=\eta^j+\eta^{-j},\qquad
 b=s_2c_1-s_1c_3 .
\]
All these quantities belong to \(\Q(\zeta_{80})\).
Expanding the products and using the cyclotomic relations gives
\[
 \begin{aligned}
 s_1^2&=-(5+\sqrt5)/2,& s_2^2&=-(5-\sqrt5)/2,& s_1s_2&=-\sqrt5,\\
 c_1^2&=2+\sqrt2,& c_3^2&=2-\sqrt2,& c_1c_3&=\sqrt2 .
 \end{aligned}
\]
Here the signs correspond to the chosen complex roots of unity.
Consequently \(a=\sqrt{10}\) belongs to this field and
\(b^2=-10+3a\). Define
\[
 t=\frac{18+12a}{31},\qquad
 \alpha=\frac12\left(t+\frac{4(3+2a)b}{31}\right).
\]
The identities
\[
 31t^2-36t-36=0,\qquad
 t^2-4=\frac{16(3+2a)^2b^2}{31^2}
\]
give \(\alpha+\alpha^{-1}=t\) and then
\(P(\alpha)/\alpha^2=31t^2-36t-36=0\).
This proves the assertion because
\(\Q(\zeta_{80})\subseteq\Q(\zeta_m)\) for \(80\mid m\).
\end{proof}

The example at \(m=400\) shows that in Theorem~\ref{thm:general-powers}
we cannot replace \(m=p^r\) by \(p^r\mid m\), even when \(3\nmid m\).

\subsection{Verification of the finite calculations}\label{sec:verification}
The three supplementary notes~\cite{PrimeNote,PS,Tower} and their \LaTeX{} sources are available
on Zenodo. The computational supplement~\cite{Computations}
contains the programs and reference outputs in
\texttt{Fermat-composite-conductor-computations.zip}.
Unpack the archive and run \texttt{python3 reproduce.py} from its root
directory. Use Python~3.9 or later with assertions enabled, a C99 compiler
and a C++17 compiler supporting unsigned 128-bit integers. See
\texttt{README.md} for the list of programs by section and the individual commands.

\texttt{verify\_higher.py} checks the numerical inequalities and verifies
the point in Proposition~\ref{prop:general-quintic} modulo
\(\Phi_{80}(X)=X^{32}-X^{24}+X^{16}-X^8+1\).
For Proposition~\ref{prop:five-tower}, \texttt{verify\_five.py} checks the
polynomial identities and coefficient valuations in \(\Z[\zeta_5]\).

For Proposition~\ref{prop:diagonal}, \texttt{anc/verify\_layers.c}
uses the identity
\[
               E(T)\frac{\sinh T}{T}=\frac{1+\cosh T}{2}.
\]
for the even part \(E(T)\) of the Bernoulli series. The option \texttt{-DFULL\_SERIES} gives the full series
inversion of Section~\ref{sec:layers}. Both methods reproduce
\texttt{layer\_certificate.csv}. Products of reduced coefficients and convolution sums
are below \(15000^2\) and \(15000^3\), respectively, within signed 64-bit range.

The programs check the finite calculations. The remaining arguments
have not been formally verified.

\clearpage
\begingroup
\renewcommand{\bibliofont}{\small}
\hypersetup{urlcolor=black}

\endgroup

\begin{thebibliography}{LMFDB}
\setlength{\itemsep}{0pt}

\bibitem[Aig34]{Aig4}
Aigner, Alexander.
\href{https://gdz.sub.uni-goettingen.de/download/pdf/PPN37721857X_0043/LOG_0029.pdf}{\"Uber die M\"oglichkeit von \(x^4+y^4=z^4\) in quadratischen K\"orpern}.
Jahresber. Dtsch. Math.-Ver. 43 (1934), 226--229.

\bibitem[Aig57]{Aig69}
Aigner, Alexander.
Die Unm\"oglichkeit von \(x^6+y^6=z^6\) und \(x^9+y^9=z^9\)
in quadratischen K\"orpern.
Monatsh. Math. 61 (1957), 147--150.

\bibitem[AL78]{ALtw}
Atkin, A.~O.~L.; Li, W.-C.~W.
\href{https://doi.org/10.1007/BF01390245}{Twists of newforms and pseudo-eigenvalues of \(W\)-operators}.
Invent. Math. 48 (1978), no.~3, 221--243.

\bibitem[JM04]{JM}
Jarvis, Frazer; Meekin, Paul.
\href{https://www.afjarvis.org.uk/maths/jarvismeekin08-fermat-jnt3079.pdf\#page=9}{The Fermat equation over \(\Q(\sqrt2)\)}.
J. Number Theory 109 (2004), no.~1, 182--196.
See Section~5, pp.~9--10 of the linked preprint.

\bibitem[Kat04]{Kat}
Kato, Kazuya.
\href{https://www.numdam.org/article/AST_2004__295__117_0.pdf\#page=120}{\(p\)-adic Hodge theory and values of zeta functions of modular forms}.
Ast\'erisque 295 (2004), 117--290, Corollary~14.3(2).

\bibitem[Kol01]{Kol2}
Kolyvagin, Victor A.
\href{https://doi.org/10.1070/IM2001v065n03ABEH000337}{Fermat's equation over the tower of cyclotomic fields}.
Izv. Math. 65 (2001), no.~3, 503--541.

\bibitem[Kra18]{Kraus}
Kraus, Alain.
\href{https://doi.org/10.5802/ambp.374}{Quartic points on the Fermat quintic}.
Ann. Math. Blaise Pascal 25 (2018), no.~1, 199--205.

\bibitem[LMFDB]{ECdata}
The LMFDB Collaboration.
The L-functions and modular forms database. Elliptic curve classes
\href{https://www.lmfdb.org/EllipticCurve/Q/27/a/}{27.a},
\href{https://www.lmfdb.org/EllipticCurve/Q/32/a/}{32.a},
\href{https://www.lmfdb.org/EllipticCurve/Q/36/a/}{36.a} and
\href{https://www.lmfdb.org/EllipticCurve/Q/64/a/}{64.a}, and elliptic curve
\href{https://www.lmfdb.org/EllipticCurve/Q/243/b/1}{243.b1}.

\bibitem[LW15]{LWtw}
Loeffler, David; Weinstein, Jared.
\href{https://warwick.ac.uk/fac/sci/maths/people/staff/david_loeffler/publications/local_comp_erratum.pdf}{Erratum to \emph{On the computation of local components of a newform}}.
Math. Comp. 84 (2015), no.~291, 355--356.

\bibitem[MM76]{MM}
Masley, J. Myron; Montgomery, Hugh L.
\href{https://doi.org/10.1515/crll.1976.286-287.248}{Cyclotomic fields with unique factorization}.
J. Reine Angew. Math. 286--287 (1976), 248--256.

\bibitem[MS26a]{MS}
Mok, Chung Pang; Sahoo, Satyabrat.
\href{https://hexagonmath.org/2612.09087}{The Fermat equation over cyclotomic fields}.
Hexagon 2612.09087v2, 29 December 2026.
See also \href{https://hexagonmath.org/pdf/2612.09087v1\#page=29}{2612.09087v1, Proposition~4.11}.

\bibitem[MS26b]{PrimeNote}
Mok, Chung Pang; Sahoo, Satyabrat.
\href{https://zenodo.org/records/25710104/files/PrimeConductors.pdf}{\emph{On the Fermat equation over fields of prime conductor and Conjecture 1.7 of Mok and Sahoo}}.
Supplementary note, \texttt{PrimeConductors.tex}. \href{https://doi.org/10.5281/zenodo.25710104}{Zenodo}, version~1.0.0 (2026).

\bibitem[MS26c]{PS}
Mok, Chung Pang; Sahoo, Satyabrat.
\href{https://zenodo.org/records/25710104/files/PrimeSquares.pdf}{\emph{The Fermat equation over cyclotomic fields of prime-square conductor}}.
Supplementary note, \texttt{PrimeSquares.tex}. \href{https://doi.org/10.5281/zenodo.25710104}{Zenodo}, version~1.0.0 (2026).

\bibitem[MS26d]{Tower}
Mok, Chung Pang; Sahoo, Satyabrat.
\href{https://zenodo.org/records/25710104/files/Tower.pdf}{\emph{The Fermat equation in the cyclotomic tower at five}}.
Supplementary note, \texttt{Tower.tex}. \href{https://doi.org/10.5281/zenodo.25710104}{Zenodo}, version~1.0.0 (2026).

\bibitem[MS26e]{Computations}
Mok, Chung Pang; Sahoo, Satyabrat.
\emph{Computational supplement to The Fermat Equation over Cyclotomic Fields of Composite Conductor}.
Zenodo, version~1.0.0 (2026). DOI~\href{https://doi.org/10.5281/zenodo.25706143}{10.5281/zenodo.25706143}.

\bibitem[MZ26b]{MZ}
Mok, Chung Pang; Zheng, Huimin.
\href{https://hexagonmath.org/pdf/2612.02640v1}{A spectral height bound and Fermat's equation over \(\Q(\zeta_p)\)}.
Hexagon 2612.02640v1, 16 December 2026.

\bibitem[OAI26b]{Lean}
OpenAI.
Beal's conjecture and powerful progressions.
Lean formalization, family 385 (2026), revision \texttt{d8a83e95f278}.
See the \href{https://github.com/openai/math/blob/d8a83e95f2784780115951f4e26343f0de305676/lean/docs/385.md}{scope of the formalization},
\href{https://github.com/openai/math/blob/d8a83e95f2784780115951f4e26343f0de305676/lean/OAI/NumberTheory/Beal/Spectral.lean}{\texttt{Spectral.lean}} and
\href{https://github.com/openai/math/blob/d8a83e95f2784780115951f4e26343f0de305676/lean/OAI/NumberTheory/Beal/SpectralBound/Inequality.lean}{\texttt{SpectralBound/}\allowbreak\texttt{Inequality.lean}}.

\bibitem[Sch98]{SchaeferFive}
Schaefer, Edward F.
\href{https://doi.org/10.1007/s002080050156}{Computing a Selmer group of a Jacobian using functions on the curve}.
Math. Ann. 310 (1998), no.~3, 447--471.
\href{https://arxiv.org/abs/1507.08325}{arXiv:1507.08325}.

\bibitem[Ser79]{Serre}
Serre, Jean-Pierre.
Local Fields.
Graduate Texts in Mathematics 67.
Springer, 1979, Chapter III.

\bibitem[Sha]{Sh}
Sharifi, Romyar.
\href{https://www.math.ucla.edu/~sharifi/notes/iwasawa.pdf}{Iwasawa Theory}. Introduction and \S6.2.
\href{https://www.math.ucla.edu/~sharifi/notes/iwasawa-ch04.html}{Chapter 4, Cyclotomic fields},
Theorems 4.3.4 and 4.5.6.

\bibitem[Was97]{Washington}
Washington, Lawrence C.
\href{https://doi.org/10.1007/978-1-4612-1934-7}{Introduction to Cyclotomic Fields}.
Second edition. Graduate Texts in Mathematics 83. Springer, New York, 1997.

\end{thebibliography}
\end{document}